\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathrsfs}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{booktabs,array,longtable,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\definecolor{ink}{HTML}{15314C}
\usepackage[colorlinks=true,linkcolor=refred,citecolor=citeblue,urlcolor=urlgreen]{hyperref}
\hypersetup{pdftitle={An algebraic correspondence at the Hulek--Verrill attractor of parameter -1/7},pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\dd}{\mathrm d}

\newcommand{\Km}{\operatorname{Km}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\F}{\mathbb F}
\newcommand{\id}{\mathrm{id}}
\newcommand{\transpose}{{}^{\mathrm t}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\Fil}{\operatorname{Fil}}

\newcommand{\ord}{\operatorname{ord}}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\pr}{pr}

\newcommand{\comparison}{\par\smallskip\noindent\textbf{Comparison.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\begin{document}

\title[An algebraic correspondence at a Hulek--Verrill attractor]{An algebraic correspondence at the Hulek--Verrill attractor of parameter \(-1/7\)}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 11, 2026}

\begin{abstract}
We construct a cycle over the rationals from the modular curve of
level fourteen to the smooth order-ten quotient in Fu's Conjecture
10.1. The two middle Hodge types of the third cohomology of the
quotient form its Betti image. The construction first takes place on
the cover. There an elliptic cylinder has zero group average.
A correspondence between K3 fibres, extended over two deformation
parameters, carries its class to one with nonzero average.
We prove that the Kummer identification used in this step survives
a collision of three singular fibres, and we control the field
degree and the two trace multipliers before descent. The final cycle
has coefficients in \(\Z[1/6]\) and cup-product multiplier \(-7\).
We obtain a Chow projector over \(\Z[1/42]\), saturation of the
image on free Betti cohomology at every prime at least five, and
an obstruction to smooth divisors that are \(\PP^1\)-bundles over elliptic curves.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{The question and the precise model}\label{start}
Fu asks for an algebraic realization of the elliptic contribution
to the third cohomology at a distinguished rational parameter
\cite[Conjecture~10.1]{Fu}. This is a question about a specified
smooth quotient. It is important to identify that quotient before
constructing the cycle, because the first correspondence from an
elliptic curve occurs on a different variety, the degree-ten cover.

\subsection{Cycles, coefficients and actions}\label{conventions}
All models and morphisms in the statement are defined over \(\Q\).
For a smooth variety \(U\), \(\CH^r(U)\) denotes codimension-\(r\)
cycles with integral coefficients modulo rational equivalence.
For a commutative coefficient ring \(A_{\rm c}\) set
\(\CH^r(U;A_{\rm c})=\CH^r(U)\otimes_{\Z} A_{\rm c}\).
A subscript \(\Q\) on a Chow group also denotes rational coefficients.
We will use
\[
                   R=\Z[1/6],\qquad R'=\Z[1/42].
\]
The coefficient ring of a cycle and the field over which it is defined
are separate data. In particular, the individual geometric components
of a cycle over \(\Q\) need not be defined over \(\Q\).

For a smooth projective complex variety \(U\), write \(H^j(U)\)
for singular cohomology with rational coefficients, \(H^{a,b}(U)\)
for its Hodge spaces and \(F^a H^j(U)_{\C}\) for the sum of the
spaces with first index at least \(a\). For a variety over \(\Q\)
these Betti symbols refer to the complex points. The twist
\((-1)\) raises both Hodge indices by one. We write \(H^j_{\rm dR}\)
for algebraic de Rham cohomology and use its comparison with Betti
cohomology after extension to \(\C\). Write
\(h^{a,b}=\dim_{\C} H^{a,b}\) and
\(h^j(U,\mathscr F)=\dim H^j(U,\mathscr F)\) for the dimensions of
Hodge spaces and coherent cohomology, respectively, the latter
over the field of definition. A K3 surface here is a smooth
projective geometrically connected surface with trivial canonical
bundle and \(h^1(\mathcal O)=0\). Unless a model in mixed
characteristic is specified, all fields are of characteristic zero.

Write \(\Fil^a\) for the Hodge filtration on de Rham cohomology,
defined by the subcomplex of forms of degrees at least \(a\).
Its complex comparison is \(F^a\). For a smooth projective variety
over an algebraically closed field, \(\Pic\) is the group of line
bundles up to isomorphism, \(\Pic^0\) its subgroup algebraically
equivalent to zero and \(\NS=\Pic/\Pic^0\) the N\'eron--Severi
group. The notation \(\Gal(L'/K')\) denotes the automorphisms of
an extension \(L'/K'\) over \(K'\).

On middle cohomology of a smooth projective variety \(U\) of dimension \(d_U\) put
\[
 \langle \alpha_1,\alpha_2\rangle_U
       =\int_U\alpha_1\smile\alpha_2,\qquad \alpha_1,\alpha_2\in H^{d_U}(U).
\]
Here integration evaluates on the complex fundamental class.
The form is alternating when \(d_U\) is odd. For the numerical
multiplier of a correspondence we use this pairing on the
underlying untwisted groups on both sides, as in \cite[\S9.1]{Fu}.

For smooth projective \(U,V\) let \(\pr_U,\pr_V\) be the two projections.
A class \(D_{\rm c}\in\CH^r(U\times V)\) acts from \(U\) to \(V\) by
\begin{equation}\label{conv:act}
 (D_{\rm c})_*\alpha_1
   =(\pr_V)_*\big(\pr_U^*\alpha_1\smile\operatorname{cl}(D_{\rm c})\big)
        \ \in H^{j+2(r-d_U)}(V),\qquad \alpha_1\in H^j(U).
\end{equation}
In this formula \(\operatorname{cl}\) is the cohomological cycle
class and the pushforward integrates along \(U\). The degree shift
is \(2r-2d_U\) and the shift of each Hodge index is \(r-d_U\).
The same notation applies to de Rham cohomology and scalar extensions.
For a rational map \(f:U\dashrightarrow V\), \([f]\) is the cycle
of the graph closure, with source first. Its transpose, obtained by
exchanging factors, is written \(\transpose[f]\). For a morphism
these conventions give \(f_*\) and \(f^*\), respectively.
If \(D'_{\rm c}\in\CH^{r'}(V\times W)\), where \(W\) is another
smooth projective variety and \(\pr_{ij}\) projects the triple
product to factors \(i,j\), put
\[
 D'_{\rm c}\circ D_{\rm c}
 =(\pr_{13})_*\big(\pr_{12}^* D_{\rm c}\cdot \pr_{23}^*D'_{\rm c}\big)
 \in\CH^{r+r'-\dim V}(U\times W).
\]
This uses the intersection product on the smooth triple product.
The projection formula and base change give the composition of
the two actions in \eqref{conv:act}. For classes of complementary
degrees the adjoint identity is
\begin{equation}\label{conv:adj}
 \int_V (D_{\rm c})_*\alpha_1\smile\alpha_2
 =\int_{U\times V}\pr_U^*\alpha_1\smile\operatorname{cl}(D_{\rm c})
       \smile\pr_V^*\alpha_2
 =\int_U\alpha_1\smile(\transpose D_{\rm c})_*\alpha_2 .
\end{equation}
Only an even-degree class has been commuted. In particular there is
no extra sign for a correspondence from a curve to a threefold.

\subsection{The ambient toric variety}\label{toric}
The cover is a complete intersection in a smooth projective toric
fivefold, which we describe first.
For a finite set \(J\), put
\(\mathbb T(J)=(\mathbf G_m)^J/\mathbf G_m\), where \(\mathbf G_m\) is the multiplicative group, dividing by common
scalar multiplication. A monomial in the coordinates of the
torus represents a function if its exponents sum to zero.
Its cocharacter lattice is \(\Z^J/\Z\mathbf 1_J\), where
\(\mathbf 1_J\) is the constant vector. The braid fan is obtained
by sorting representatives of real cocharacters by their entries,
allowing ties. Each cone thus records an ordered partition into
blocks of equal entries, with adjacent blocks allowed to merge on
a face. Denote the corresponding toric variety by \(V(J)\).
For \(I=\{0,1,2,3,4,5\}\) write \(V_5=V(I)\), with coordinates
\([X_0:\cdots:X_5]\) on the open torus.
For each proper nonempty \(J\subset I\), the ray of the indicator
of \(J\) gives a boundary divisor \(\mathscr E_J\).

The fan is the normal fan of the permutohedron. To see the smooth
charts directly, order the indices as \(i_0,\ldots,i_5\) by
decreasing cocharacter entries. The rays of this maximal cone
are indicators of the five successive proper initial segments.
In the basis given by the first five coordinate vectors modulo
the diagonal the ray matrix is unit triangular. The dual chart
coordinates are
\[
                 \lambda^{\rm tor}_j=X_{i_{j-1}}/X_{i_j},\qquad 1\le j\le5 .
\]
In particular \(V_5\) is smooth projective of dimension five.
Both systems of homogeneous coordinates \([X_i]\) and \([1/X_i]\)
extend to morphisms \(\pi_+,\pi_-:V_5\to\PP^5\).
Indeed, on the chart just described their entries, normalized
at \(i_5\) and \(i_0\), respectively, are
\[
   X_{i_a}/X_{i_5}=\prod_{j=a+1}^5\lambda^{\rm tor}_j,\qquad
   X_{i_0}/X_{i_a}=\prod_{j=1}^a\lambda^{\rm tor}_j
   \quad(0\le a\le5),
\]
with empty product one. Put
\(\mathscr L_\pm=\pi_\pm^*\mathcal O_{\PP^5}(1)\).
At the ray of \(J\), the two sections with index \(i\) have
orders \(\mathbf 1_{i\in J}\) and \(\mathbf 1_{i\notin J}\).
Their product has divisor \(\sum_J\mathscr E_J\), the negative
of the toric canonical divisor. Thus, writing \(\omega\) for
the canonical bundle,
\begin{equation}\label{toric:adj}
                \mathscr L_+\otimes\mathscr L_-=\omega_{V_5}^{-1}.
\end{equation}

\subsection{The cover and its two parameters}\label{familybase}
The cover varies in a two-parameter family. The fibre studied in
Fu's conjecture is one member, and the second parameter is used in
Section~\ref{transport}.
For rational coordinates \(s,M\) on the affine plane define
\[
 A=s+M,\qquad D_j=(j^2+A)^2-4j^2M\quad(j=2,4),\qquad
 B=\{sM A D_2 D_4\ne0\}\subset\mathbb A^2_{\Q}.
\]
For a point \(\xi=(s,M)\) of \(B\) put
\(\mathbf a(\xi)=(-s,1,1,1,1,M)\).
The sections of \(\mathscr L_+\) and \(\mathscr L_-\) given on the
torus by
\begin{equation}\label{Y}
             f_+=\sum_{i=0}^5X_i,\qquad
             f_-=\sum_{i=0}^5 a_i(\xi)/X_i
\end{equation}
define the complete intersection \(Y_\xi=\{f_+=f_-=0\}\).
The total family in \(V_5\times B\) is denoted by
\(\mathcal Y\to B\). Although \(f_+,f_-\) are homogeneous
expressions of opposite degrees, their product is a torus function.

\begin{lemma}\label{base:smooth}
This is a smooth projective family of geometrically integral
threefolds with trivial canonical bundle on each fibre.
\end{lemma}
\begin{proof}
At a simultaneous torus zero the logarithmic gradients have
coordinate sums zero, so they descend to the quotient by the diagonal.
Dependence would imply \(X_i^2=\mu a_i(\xi)\) for a common nonzero
\(\mu\). After rescaling the coordinates over an algebraic closure,
the sum of the four coordinates indexed by \(1,\ldots,4\) is an
integer in \(\{0,\pm2,\pm4\}\). If it vanishes, then \(X_0=-X_5\)
and \(-s=M\). If its absolute value is \(j=2\) or \(4\), then
\(X_0+X_5=\pm j\) implies \(j^2+M+s=\pm2jX_5\).
Squaring gives \(D_j=0\). Both possibilities are excluded in \(B\).

Consider next the boundary orbit of a cone whose ordered partition
is \((B_1,\ldots,B_m)\) with \(m\ge2\), the block \(B_1\) carrying the
largest entries. On this orbit the two chart products above show
that, after trivialization, only the last block \(B_m\) contributes
to \(f_+\) and only the first block \(B_1\) contributes to \(f_-\).
A single nonzero term cannot vanish, so at a common zero both
\(B_1\) and \(B_m\) have at least two indices, while the intermediate
blocks are unrestricted. Fix indices \(i_1\ne i_1'\) in \(B_1\) and
\(i_m\ne i_m'\) in \(B_m\). The ratios \(y_1=X_{i_1'}/X_{i_1}\) and
\(y_m=X_{i_m'}/X_{i_m}\) are part of a system of coordinates on the
orbit formed by ratios inside the blocks. The restriction of \(f_-\)
depends only on the ratios inside \(B_1\), and that of \(f_+\) only on
the ratios inside \(B_m\). In the directions of \(y_1\) and \(y_m\) the
Jacobian of the two restrictions is therefore diagonal, with entries
\(-a_{i_1'}(\xi)/y_1^2\) and \(1\). Both are nonzero since every
coefficient and every ratio on the orbit is nonzero. The two sections
therefore meet transversely on every orbit. In an orbit of dimension \(d_{\rm orb}\)
their common zero set has dimension \(d_{\rm orb}-2\) if nonempty.
In particular no three-dimensional component lies in the boundary.

The relative Jacobian criterion gives smoothness along the
intersection. Projectivity follows from the ambient product.
For completeness, the two contractions \(\pi_\pm\) above are
iterated blowups of coordinate subspaces in increasing dimension
\cite[Appendix~A, (44)]{Fu}. In fan terms the subdivisions insert
the rays of the successive faces in decreasing order of face
dimension, so the final maximal cones are precisely the flags
described above. For \(\pi_-\) compose with inversion.
Each smooth-centre blowup has direct image of the structure sheaf
equal to the structure sheaf and zero higher direct images.
Thus the projection formula reduces the cohomology of
\(\mathscr L_\pm^{\,r}\) to that of \(\mathcal O_{\PP^5}(r)\).
In particular both inverse bundles are acyclic, meaning that
all their cohomology groups vanish. The structure sheaf of \(V_5\)
has only its constants in degree zero. Its canonical bundle has
only a one-dimensional group in degree five by Serre duality.
The Koszul resolution
\begin{equation}\label{toric:kos}
 0\longrightarrow\omega_{V_5}
 \longrightarrow\mathscr L_+^{-1}\oplus\mathscr L_-^{-1}
 \longrightarrow\mathcal O_{V_5}\longrightarrow\mathcal O_{Y_\xi}
 \longrightarrow0
\end{equation}
is exact by the transversality just proved. Its cohomology over an
algebraic closure gives dimensions \(1,0,0,1\) in degrees \(0,1,2,3\)
on \(Y_\xi\). This also proves nonemptiness and geometric connectedness.
A connected smooth fibre over an algebraically closed field is
integral since distinct irreducible components of a regular scheme
are disjoint. Finally adjunction and \eqref{toric:adj} give the
canonical bundle assertion.
\end{proof}

\subsection{The marked fibre and the group action}\label{mark}
We now fix the member of the family that appears in Fu's conjecture,
together with a free action of order ten on it.
Set \(t_*=-1/7\), \(b=(7,1)\). At \(b\) one has \(A=8\),
\(D_2=128\) and \(D_4=512\). For \(M=1\), dividing \(f_-\)
by \(-s\) gives
\[
                 X_0^{-1}+t\sum_{i=1}^5X_i^{-1},\qquad t=-1/s .
\]
Eliminating \(X_0=-\sum_{i=1}^5X_i\) gives the Laurent equation
\(1-t(\sum_{i=1}^5X_i)(\sum_{i=1}^5X_i^{-1})=0\).
These are precisely the sections on the permutohedral model of
\cite[\S6.1 and (18)]{Fu}. Let \(\varrho=(1\,2\,3\,4\,5)\)
permute the indicated coordinates, and let
\(\iota_\xi([X_i])=[a_i(\xi)/X_i]\) on the torus.
The latter is inversion followed by torus translation, so it
extends to \(V_5\), as negation of cocharacters preserves the fan.
It interchanges the two equations and is an involution.
At \(b\) it commutes with \(\varrho\). Put
\[
       G=\langle\varrho,\iota_b\rangle,\qquad
       X=Y_b/G,\qquad q:Y_b\longrightarrow X .
\]

\begin{lemma}\label{base:free}
The action is free and \(q\) is finite \'etale of degree ten.
The target \(X\) is the quotient threefold of \cite[\S6.1]{Fu} at the parameter \(t_*\).
\end{lemma}
\begin{proof}
It suffices to exclude fixed points for \(\varrho\) and \(\iota_b\).
A nontrivial power of the five-cycle generates it, and the fifth
power of any element \(\varrho^j\iota_b\) is \(\iota_b\).
On the torus, a fixed point of \(\varrho\) has
\(X_1=\cdots=X_5\) since \(X_0\ne0\) forces the common scaling
factor to be one. Scale the five equal entries to one.
Then \(X_0=-5\) and \(f_-=7/5+5\ne0\).
A fixed point of \(\iota_b\) would have proportional logarithmic
gradients, already excluded in Lemma~\ref{base:smooth}.

A boundary point fixed by \(\varrho\) would have a stable ordered
partition. Each block is then a union of the orbits
\(\{0\},\{1,\ldots,5\}\). A proper partition of this kind has a
singleton extreme block, where one of the equations cannot vanish.
The involution \(\iota_b\) reverses the blocks, and no ordered
partition of length at least two equals its reversal.
The faithful commuting automorphisms have relatively prime orders
five and two. The free quotient in characteristic zero is therefore
smooth projective and the projection is a finite \'etale torsor
of degree ten. The preceding equations and generators identify
the quotient with the one in \cite[\S6.1]{Fu}.
\end{proof}

\subsection{Statement of the main theorem}\label{claim}
The source of the correspondence is the modular curve of level
fourteen, with its degree-one projector.
Let \(E=\mathrm X_0(14)\) be the smooth projective modular curve over
\(\Q\) for cyclic subgroups of order fourteen, with cusp \(O_E=\infty\).
We give its elliptic equation in Section~\ref{isogeny}.
Write \(\Delta_E\) for its diagonal and put
\[
 \pi_E^1=[\Delta_E]-[\{O_E\}\times E]-[E\times\{O_E\}]
                        \ \in\CH^1(E\times E).
\]
The first subtracted correspondence sends the degree-zero class
\(1\) to itself and kills positive degrees, since restriction to
the source point kills them. The second sends a degree-two class
to its integral times the class of \(O_E\), killing lower degrees.
They are thus the projectors onto degrees zero and two. To check orthogonality in Chow, their two mixed
compositions have, respectively, a contracted middle curve and
the product of two point classes on the middle curve, both zero.
Each square is itself by the degree-one property of \(O_E\).
Thus \(\pi_E^1\) is a self-transpose idempotent. The notation
\(h^1(E)\) denotes the summand of the Chow motive of \(E\) cut
out by \(\pi_E^1\). We use the correspondence convention in which
a codimension-two cycle on \(E\times X\) gives a morphism
\(h(E)(-1)\to h(X)\). Splitting an idempotent means taking its
image in the category of Chow motives with the indicated coefficients.

\begin{theorem}[Modular correspondence]\label{main}
For the quotient \(X\) of Section~\ref{mark}, the threefold of \cite[Conjecture~10.1]{Fu} at \(t_*=-1/7\), there exists a cycle
\(Z\in\CH^2(E\times_{\Q} X;R)\) such that
\[
 Z_*:H^1(E)(-1)\longrightarrow H^3(X)
\]
is injective, with complexified image \(H^{2,1}(X)\oplus H^{1,2}(X)\).
Its pairing multiplier is given by
\begin{equation}\label{goal}
        \langle Z_*\alpha_1,Z_*\alpha_2\rangle_X
             =-7\langle\alpha_1,\alpha_2\rangle_E
               \qquad(\alpha_1,\alpha_2\in H^1(E)).
\end{equation}
Define \(\Gamma=Z\circ\pi_E^1\) and
\(\Gamma^\dagger=\pi_E^1\circ\transpose Z\).
Then \(\Pi_g=-\Gamma\circ\Gamma^\dagger/7\) is an idempotent in
\(\CH^3(X\times X;R')\) with image isomorphic to \(h^1(E)(-1)\)
over \(R'\).
\end{theorem}

\comparison
The assertion of \cite[Conjecture~10.1]{Fu} follows already from the
existence of the cycle over \(\Q\) and a nonzero Betti action after
tensoring the coefficients with \(\Q\).
Fu proves the rational projector criterion in \cite[Proposition~9.1]{Fu}.
Xiao and Wu construct the Hodge splitting and discuss the base
involution in \cite[Theorem~2.1.1 and \S6.2]{XW}. Their argument
does not require a relative algebraic cycle over the graph of that
involution. Here such a cycle transfers a cylinder class into a
direction surviving the order-ten quotient. Its construction is
independent of the conjectural modular decomposition of \(H^3(X)\).

\subsection{Method of proof}\label{method}
The cycle is first built on the cover \(Y_b\), and its image on \(X\)
is computed through the identity \(q^*q_*=10(e_5)_*\) of
Lemma~\ref{tan:transfer}. The proof has four steps.
First, Sections~\ref{tangent} and~\ref{cup} compute deformation
coordinates on \(Y_b\) and the cup product of the residue \(\eta_u\) of
a pencil \(S_u\) of quartic K3 surfaces.
Second, Sections~\ref{degree}--\ref{desc} relate the two surfaces
\(S_v\) and \(S_u\), where \(v=64/u\), through Kummer surfaces of
Jacobians of genus-two curves. The resulting correspondence
\(\mathcal C_{\rm K3}\) has coefficients in \(R\) and multipliers \(u/8\) and
\(8/u\) on two-forms (Proposition~\ref{k3trace}).
Third, Section~\ref{transport} spreads \(\mathcal C_{\rm K3}\) over the graph
of an involution \(\Psi\) of the parameter plane with fixed point
\(b\). Its fibre \(\mathcal T_b\) at \(b\) acts on a plane of deformation
directions by an explicit matrix.
Fourth, Sections~\ref{cylinder}--\ref{finish} compose the cylinder
\(\gamma\) over a plane cubic \(C\), the modular isogeny
\(\psi\colon E\to C\), the projector \(e_4\), the cycle \(\mathcal T_b\) and the
quotient map. This gives \(Z\) and the multiplier \(-7\). Section~\ref{integral}
treats the denominators. Figure~\ref{fig:deps} records the
dependencies among the main results.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,
res/.style={draw=ink!70,rounded corners=2pt,align=center,inner sep=2.5pt,
font=\footnotesize,text width=23mm,minimum height=9mm},
thm/.style={res,very thick,draw=ink},
lit/.style={res,dashed},
sec/.style={res,fill=black!6},
edge/.style={->,ink,semithick}]
\node[res] (L21) at (-5.8,0) {Lemma~\ref{tan:transfer}\\ deformation coordinates};
\node[res] (L35) at (-2.9,0) {Lemmas \ref{cup:quartic}--\ref{yuk}\\ residue pairing};
\node[res] (P41) at (0,0) {Prop.~\ref{deg8}\\ degree eight};
\node[res] (P54) at (2.9,0) {Prop.~\ref{collision}\\ Kummer model at the collision};
\node[lit] (KUM) at (5.8,0) {Kumar's theorem};
\node[res] (L55) at (1.45,-1.7) {Lemma~\ref{field}\\ field of\\ definition};
\node[res] (P72) at (-1.45,-3.4) {Prop.~\ref{k3trace}\\ trace on K3 surfaces};
\node[res] (P63) at (4.35,-3.4) {Prop.~\ref{deg64}\\ degree 64};
\node[res] (P81) at (-2.9,-5.1) {Prop.~\ref{family}\\ relative cycle};
\node[res] (L92) at (1.45,-5.1) {Lemma~\ref{cyl}\\ elliptic cylinder};
\node[res] (P101) at (4.35,-5.1) {Prop.~\ref{mod6}\\ modular isogeny};
\node[sec] (S11) at (0,-6.8) {Section~\ref{finish}\\ cycle \(Z\), multiplier \(-7\)};
\node[thm] (T121) at (-1.45,-8.5) {Theorem~\ref{integthm}\\ integral statements};
\node[thm] (T13) at (2.9,-8.5) {Theorem~\ref{main}\\ main theorem};
\node[res] (C122) at (-4.35,-10.2) {Corollary~\ref{ruled}\\ no elliptic ruled divisor};
\node[res] (P123) at (1.45,-10.2) {Prop.~\ref{int:crystal}\\ crystalline lattice};
\draw[edge] (KUM)--(P54);
\draw[edge] (P41)--(L55);
\draw[edge] (P54)--(L55);
\draw[edge] (L55)--(P63);
\draw[edge] (L55)--(P72);
\draw[edge] (L35)--(P72);
\draw[edge] (P63)--(P72);
\draw[edge] (P72)--(P81);
\draw[edge] (L21.south) |- (P81.west);
\draw[edge] (L21.south) |- (S11.west);
\draw[edge] (P81)--(S11);
\draw[edge] (L92)--(S11);
\draw[edge] (P101)--(S11);
\draw[edge] (S11)--(T121);
\draw[edge] (S11)--(T13);
\draw[edge] (T121)--(T13);
\draw[edge] (T121)--(C122);
\draw[edge] (T121)--(P123);
\end{tikzpicture}
\caption{Dependencies among the main results. An arrow points from a
result to an argument that uses it, and transitive arrows are omitted.
Thick frames mark the theorems, the shaded box the construction of
Section~\ref{finish}, and the dashed frame a result from the
literature, namely \cite[Theorem~11]{K}. Lemmas used only inside one
of the displayed proofs are not shown: Lemmas~\ref{d8:bl}
and~\ref{d8:four} enter Proposition~\ref{deg8},
Lemmas~\ref{km:invariants}--\ref{km:specialize} enter
Proposition~\ref{collision} and Lemma~\ref{field},
Lemmas~\ref{mid:norm} and~\ref{mid:two} enter
Proposition~\ref{deg64}, Lemma~\ref{mid:graph} enters
Proposition~\ref{k3trace}, and Lemma~\ref{ell:plane} enters
Lemma~\ref{cyl} and Proposition~\ref{mod6}. Lemmas~\ref{base:smooth}
and~\ref{base:free} are used throughout.}
\label{fig:deps}
\end{figure}

Compositions of cycles are read from right to left. The two independent numerical
checks on the normalization are the product of the degrees on K3
surfaces and a self-intersection on the threefold.

\subsection{Notation}\label{notation}
Table~\ref{tab:notation} groups the global symbols by the space on which
they live, and its right column points to the section where each is
defined. Affine coordinates on a named curve carry its name
as a subscript, as \(x_C,y_C\) and \(x_E,y_E\). Every other symbol that is
not listed is local: it is introduced inside one proof, computation or
change of coordinates and is not used outside it. This applies in
particular to sans-serif and fraktur letters, to \(\lambda,\mu,\theta\),
and to \(\epsilon\) as a sign or as a dual number. The congruence
subgroup \(\Gamma_0(14)\) of Section~\ref{isogeny} is unrelated to the
correspondence \(\Gamma\), whose notation follows
\cite[Proposition~9.1]{Fu}.

\begingroup\small
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}p{44mm}p{82mm}r@{}}
\caption{Global notation.}\label{tab:notation}\\
\toprule
Notation & Meaning & Section\\
\midrule
\endfirsthead
\toprule
Notation & Meaning & Section\\
\midrule
\endhead
\bottomrule
\endlastfoot
\(R,R'\) & Coefficient rings of the cycle and retraction & \ref{conventions}\\
\(V_5,\mathscr L_\pm,\mathscr E_J\) & Toric fivefold, its two line bundles and boundary divisors & \ref{toric}\\
\(B,\xi=(s,M),A,D_j,\mathcal Y\) & Parameter open, sum of parameters, discriminants and family & \ref{familybase}\\
\(b,t_*,Y_b,G,q,X\) & Marked point and parameter, cover, deck group and quotient & \ref{mark}\\
\(E,O_E,\pi_E^1\) & Modular curve \(\mathrm X_0(14)\), origin and degree-one projector & \ref{claim}\\
\(\Theta_U,\Omega_\xi,\kappa,e_4,e_5\) & Tangent sheaf, ordered residue, tangent isomorphism and sign projectors & \ref{tangent}\\
\(u,v,K,\phi,\Sigma_u,S_u,\eta_u\) & Pencil parameters, field, torus function, quartic, resolution and residue & \ref{cup}\\
\(\mathfrak Y(u),P_0(u),C_{\mathfrak Y}\) & Derivative pairing, its denominator and its constant & \ref{cup}\\
\(k,T,D(T),B_0(T),g(T),\mathcal A_u\) & Base coordinate, coefficients and Weierstrass surface & \ref{degree}\\
\(h,H_h,J_h,N_h,\widetilde{\mathcal A}_u\) & Parameter, genus-two curve, Jacobian, Kummer surface and smooth elliptic model & \ref{kumar}\\
\(\mathsf I_j,\mathsf J_j,I_n,I_n^*\) & Original and scaled invariants, then Kodaira types & \ref{kumar}\\
\(L,F_v,F_u\) & Extension and maps of degree eight & \ref{kumar}\\
\(E_{r,\epsilon},\mathcal N_r,\mathcal I_r,\Upsilon\) & Elliptic quotients, norm, sum of pullbacks and map of degree 64 & \ref{middle}\\
\(\mathcal D_L,\mathcal C_{\rm K3}\) & Composite over \(L\) and normalized trace over \(K\) & \ref{desc}\\
\(\Psi,\mathcal T,\mathcal \mathcal T_b\) & Base involution, relative cycle and refined fibre & \ref{transport}\\
\(\Phi,\dd\Psi_b,\mathscr P,U_{\rm tan}\) & Tangent embedding, base derivative, plane and action in two coordinates & \ref{transport}\\
\(C,\tau_{45},\mathcal D_{45},\gamma\) & Plane cubic, transposition, cylinder and its class & \ref{cylinder}\\
\(\psi\) & Isogeny from \(E\) to \(C\) of degree six & \ref{isogeny}\\
\(\mathbf d,\mathbf 1,\Pi_{45}\) & Cylinder direction, constant column and transposition projector & \ref{finish}\\
\(\mathcal C_q,Z,\Gamma,\Gamma^\dagger,\Pi_g\) & Composite, final cycle, projected maps and Chow projector & \ref{claim}, \ref{finish}\\
\(H_{\Z},V_g,L_g,\lambda_g\) & Free lattice, rational plane, integral plane and pairing index & \ref{integral}\\
\end{longtable}
\endgroup

\section{Deformation coordinates and the group average}\label{tangent}
To detect a nonzero class after applying \(q_*\) we compute in five
coordinates on \(H^{2,1}(Y_b)\). The distinction between a permutation
on the deformation parameters and the same permutation on cohomology
is essential. We give the calculation behind \cite[Proposition~6.1]{Fu},
including the restrictions of the toric bundles and the sign of the
volume.

\subsection{The normal sequence on the cover}
The first-order deformations of the cover form a quotient of the
global normal sections by the infinitesimal torus action. Both spaces
are computed from the Koszul resolution.
Write \(Y=Y_b\) within this subsection. For a line bundle \(\mathscr L\)
on \(V_5\), let \(\mathscr L|_Y\) denote its restriction.
The tangent sheaf of a smooth variety \(U\) is denoted by \(\Theta_U\).
The cohomology calculation uses the following restrictions obtained from
\eqref{toric:kos}. We claim
\begin{align}
 H^0(Y,\mathscr L_\pm|_Y)
   &= H^0(V_5,\mathscr L_\pm)/\C f_\pm ,
          & h^0(Y,\mathscr L_\pm|_Y)&=5, \label{tan:res}\\
 h^0(Y,\mathcal O_{V_5}(\mathscr E_J)|_Y)&=1,
          &h^1(Y,\mathcal O_{V_5}(\mathscr E_J)|_Y)&=0 .
          \label{tan:bound}
\end{align}
All dimensions in this subsection are taken over \(\C\).
For \eqref{tan:res}, twist the Koszul resolution by \(\mathscr L_+\).
Its left term is the acyclic bundle \(\mathscr L_-^{-1}\).
The next term is the sum of the structure sheaf and
\(\mathscr L_+\otimes\mathscr L_-^{-1}
=\omega_{V_5}\otimes\mathscr L_+^2\).
The latter is acyclic by Serre duality and the vanishing for
\(\mathcal O_{\PP^5}(-2)\) under \(\pi_+\).
The map on the remaining space of constants sends \(1\) to the
defining section. This proves the quotient formula. The six
sections are the six coordinate monomials by the projection
formula. The other sign follows by inversion.

For \eqref{tan:bound} put \(J^{\rm c}=I\setminus J\).
The star of the ray of \(J\) sorts entries inside the two blocks
independently, so \(\mathscr E_J=V(J)\times V(J^{\rm c})\).
Write \(\mathscr L_{\pm,J}\) for the corresponding simplex bundles
on a smaller factor, trivial when the factor is a point.
Here \(\boxtimes\) means the tensor product of the two pullbacks.
At a general point of the ray the first homogeneous system uses
only \(J^{\rm c}\), and the reciprocal one only \(J\).
Consequently
\[
 \mathscr L_+|_{\mathscr E_J}=\mathcal O\boxtimes\mathscr L_{+,J^{\rm c}},
 \qquad
 \mathscr L_-|_{\mathscr E_J}=\mathscr L_{-,J}\boxtimes\mathcal O .
\]
These identities hold on the entire divisor, since the corresponding
morphisms agree on a dense open and their targets are separated.
By adjunction on \(\mathscr E_J\) and \eqref{toric:adj} on all
three toric varieties, its normal line is
\(\mathscr L_{+,J}^{-1}\boxtimes\mathscr L_{-,J^{\rm c}}^{-1}\).
It is acyclic by K\"unneth, since at least one factor has positive
dimension. The divisor sequence now gives
\(H^i(\mathcal O_{V_5}(\mathscr E_J))=H^i(\mathcal O_{V_5})\).
The sequence for \(-\mathscr E_J\) gives acyclicity, since restriction
is an isomorphism on constants and the divisor has no higher
structure-sheaf cohomology. Duality therefore gives acyclicity
of \(\omega_{V_5}(\mathscr E_J)\).

Finally restrict
\(\mathcal O_{V_5}(\mathscr E_J)\otimes\mathscr L_\pm^{-1}\)
to the divisor. For the two signs the results are respectively
\[
 \mathscr L_{+,J}^{-1}\boxtimes\omega_{V(J^{\rm c})},
 \qquad
 \omega_{V(J)}\boxtimes\mathscr L_{-,J^{\rm c}}^{-1}.
\]
If the inverse simplex bundle lies on a positive-dimensional
factor, it has no cohomology. Otherwise the other factor has
dimension four, and its canonical bundle contributes only in degree
four. The divisor sequence gives vanishing through degree three
on the ambient space as well. In the twisted Koszul resolution
the left term is acyclic and the middle term vanishes through
degree three. It follows that the restriction from the ambient
\(\mathcal O_{V_5}(\mathscr E_J)\) induces isomorphisms in
degrees zero and one, proving \eqref{tan:bound}.

There are \(2^6-2=62\) rays, and the character lattice has rank five.
The toric Euler sequence restricted to \(Y\) is therefore
\[
 0\longrightarrow\mathcal O_Y^{57}
 \longrightarrow\bigoplus_{\varnothing\ne J\subsetneq I}
                  \mathcal O_{V_5}(\mathscr E_J)|_Y
 \longrightarrow \Theta_{V_5}|_Y\longrightarrow0 .
\]
Using \eqref{tan:bound} and \(H^1(\mathcal O_Y)=H^2(\mathcal O_Y)=0\)
gives \(h^0(\Theta_{V_5}|_Y)=5\), \(h^1(\Theta_{V_5}|_Y)=0\).
The Lie algebra of the dense torus supplies all five sections,
since a nonzero invariant field is nonvanishing on that torus.
Set \(D_{\rm par}=\C^6/\C(1,1,1,1,1,1)\).
Divide each coefficient variation by its nonzero coefficient.
Then \eqref{tan:res} identifies the global normal sections with
\(D_{\rm par}\oplus D_{\rm par}\). The normal exact sequence is
\[
 0\longrightarrow \Theta_Y\longrightarrow \Theta_{V_5}|_Y
 \longrightarrow\mathscr L_+|_Y\oplus\mathscr L_-|_Y
 \longrightarrow0 .
\]
A logarithmic torus field of entries \(w_i\) differentiates \(X_i\)
and \(1/X_i\) by \(w_i\) and \(-w_i\) times the original monomials.
Hence the induced map is \(w\mapsto(w,-w)\).
It is injective. Taking cohomology gives
\begin{equation}\label{tan:ks}
 H^1(Y,\Theta_Y)=
 (D_{\rm par}\oplus D_{\rm par})/\{(w,-w):w\in D_{\rm par}\}
 \ \simeq\ D_{\rm par},\qquad [(w_+,w_-)]\longmapsto w_++w_- .
\end{equation}
The Kodaira--Spencer map is the connecting map on normal
variations, up to the common sign convention for moving equations.
One sees this by lifting a normal section to local ambient fields.
Their pairwise differences represent both the gluing cocycle of the
infinitesimal deformation and its connecting class. With the first
equation fixed, the class of \((0,w_-)\) is arbitrary. Subtracting
the zeroth entry selects a unique representative with entry zero
at index zero, leaving five coordinates.

\subsection{A fixed orientation of the residue}
Permutations and the involution act on the holomorphic volume with
signs, so the volume form is fixed explicitly.
Put \(X_4=1\), let \(z=X_5\), and define the three-form
\(\nu_Y=\dd\log X_1\wedge\dd\log X_2\wedge\dd\log X_3\).
Fix the logarithmic measure
\[
          \mu_Y=-\dd\log X_0\wedge\dd\log z\wedge\nu_Y .
\]
Our residue convention removes \(\dd f_+/f_+\) first and then
\(\dd f_-/f_-\) from the front of a wedge product. Put
\[
           \Omega_\xi=\Res_{f_-=0}\Res_{f_+=0}
                         \frac{\mu_Y}{f_+ f_-}.
\]
The chart expressions for the two sections show that their product
as a torus function has a simple pole along each toric boundary
divisor before accounting for the zero divisors of the sections.
Indeed the product of the chosen normalizing monomials is
\(X_{i_5}/X_{i_0}=(\lambda^{\rm tor}_1\cdots\lambda^{\rm tor}_5)^{-1}\).
The same factor occurs in \(\mu_Y\) expressed in chart differentials,
up to sign. The quotient thus has the usual regular numerator in
the local double-residue formula. Transversality makes the residue
a nowhere vanishing volume on the complete intersection.

For tangent calculations near \(b\) allow the last five coefficients
of the second equation to vary independently, keeping the zeroth
coefficient \(-7\) fixed. This gives a smooth family after shrinking
by properness and openness of smoothness. Let \(\nabla\) denote the Gauss--Manin connection, the flat
connection induced by locally constant Betti classes under de Rham
comparison. Let \(\delta\in\C^5\) record the five logarithmic
variations with the zeroth coordinate fixed. In the coordinates
of \eqref{tan:ks}, define
\begin{equation}\label{tan:kappa}
 \kappa:\C^5\longrightarrow
       F^2H^3(Y_b)_\C/F^3H^3(Y_b)_\C=H^{2,1}(Y_b),\qquad
 \delta\longmapsto[\nabla_\delta\Omega]_b .
\end{equation}
By Griffiths transversality the derivative lies in \(F^2\).
Brackets denote reduction modulo \(F^3\). A unit change of the local generator with value one
at \(b\) contributes only to \(F^3\). In particular the use of the
unnormalized family \eqref{Y} gives the same map when its parameter
tangents are expressed in the normalized coordinates.
The differential of the top Hodge line is contraction of the
Kodaira--Spencer class with \(\Omega_b\), up to the same fixed
sign in all directions. In local lifts of a base field, the
difference of the lifts on overlaps is the tangent cocycle just
described. Contracting these differences into the volume gives
the degree-one \v Cech cocycle of two-forms for the derivative
modulo the top step. Since \(\Theta_{Y_b}\simeq\Omega^2_{Y_b}\) by
contraction with a nowhere vanishing three-form, \eqref{tan:ks}
makes \(\kappa\) an isomorphism.

\subsection{Sign projectors and the transfer identity}
Two averaging projectors control the passage to the quotient. The
full one computes \(q^*q_*\), and the partial one produces the plane
of directions on which the transport of Section~\ref{transport} is
computed.
For \(j=4,5\), let \(\mathfrak S_j\) permute the indices \(1,\ldots,j\)
and fix all other indices. Define
\[
 e_j=\frac1{j!}\sum_{\sigma\in\mathfrak S_j}
          \operatorname{sgn}(\sigma)[\sigma]\in\CH^3(Y_b\times Y_b)_{\Q}.
\]
The coefficients of \(e_4\) lie in \(R\), since \(4!=24\).
Inversion of permutations preserves signs, so each projector is
self-transpose. In the square of the sum, every product occurs
\(j!\) times with its own sign, proving idempotence.

\begin{lemma}\label{tan:transfer}
In the coordinates of \(\kappa\) the action of \(e_j\) replaces
the first \(j\) entries by their mean and leaves the others fixed.
On \(H^3(Y_b)\) one has
\begin{equation}\label{qq}
                      q^*q_*=10(e_5)_* .
\end{equation}
The Hodge numbers of \(H^3(X)\) in degrees \((3,0),(2,1),(1,2),(0,3)\)
are all one.
\end{lemma}
\begin{proof}
Let \(P_\sigma\) be the permutation matrix acting by
\((P_\sigma\delta)_i=\delta_{\sigma^{-1}(i)}\).
A permutation of the last five coordinates sends the full
coefficient family to itself over the corresponding permutation of
the parameters. It acts on the quotient of the six-dimensional
coordinate space by the diagonal with determinant
\(\operatorname{sgn}(\sigma)\), since the diagonal is fixed pointwise.
Thus it acts on the logarithmic measure by this sign. The ordered
equations are carried to the corresponding ordered equations.
For forward graph action on cohomology one obtains
\[
  [\sigma]_*\Omega_b=\operatorname{sgn}(\sigma)\Omega_b,\qquad
  [\sigma]_*\kappa(\delta)=
          \operatorname{sgn}(\sigma)\kappa(P_\sigma\delta).
\]
The second formula follows by differentiating the identity of
volumes in the family, using the inverse pullback for forward action.
The two signs in \(e_j\) cancel. Each of the \(j\) indices appears in
each slot \((j-1)!\) times, giving the mean.

Inversion is an automorphism over the identity of the full
coefficient family because the coefficients in its formula vary with
the base. It acts on the relative measure by \((-1)^5\) and interchanges
the two residue factors, contributing another \(-1\). Hence it fixes
the volume. Its action on cohomology is horizontal since it comes
from a relative morphism. Differentiation in all five directions
and \eqref{tan:kappa} show that it fixes \(H^{2,1}\).
Complex conjugation gives the two other types.

Finally \(Y_b\times_XY_b\) is the disjoint union of the ten deck
graphs, since \(q\) is a torsor. Flat base change gives
\(q^*q_*=\sum_{\sigma\in G}[\sigma]_*\) and \(q_*q^*=10\,\id\).
On \(H^{2,1}\) the first sum equals \(2\sum_{i=0}^4P_{\varrho}^i\)
in our coordinates. This is ten times the mean on all five entries.
On the volume it is multiplication by ten since the five-cycle is
even. The conjugate types give \eqref{qq} on all of \(H^3\).
Thus \(q^*\) identifies \(H^3(X)\) with the invariants, of dimension
one in each type. The identity with \(10(e_5)_*\) concerns this
cohomology group. Only the deck-graph formula was used in Chow.
\end{proof}

\section{The cup product of the quartic residue}\label{cup}

The normalization of the correspondence will use the ratio of two cup
products. We compute the product on the smooth projective surface, since
the restriction to the open torus can lose divisor classes. Write
\(K=\Q(u)\), where \(u\) is an indeterminate, and put \(v=64/u\).
A subscript \(v\) on an object of the pencil denotes substitution by this
automorphism of \(K\). In projective coordinates \(U_0,\ldots,U_3\), let
\(\mathfrak s_i\) be the elementary symmetric functions of degree \(i\). Set
\[
 \Sigma_u=\{\mathcal F_{\Sigma,u}=0\}\subset\PP^3_K,\qquad
 \mathcal F_{\Sigma,u}=\mathfrak s_1\mathfrak s_3-u\mathfrak s_4 .
\]
For a simple pole along \(f=0\), the residue of
\((\dd f/f)\wedge\theta+\theta'\), with \(\theta,\theta'\) regular,
is \(\theta|_{f=0}\). On the torus \(\mathbb T=\{\mathfrak s_4\ne0\}\subset\PP^3_K\), use
\[
 \phi=\Big(\sum_{i=0}^3 U_i\Big)\Big(\sum_{i=0}^3 U_i^{-1}\Big),\qquad
 \nu=\bigwedge_{i=1}^{3}\dd\log(U_i/U_0),\qquad
 \eta_u=\Res_{\phi=u}\frac{\nu}{\phi-u}.
\]
We write \(S_u\) for the strict transform of \(\Sigma_u\) in the blowup
of its ten nodes in \(\PP^3_K\). We first verify this description and
construct a nondegenerate space of divisors on \(S_u\).

\subsection{The resolution and nineteen divisor classes}

We need to bound the dimension of the space in which the first two
derivatives of the residue lie. It will suffice to exhibit a subspace of
dimension nineteen with a nonsingular intersection matrix.

\begin{lemma}\label{cup:quartic}
The surface \(S_u\) is a smooth projective K3 surface. The form
\(\eta_u\) extends to a generator of \(H^0(S_u,\Omega^2_{S_u/K})\).
The blowup construction works in a smooth projective family over
\(\mathbb A^1_{\Q}\setminus\{0,4,16\}\).
\end{lemma}
\begin{proof}
Let \(\mathbf e_i\) be the coordinate vectors numbered from zero.
On the torus, the product defining \(\phi\) is nonzero along the generic
fibre. A critical point there satisfies
\[
 U_i\sum_j U_j^{-1}-U_i^{-1}\sum_j U_j=0\qquad(0\le i\le3).
\]
The sum of the four equations is identically zero, as required on the
projective torus. If \(\sum_jU_j^{-1}=0\), the equations force
\(\sum_jU_j=0\), and the critical value is \(\phi=0\). Otherwise all four
squares \(U_i^2\) equal \(\sum_jU_j/\sum_jU_j^{-1}\). After a common
rescaling the coordinates are signs, and \(\phi=(4-2n_-)^2\) when
\(n_-\) of them are negative. The critical values are therefore
\(0,4,16\). At a point of the quartic with exactly one zero coordinate,
\(\mathfrak s_3\ne0\) and \(\mathfrak s_1=0\). Differentiating in any of the
nonzero coordinates gives \(\mathfrak s_3\ne0\). At a point with exactly two
zero coordinates and remaining coordinates \(U_i,U_j\), the two normal
partials are both \((U_i+U_j)U_iU_j\). The singular points are thus
\[
 \mathbf p_i=[\mathbf e_i],\qquad \mathbf p_{ij}=[\mathbf e_i-\mathbf e_j]\quad(i<j).
\]
For a vertex use the chart \((1,\lambda_1,\lambda_2,\lambda_3)\), up to permutation.
At the second kind of point use \((1,-1+\lambda_1,\lambda_2,\lambda_3)\). The
quadratic parts of the two equations are respectively
\[
 \lambda_1\lambda_2+\lambda_1\lambda_3+\lambda_2\lambda_3,\qquad
 -(\lambda_1+\lambda_2+\lambda_3)(\lambda_2+\lambda_3)+u\lambda_2\lambda_3.
\]
The two Hessians have determinants \(2\) and \(2u\). Each exceptional
plane in the ambient blowup consequently cuts out a smooth conic on the
strict transform. In every blowup chart the equation on that plane is
the tangent conic, whose gradient along the plane is nonzero there.
This proves smoothness in the fibre directions over the stated base.

The quartic is geometrically integral, since a multiple component or the
intersection of two surface components would give a positive-dimensional
singular locus. It is normal by the hypersurface criterion for normality.
In the ambient blowup \(\mathcal V\) the discrepancy of each exceptional
plane is two, equal to the multiplicity of the quartic there. Hence
\(\mathcal O_{\mathcal V}(S_u)\simeq\omega_{\mathcal V}^{-1}\). Adjunction gives \(\omega_{S_u}\simeq
\mathcal O_{S_u}\). The exact sequence
\[
 0\longrightarrow\omega_{\mathcal V}\longrightarrow
 \mathcal O_{\mathcal V}\longrightarrow\mathcal O_{S_u}
 \longrightarrow0
\]
and Serre duality give \(H^1(S_u,\mathcal O_{S_u})=0\), since the
blowup of projective space at points has vanishing higher cohomology
of its structure sheaf. This proves the K3 assertion. On \(U_0=1\)
we have
\[
 \frac{\nu}{\phi-u}
 =\frac{\dd U_1\wedge\dd U_2\wedge\dd U_3}{\mathcal F_{\Sigma,u}(1,U_1,U_2,U_3)}.
\]
The degree four of the denominator cancels the order-four pole of
the numerator at infinity. The discrepancy calculation shows that
the pullback has divisor \(-S_u\). Its residue is therefore regular
and nowhere zero.
\end{proof}

A class in a family is horizontal if its covariant derivative
for the Gauss--Manin connection vanishes. In particular a relative
divisor restricts to horizontal classes, since its first Chern
class is a global cohomology class. We allow a finite separable
extension of the parameter field, or equivalently an \'etale
base change after shrinking the base.

\begin{lemma}\label{cup:lattice}
Over the extension given by \(\mathsf r+\mathsf r^{-1}=u-2\), there are nineteen
horizontal divisor classes on \(S_u\) whose intersection matrix has
determinant \(216\).
\end{lemma}
\begin{proof}
In addition to the ten exceptional conics, take the six strict transforms
of the coordinate lines \(\mathsf C_{ij}=\{U_i=U_j=0\}\), with distinct
indices, and the three strict transforms of the lines
\[
 \Lambda_j=\{U_0+U_j=0,\ U_{i}=\mathsf rU_{l}\},\qquad
 \{i,l\}=\{1,2,3\}\setminus\{j\},\quad i<l,\quad 1\le j\le3 .
\]
The coordinate lines lie on the quartic. On the torus of \(\Lambda_j\)
the two cancelling coordinates give
\(\phi=(\mathsf r+1)(\mathsf r^{-1}+1)=u\). All nineteen curves are smooth rational
curves of self-intersection \(-2\) by adjunction. The conics are
disjoint. If the endpoints of a coordinate line are \(\mathbf p_i,\mathbf p_l\),
it passes through precisely the nodes \(\mathbf p_i,\mathbf p_l,\mathbf p_{il}\), with
the pair of subscripts of \(\mathbf p_{il}\) taken in increasing order. Distinct coordinate
lines either miss one another or meet at a vertex. Each \(\Lambda_j\)
contains only the node \(\mathbf p_{0j}\), and its other boundary point is
a smooth point on \(\mathsf C_{0j}\), since \(\mathsf r\ne0,-1\).
Distinct lines through the same node have different directions in
the exceptional plane. A line through a node meets the conic with
multiplicity one, as the ideal of the node restricts to the ideal of
a reduced point on the line.

The lines \(\Lambda_1\) and \(\Lambda_2\) meet at \([1,-1,-1,-1/\mathsf r]\), and
\(\Lambda_2\) and \(\Lambda_3\) meet at \([1,-\mathsf r,-1,-1]\). The lines
\(\Lambda_1\) and \(\Lambda_3\) would meet only if \(\mathsf r^2=1\), which is excluded by
\(u\ne0,4\).
Distinct lines meeting at a smooth point have distinct tangents.
These incidences account for all the nonzero off-diagonal intersections.
In particular \(\Lambda_j\) has intersection number one with the conic
over \(\mathbf p_{0j}\) and with \(\mathsf C_{0j}\), and zero with the other
conics and coordinate lines.

Here is a determinant computation using only blocks of size at most
six. Index each coordinate line by its pair of endpoints, so that
\(\mathsf C_{ij}\) carries the complementary pair
\(\{0,1,2,3\}\setminus\{i,j\}\), and order the pairs as
\(01,02,03,23,13,12\). Index the conics by the four vertices and then by
the six nodes \(\mathbf p_{ij}\), with their pairs in the same order.
The basis is ordered as follows: the four vertex conics, the six conics
over the nodes \(\mathbf p_{ij}\), the six coordinate lines, and
\(\Lambda_1,\Lambda_2,\Lambda_3\). Thus \(\mathsf C_{01},\mathsf C_{02},
\mathsf C_{03}\), which meet \(\Lambda_1,\Lambda_2,\Lambda_3\), are the
last three coordinate lines. Write \(\mathrm{Id}_n\) for the identity matrix of size \(n\)
and \(\mathsf J_3\) for the all-ones matrix of size three. Set
\[
 \mathsf A=\begin{pmatrix}0&1&0\\1&0&1\\0&1&0\end{pmatrix},\quad
 \mathsf F_1=\begin{pmatrix}\mathrm{Id}_3\\0\end{pmatrix},\quad
 \mathsf F_2=\begin{pmatrix}0\\\mathrm{Id}_3\end{pmatrix}.
\]
Let \(\mathsf N\) be the \(4\)-by-\(6\) vertex-edge incidence matrix, with one
in each of the two endpoint rows of a column and zero elsewhere.
In the order just specified the matrix is
\[
 \begin{pmatrix}
 -2\mathrm{Id}_{4}&0&\mathsf N&0\\
 0&-2\mathrm{Id}_{6}&\mathrm{Id}_{6}&\mathsf F_1\\
 \transpose\mathsf N&\mathrm{Id}_{6}&-2\mathrm{Id}_{6}&\mathsf F_2\\
 0&\transpose \mathsf F_1&\transpose \mathsf F_2&-2\mathrm{Id}_3+\mathsf A
 \end{pmatrix}.
\]
The Schur complement of the first ten rows and columns is
\(\frac12\left(\begin{smallmatrix}\mathsf D&\mathsf F\\
 \transpose \mathsf F&-3\mathrm{Id}_3+2\mathsf A\end{smallmatrix}\right)\), where
\[
 \mathsf D=\transpose\mathsf N\,\mathsf N-3\mathrm{Id}_6
   =\begin{pmatrix}\mathsf J_3-2\mathrm{Id}_3&\mathsf J_3-\mathrm{Id}_3\\ \mathsf J_3-\mathrm{Id}_3&\mathsf J_3-2\mathrm{Id}_3\end{pmatrix},
 \qquad \mathsf F=\mathsf F_1+2\mathsf F_2=\begin{pmatrix}\mathrm{Id}_3\\2\mathrm{Id}_3\end{pmatrix}.
\]
On pairs \((x,x)\) and \((x,-x)\), the actions of \(\mathsf D\) are
\(2\mathsf J_3-3\mathrm{Id}_3\) and \(-\mathrm{Id}_3\). Hence \(\det \mathsf D=-27\), and decomposition
of \((x,2x)\) into those two subspaces gives
\[
 \transpose\mathsf F\,\mathsf D^{-1}\mathsf F
   =\tfrac92(2\mathsf J_3-3\mathrm{Id}_3)^{-1}-\tfrac12 \mathrm{Id}_3=\mathsf J_3-2\mathrm{Id}_3 .
\]
The Schur complement of the block \(\tfrac12\mathsf D\) in this matrix
of size nine is \(\tfrac12(-\mathrm{Id}_3+2\mathsf A-\mathsf J_3)\), and
\(\det(-\mathrm{Id}_3+2\mathsf A-\mathsf J_3)=-4\). Multiplying the
determinants of the three diagonal pieces gives
\[
 (-2)^{10}\cdot2^{-6}\det\mathsf D\cdot2^{-3}(-4)
   =(-2)^{10}2^{-9}(-27)(-4)=216 .
\]
All curves spread over the finite \'etale base obtained by adjoining
\(\mathsf r\) and shrinking if necessary. Their relative classes are horizontal,
since they restrict from the first Chern classes of line bundles on
the total space.
\end{proof}

\subsection{The variation of the holomorphic line}

We next show that the derivative of the residue is nonzero modulo
the holomorphic line. The nineteen classes in Lemma~\ref{cup:lattice}
then determine the dimension of the space in which its square is taken.
Use \(\partial_u=\dd/\dd u\) and write \(\nabla_u=\nabla_{\partial_u}\)
for the Gauss--Manin connection in this direction. Write
\((\ ,\ )\) for the de Rham cup product followed by the trace on
\(H^4_{\rm dR}(S_u/K)\). This is a horizontal symmetric pairing in
degree two. Define
\[
 \mathfrak Y(u)=(\eta_u,\nabla_u^2\eta_u).
\]

\begin{lemma}\label{cup:variation}
The Kodaira--Spencer class of \(\partial_u\) is nonzero, and
\(\mathfrak Y(u)=-(\nabla_u\eta_u,\nabla_u\eta_u)\ne0\).
\end{lemma}
\begin{proof}
The first-order family in this direction is obtained by replacing
\(u\) by \(u+\epsilon\) over \(K[\epsilon]/(\epsilon^2)\). Suppose its
Kodaira--Spencer class vanishes. A first-order deformation of a smooth
surface is locally trivial, and the differences of local trivializations
are a cocycle of tangent fields representing this class. Killing the
cocycle would give a global trivialization reducing to the identity.
Under it, the pullback of \(\mathcal O_{\PP^3}(1)\) is also constant.
Indeed, the kernel of restriction on Picard groups is an image of
\(H^1(S_u,\epsilon\mathcal O_{S_u})=0\) by the exact sequence of units.

The complete linear system of this pullback has four independent
sections. Normality gives the equality of spaces of sections on the
resolution and the quartic, and the restriction sequence on \(\PP^3\)
uses \(H^0(\mathcal O(-3))=H^1(\mathcal O(-3))=0\). On the trivial
deformation the space of sections is therefore free of rank four and
the original coordinate sections lift to a basis by Nakayama's lemma.
Consequently the morphism to projective space would differ from the
constant one by a projective transformation reducing to the identity.
Its scheme-theoretic image is the deformed quartic. Indeed, the morphism
factors through that quartic and is an isomorphism away from the nodes.
The complement of the nodes is schematically dense also over the dual
numbers, by flatness and density on the reduced fibre, applied first
modulo \(\epsilon\) and then on the ideal generated by \(\epsilon\).

Such a transformation would take each constant singular section to
itself. In the charts of Lemma~\ref{cup:quartic} the first-order
displacement of any singular section is killed by the Hessian, since
the section with zero displacement is already singular. Each Hessian
is invertible. Fixing the four vertices makes the transformation
diagonal, and fixing the six \(\mathbf p_{ij}\) makes it scalar. This is
impossible, since the infinitesimal change \(-\mathfrak s_4\) of the
quartic is linearly independent of \(\mathcal F_{\Sigma,u}\).

By the differential of the period map, the class of \(\nabla_u\eta_u\)
in \(\Fil^1/\Fil^2=H^1(S_u,\Omega^1_{S_u/K})\) is the contraction
of this Kodaira--Spencer class with \(\eta_u\), up to the convention
for the sign of the cocycle. Indeed, on a cover with lifts of the base
vector field, the local Lie derivatives of the relative form differ by
the differentials of its contractions with the differences of the
lifts. The latter contractions represent the indicated component in
the \v Cech--de Rham complex. This is the infinitesimal Torelli
calculation for K3 surfaces \cite[Chap.~6, \S2]{Huy}. Contraction is
an isomorphism of sheaves \(\Theta_{S_u/K}\simeq\Omega^1_{S_u/K}\) since
the form is nowhere zero. Thus \(\nabla_u\eta_u\notin K\eta_u\).

Extend scalars to the field of Lemma~\ref{cup:lattice}. The pairing
is nondegenerate and the second Betti number of a K3 surface is
\(22\), as can also be seen from \(\chi(\mathcal O)=2\), the Noether
formula and Poincar\'e duality after embedding the field into \(\C\).
The orthogonal complement of the nineteen classes is nondegenerate
of dimension three. It contains \(\eta_u\) by Hodge type and
\(\nabla_u\eta_u\) by horizontality. Inside it the orthogonal of the
isotropic line spanned by \(\eta_u\), modulo that line, is a
nondegenerate one-dimensional space. The derivative lies in this
orthogonal because \(\partial_u(\eta_u,\eta_u)=0\). Its nonzero image
therefore has nonzero square. Differentiating
\((\eta_u,\nabla_u\eta_u)=0\) gives the asserted identity.
\end{proof}

\subsection{A Laurent identity and its coefficient check}

The logarithmic derivatives on the torus give a differential equation
up to classes supported on the boundary. We verify the identity in
the Laurent ring before taking residues. Put
\[
 f=\phi-u,\qquad P_0(u)=u^2(u-4)(u-16),\qquad Q_0(u)=7u^2-68u+64 .
\]
An exponent \(n=(n_0,n_1,n_2,n_3)\in\Z^4\) with \(\sum_i n_i=0\)
gives the monomial \(U^n=\prod_i U_i^{n_i}\) on the projective torus.
Let \(\mathcal M_n\) be the sum of distinct monomials obtained by permuting
the last three entries of \(n\). Define the Euler operators
\(\vartheta_i(U^n)=n_iU^n\) and
\[
 p_0=\tfrac12\sum_n c_n(\mathcal M_n-\mathcal M_{-n}),\qquad
 p_i=(0\ i)p_0\quad(1\le i\le3),
\]
where \((0\ i)\) permutes coordinates and the sum uses the six pairs
of data below, displayed in two columns.
\[
\begin{array}{c|r@{\qquad\qquad}c|r}
 n&c_n&n&c_n\\ \hline
 (0,-1,-1,2)&2u+16 &(1,-3,1,1)&-12\\
 (1,-2,0,1)&-7u-8 &(1,-1,-1,1)&4-10u\\
 (1,-1,0,0)&-(u-2)(u+8)&(2,-2,0,0)&4-u
\end{array}
\]

\begin{lemma}\label{cup:laurent}
With \(P_0'=\partial_u P_0\), one has
\begin{equation}\label{cup:tel}
 \sum_{i=0}^3\big(f \vartheta_i p_i-3p_i \vartheta_i f\big)
 =6P_0+3P_0'f+Q_0 f^2+(u-4)f^3.
\end{equation}
\end{lemma}
\begin{proof}
Let \(\mathcal R=\{\mathbf e_i-\mathbf e_j:i\ne j\}\) and
\(\phi^\circ=\sum_{\beta\in\mathcal R}U^\beta\), so \(f=4-u+\phi^\circ\).
For a given exponent \(n\), write \(p_i[n]\) for the coefficient of
\(U^n\) in \(p_i\), and put
\[
 \mathfrak a(n)=\sum_i n_i p_i[n],\qquad
 \mathfrak b(n)=\sum_{\beta\in\mathcal R}\sum_i
      (n_i-4\beta_i)p_i[n-\beta].
\]
Then the left coefficient is \((4-u)\mathfrak a(n)+\mathfrak b(n)\). The right coefficient
is \(\sum_{j=0}^3 \mathfrak h_j(n)\mathfrak c_j\), where
\(\mathfrak h_0(n)\) is \(1\) for \(n=0\) and \(0\) otherwise,
\(\mathfrak h_{j+1}(n)=\sum_{\beta\in\mathcal R}\mathfrak h_j(n-\beta)\) counts ordered
root sums, and, writing \(d_0=4-u\) locally,
\[
 \begin{aligned}
 \mathfrak c_0&=6P_0+3P_0'd_0+Q_0d_0^2-d_0^4,&
 \mathfrak c_1&=3P_0'+2Q_0d_0-3d_0^3,\\
 \mathfrak c_2&=Q_0-3d_0^2,& \mathfrak c_3&=-d_0 .
 \end{aligned}
\]
Both coefficients are invariant under permutations and simultaneous
negation of the exponents. Indeed the \(p_i\) are permuted together
with the index and each changes sign under inversion, as does a
logarithmic derivative. For \(\mathfrak m(n)=\sum_i\max(n_i,0)\), all exponents
of the \(p_i\) have \(\mathfrak m\le3\) and those of \(f\) have \(\mathfrak m\le1\).
Subadditivity bounds the support in \eqref{cup:tel} by \(\mathfrak m\le4\).

The coefficient sums for \(\mathfrak m\le3\) are the following. Each row uses
the twelve differences \(n-\beta\) for \(\mathfrak b(n)\) and for the count
recursion. For instance, at the origin \(p_i[\mathbf e_i-\mathbf e_j]\)
is \(-(u-2)(u+8)/2\) and the opposite index gives the opposite sign.
Thus \(\mathfrak b(0)=-48(u-2)(u+8)\) and \(\mathfrak h_3(0)=12\cdot4\).
\[
\renewcommand{\arraystretch}{1.08}
\begin{array}{c|c|r|r}
 n&(\mathfrak h_0,\mathfrak h_1,\mathfrak h_2,\mathfrak h_3)&\mathfrak a(n)& \mathfrak b(n)\\ \hline
 (0,0,0,0)&(1,0,12,48)&0&-48u^2-288u+768\\
 (1,-1,0,0)&(0,1,4,45)&-u^2-6u+16&-10u^2-235u+140\\
 (2,-2,0,0)&(0,0,1,12)&8-2u&2u^2-16u-64\\
 (2,-1,-1,0)&(0,0,2,18)&-7u-8&u^2-50u-8\\
 (1,1,-1,-1)&(0,0,4,24)&8-20u&-4u^2-64u-64\\
 (3,-3,0,0)&(0,0,0,1)&0&u-4\\
 (3,-2,-1,0)&(0,0,0,3)&0&3u-12\\
 (3,-1,-1,-1)&(0,0,0,6)&-18&48-12u\\
 (2,1,-2,-1)&(0,0,0,9)&0&9u-36
\end{array}
\]
Substituting in the two coefficient expressions gives equality in every
row. At \(\mathfrak m=4\), all \(\mathfrak h_j\) for \(j\le3\) and \(\mathfrak a(n)\) vanish. The
only possible terms in \(\mathfrak b(n)\) use \(n-\beta\) of type
\(\pm(3,-1,-1,-1)\). By symmetry take
\(n-\beta=(3,-1,-1,-1)\). Its four coefficients \(p_i[n-\beta]\)
are \((0,6,6,6)\), from the row with coefficient \(-12\). Increasing
the positive mass by one forces \(\beta=\mathbf e_0-\mathbf e_j\)
for some \(j>0\). The sum over \(i\) is then \(6(2-1-1)=0\). This covers the seven
representatives
\[
\begin{gathered}
 (4,-4,0,0),\quad(4,-3,-1,0),\quad(4,-2,-2,0),\quad(4,-2,-1,-1),\\
 (3,1,-3,-1),\quad(3,1,-2,-2),\quad(2,2,-2,-2).
\end{gathered}
\]
The lists are exhaustive by partitioning \(\mathfrak m\) into the positive parts
and, independently, the absolute values of the negative parts, using
at most four slots in total and identifying the two orders of the
partitions.
\end{proof}

\subsection{Residue and the compact pairing}

We now transfer the Laurent identity to the quartic and compute the
one scalar required for descent. We keep track of the ambiguity
introduced by deleting the boundary.

\begin{lemma}\label{yuk}
For a single constant \(C_{\mathfrak Y}\in\Q^\times\) one has
\[
 \mathfrak Y(u)=\frac{C_{\mathfrak Y}}{P_0(u)},\qquad
 (\eta_v,\nabla_u^2\eta_v)
      =\left(\frac{\dd v}{\dd u}\right)^2\frac{C_{\mathfrak Y}}{P_0(v)}.
\]
Consequently the ratio of the second pairing to the first is
\(u^2/64\).
\end{lemma}
\begin{proof}
On the complement of \(f=0\) in the torus multiply \eqref{cup:tel}
by \(\nu/f^4\). The left side is the relative differential
\[
 \dd_{/K}\left(\sum_{i=0}^3\frac{p_i}{f^3}\vartheta_i\lrcorner\nu\right),
\]
where \(\lrcorner\) denotes contraction of a vector field into a form,
since the vector field \(\vartheta_i\) preserves the invariant form \(\nu\). The right side is
\[
 \big(P_0\partial_u^3+\tfrac32P_0'\partial_u^2+
                     Q_0\partial_u+u-4\big)\frac{\nu}{f},
\]
by \(\partial_u^j(1/f)=j!/f^{j+1}\) at fixed torus coordinates.
These derivatives compute the connection on the complement. Indeed,
the absolute differential of a representative of top relative degree
in these coordinates is \(\dd u\) wedged with its coefficientwise
derivative. This is the connecting morphism defining Gauss--Manin
for the filtration of absolute forms by base degree.

Let \(S_u^\circ=\Sigma_u\cap\mathbb T\). The residue map from degree
three on the complement to degree two on \(S_u^\circ\) commutes with
this connection. To see this, work over the open base of
Lemma~\ref{cup:quartic}. The logarithmic complex along the smooth
relative divisor computes the cohomology of its complement. Locally
its residue sends \((\dd f/f)\wedge\theta+\theta'\) to the restriction
of \(\theta\), for regular forms \(\theta,\theta'\). It respects
the base filtration, with the sign from moving \(\dd u\) past
\(\dd f/f\) cancelled by the degree shift of the residue complex.
Thus the connecting morphisms commute. This argument takes the
cohomological residue after differentiation, including for the terms
with higher poles.

Restriction of the proper family to the toric open is also compatible
with the connection. Hence
\begin{equation}\label{cup:boundary}
 (P_0\nabla_u^3+\tfrac32P_0'\nabla_u^2+Q_0\nabla_u+u-4)\eta_u
 \ \in\ \ker\big(H^2_{\rm dR}(S_u/K)\longrightarrow
                     H^2_{\rm dR}(S_u^\circ/K)\big).
\end{equation}
Over an algebraic closure, remove from the smooth surface the finitely
many singular points and intersections of the reduced boundary curves.
This preserves degree two by purity, as cohomology with supports in a
smooth point has its only contribution in degree four. On the remainder
the curves are smooth and disjoint. The localization sequence identifies
the kernel with the image of the Gysin map from the direct sum of their
degree-zero groups. Its generators are therefore classes of boundary
divisors, all perpendicular to \(\eta_u\). The orthogonality descends
to \(K\).

By Lemma~\ref{cup:variation} and horizontality,
\[
 (\nabla_u\eta_u,\nabla_u^2\eta_u)=-\tfrac12\partial_u\mathfrak Y(u),
 \qquad (\eta_u,\nabla_u^3\eta_u)=\tfrac32\partial_u\mathfrak Y(u).
\]
Pair \eqref{cup:boundary} with \(\eta_u\). The last two operator terms
drop out and the first two give
\(\tfrac32\partial_u(P_0\mathfrak Y)=0\).
The pairing belongs to \(K\) by construction, and the constants of
\(\partial_u\) there are \(\Q\). Its nonvanishing was proved in
Lemma~\ref{cup:variation}. The substitution \(v=64/u\) fixes this same
constant. The chain rule gives a second term proportional to
\((\eta_v,\nabla_{\partial_v}\eta_v)=0\), so the desired ratio is
\[
 \left(\frac{-64}{u^2}\right)^2
      \frac{u^2(u-4)(u-16)}{(64/u)^2(64/u-4)(64/u-16)}
 =\frac{u^2}{64}.\qedhere
\]
\end{proof}

\section{A map of degree eight from the quartic}\label{degree}

The first map out of \(S_u\) can be constructed over \(K=\Q(u)\).
We give it in coordinates so that its degree can be read off on
two successive generic fibres. In particular the construction will
not require a point at infinity on an intermediate curve of genus one.

Put \(k=u-4\). For an independent variable \(T\) define
\begin{equation}\label{d8:coeffs}
\begin{aligned}
 D(T)&=T^3+k^2T^2+16ukT-128u^2,\\
 B_0(T)&=64u^2(64u^2-16kuT),\\
 g(T)&=D(T)^2-4B_0(T).
\end{aligned}
\end{equation}
Let \(\mathcal A_u\) be the projective Weierstrass surface over
\(\PP^1_T\) with affine equation
\begin{equation}\label{d8:target}
 y_{\mathrm a}^2=x_{\mathrm a}^3-2D(T)x_{\mathrm a}^2+g(T)x_{\mathrm a}.
\end{equation}
More precisely, take the plane cubic completion over the finite
chart and use \(\tau_T=1/T\) at infinity, with coordinates
\(\tau_T^4 x_{\mathrm a},\tau_T^6 y_{\mathrm a}\). The coefficients
there are \(-2\tau_T^4D(1/\tau_T)\) and \(\tau_T^8g(1/\tau_T)\), both
regular. The generic cubic is smooth since \(g\ne0\) and the
quadratic factor on the right has discriminant \(16B_0\ne0\).
This construction gives an integral surface. Indeed each fibre is
a plane cubic of dimension one, so no surface component is vertical,
and the hypersurface is generically reduced with no embedded
components.

\begin{proposition}\label{deg8}
There is a dominant rational map \(S_u\dashrightarrow\mathcal A_u\)
of degree eight over \(K\). The same construction with \(v=64/u\)
in place of \(u\) gives \(S_v\dashrightarrow\mathcal A_v\) of the
same degree.
\end{proposition}

We work in function fields. Resolving a surface leaves its function
field unchanged, and the degree of a dominant rational map is the
degree of the associated field extension. Thus the inverses below
need only hold on dense opens. We will check the nonvanishing of
the denominators at their generic points.

\subsection{Two birational changes of fibration}

We first recover the elliptic equation of
Bertin and Lecacheux \cite[Lemma 3.1]{BL}. The intermediate
quadratic in the base parameter makes it possible to specify the
reverse map as well.

\begin{lemma}\label{d8:bl}
For a transcendental parameter \(m\) over \(K\) put
\[
 \mathsf C_m=(k^2-24)m^2+2(k-2)u^2m+ku^3.
\]
The function field of \(S_u\) has generators \(m,\mathsf p,\mathsf q\)
over \(K\) and defining equation
\begin{equation}\label{d8:blcurve}
 \mathsf q^2=\mathsf p^3+\mathsf C_m\mathsf p^2-16m^4(m+u-1)\mathsf p .
\end{equation}
\end{lemma}
\begin{proof}
Set \((U_0,U_1,U_2,U_3)=(1,\mathsf u_1,\mathsf u_2,\mathsf u_3)\) on the torus.
Write \(\mathsf{t}=\mathsf u_1+\mathsf u_2+\mathsf u_3\), \(\mathsf n=\mathsf{t}+1\), \(\mathsf d=u-\mathsf n\).
The affine equation of \(\Sigma_u\) is \(\mathsf f_0=0\), where
\[
 \mathsf f_0=\mathsf n\bigl(\mathsf u_1\mathsf u_2+\mathsf u_3(\mathsf u_1+\mathsf u_2)\bigr)
                 -\mathsf d\mathsf u_1\mathsf u_2\mathsf u_3 .
\]
Define
\[
 \mathsf b_1=\mathsf n-\mathsf d\mathsf u_1,\qquad \mathsf b_2=\mathsf d\mathsf u_2-\mathsf n,\qquad
 \mathsf x=\mathsf b_1\mathsf b_2,\qquad \mathsf y=\mathsf x \mathsf b_2 .
\]
None of \(\mathsf n,\mathsf d,\mathsf b_1,\mathsf b_2\) vanishes in the function field.
They are nonzero polynomials of degree at most two on the chart
and the irreducible defining polynomial has degree four.
From \(\mathsf d\mathsf u_3=\mathsf d \mathsf{t}-2\mathsf n+\mathsf b_1-\mathsf b_2\) one obtains
\begin{align*}
 \mathsf d^2 \mathsf f_0
   &= \mathsf n(\mathsf n-\mathsf b_1)(\mathsf n+\mathsf b_2)
          +(\mathsf d \mathsf{t}-2\mathsf n+\mathsf b_1-\mathsf b_2)(\mathsf n^2+\mathsf b_1\mathsf b_2)\\
   &= \mathsf n^2(\mathsf d \mathsf{t}-\mathsf n)+\mathsf b_1\mathsf b_2(\mathsf d \mathsf{t}-3\mathsf n+\mathsf b_1-\mathsf b_2).
\end{align*}
Here \(\mathsf d \mathsf{t}-\mathsf n=k\mathsf{t}-(\mathsf{t}-1)^2\) and \(3\mathsf n-\mathsf d \mathsf{t}=\mathsf{t}^2-k\mathsf{t}+3\).
Multiplying the last expression by \(-\mathsf b_1\mathsf b_2^2\) gives the equation
\[
 \mathsf y^2+(\mathsf{t}^2-k\mathsf{t}+3)\mathsf x\mathsf y
       -\mathsf n^2\bigl(k\mathsf{t}-(\mathsf{t}-1)^2\bigr)\mathsf y-\mathsf x^3=0.
\]
Its inverse on the chosen open is
\[
 \mathsf b_2=\mathsf y/\mathsf x,\quad \mathsf b_1=\mathsf x/\mathsf b_2,\quad
 \mathsf u_1=(\mathsf n-\mathsf b_1)/\mathsf d,\quad \mathsf u_2=(\mathsf n+\mathsf b_2)/\mathsf d,\quad
 \mathsf u_3=\mathsf{t}-\mathsf u_1-\mathsf u_2 .
\]
In particular \(\mathsf{t},\mathsf x\) are algebraically independent,
since the field has transcendence degree two and \(\mathsf y\)
is algebraic over \(K(\mathsf{t},\mathsf x)\).

Set \(\mathsf{W}=\mathsf x/\mathsf n^2\), \(m=(\mathsf y+u\mathsf x)/\mathsf n^2\)
and \(\mathsf{z}=m-u\mathsf{W}\), so \(\mathsf x=\mathsf n^2\mathsf{W}\), \(\mathsf y=\mathsf n^2\mathsf{z}\).
Dividing the cubic equation by \(\mathsf n^4\) gives \(\mathsf P(\mathsf{t})=0\) with
\begin{align*}
 \mathsf P(\mathsf{t})&=\mathsf{a}_2\mathsf{t}^2+\mathsf{a}_1\mathsf{t}+\mathsf{a}_0,\\
 \mathsf{a}_2&=(\mathsf{W}+1)\mathsf{z}-\mathsf{W}^3,\qquad
 \mathsf{a}_1=-(k\mathsf{W}+k+2)\mathsf{z}-2\mathsf{W}^3,\\
 \mathsf{a}_0&=\mathsf{z}^2+(3\mathsf{W}+1)\mathsf{z}-\mathsf{W}^3 .
\end{align*}
This polynomial is nonzero over \(K(m,\mathsf{W})\). Indeed
\(\mathsf P(-1)=\mathsf{z}(m+u)\), and \(\mathsf{z}\ne0\). If \(m=-u\), then
\(\mathsf y=-u(\mathsf x+\mathsf n^2)\) would turn the preceding cubic
into an equation for \(\mathsf x\) over \(K(\mathsf{t})\) with leading
term \(-\mathsf x^3\). Thus \(\mathsf{t}\) is algebraic over \(K(m,\mathsf{W})\).
It follows that \(m,\mathsf{W}\) are algebraically independent, so in
particular \(\mathsf{a}_2\ne0\).

For the discriminant \(\Delta_{\mathsf P}=\mathsf{a}_1^2-4\mathsf{a}_2\mathsf{a}_0\), collecting
powers of \(\mathsf{W}\) after replacing \(\mathsf{z}\) gives
\[
 \Delta_{\mathsf P}=(\mathsf{W}+1)(u\mathsf{W}-m)(c_2\mathsf{W}^2+c_1\mathsf{W}+c_0),\qquad
 \begin{aligned}
 c_2&=ku^2-4m,\\
 c_1&=(k-m)u^2,\\
 c_0&=4m^2-kum .
 \end{aligned}
\]
To move a root to zero put
\[
 m_+=m+u,\quad \theta=(\mathsf{W}+1)^{-1},\quad
 \beta_m=u/m_+-\theta,\quad L_m=4m m_+(m_+-1).
\]
Then
\[
 \theta^4\Delta_{\mathsf P}=m_+\beta_m
 \bigl(c_2+(c_1-2c_2)\theta+(c_2-c_1+c_0)\theta^2\bigr).
\]
With \(c_*=c_2-c_1+c_0=4m(m_+-1)\), the identities
\[
 m_+^2 c_2+um_+(c_1-2c_2)+u^2c_*=-4m^3,\qquad
 -m_+(c_1-2c_2)-2u c_*=\mathsf C_m
\]
give \(\theta^4\Delta_{\mathsf P}=L_m\beta_m^3+\mathsf C_m\beta_m^2-4m^3\beta_m/m_+\).
Since \((2\mathsf{a}_2\mathsf{t}+\mathsf{a}_1)^2=\Delta_{\mathsf P}\) on \(\mathsf P(\mathsf{t})=0\), take
\[
 \mathsf p=L_m\beta_m,\qquad
 \mathsf q=L_m\theta^2(2\mathsf{a}_2\mathsf{t}+\mathsf{a}_1).
\]
Multiplication by \(L_m^2\) now gives \eqref{d8:blcurve}.
Conversely
\[
 \theta=u/m_+-\mathsf p/L_m,\qquad
 \mathsf{W}=\theta^{-1}-1,\qquad
 \mathsf{t}=\frac{\mathsf q/(L_m\theta^2)-\mathsf{a}_1}{2\mathsf{a}_2}.
\]
The denominators are nonzero by the independence of \(m,\mathsf{W}\).
The first two reverse formulas also give \(K(m,\mathsf p)=K(m,\mathsf{W})\).
The cubic in \(\mathsf p\) has odd degree and therefore is not
a square in this field. This proves the claimed presentation.
\end{proof}

\subsection{A degree-four map on a quartic of genus one}

We change the base once more and construct a map by rational
functions on the quartic itself. The pole divisor of its first
coordinate will determine the degree.

Define \(w,\zeta\) by the invertible scalings
\[
 \mathsf p=-4u^2(m_+-1)w,\qquad \mathsf q=4u(m_+-1)\zeta .
\]
Here \(m,w\) are independent and \(m_+-1=m+u-1\ne0\).
Dividing \eqref{d8:blcurve} by \(16u^2(m_+-1)^2\) yields
\[
 \zeta^2=-4u^4(m_+-1)w^3+u^2 \mathsf C_m w^2+4m^4w .
\]
With the following coefficients in \(K(w)\) this becomes
\begin{equation}\label{d8:quart}
\begin{aligned}
 \zeta^2=\mathsf H(m)&=a m^4+b_*m^2+c m+d_*,\\
 a&=4w,\qquad b_*=(k^2-24)u^2w^2,\\
 c&=(2(k-2)-4w)u^4w^2,\qquad
 d_*=(ku-4(u-1)w)u^4w^2.
\end{aligned}
\end{equation}

\begin{lemma}\label{d8:four}
Over \(K(w)\) the smooth projective model of \eqref{d8:quart}
has genus one and admits a morphism of degree four to the
elliptic curve
\begin{equation}\label{d8:cubic}
 \mathsf y_1^2=\mathsf G(\mathsf x_1)
 =\mathsf x_1^3+b_*\mathsf x_1^2-4ad_*\mathsf x_1
                             +a(c^2-4b_*d_*).
\end{equation}
\end{lemma}
\begin{proof}
Both polynomials are separable. For example specialize the
integral coefficients at \(u=8,w=2\) and reduce modulo three.
The two polynomials become
\[
 -m(m^3-m+1),\qquad \mathsf x_1^3+\mathsf x_1^2-1.
\]
The degrees are preserved. The cubic factor in the first polynomial
has derivative \(-1\) and nonzero constant term, and the second
polynomial has derivative \(-\mathsf x_1\) with no common zero.
Thus both discriminants are nonzero over \(K(w)\).
The double cover of the \(m\)-line ramifies simply at the four
roots of \(\mathsf H\) and is unramified over infinity, where
\((\zeta/m^2)^2\) has nonzero value \(a\). Riemann--Hurwitz
gives genus one. The cubic has its rational point at infinity.

On \(\zeta\ne0\) set
\begin{equation}\label{d8:fourcoords}
 \lambda=\frac{\mathsf H'(m)}{2\zeta},\qquad
 \mathsf x_1=\lambda^2-b_*-4am^2,\qquad
 \mathsf y_1=\lambda(2am^2-\mathsf x_1)-4am\zeta .
\end{equation}
To verify the cubic put \(\mathsf e=am^2\), \(\mathsf Q=\mathsf x_1+b_*\).
The relations for \(\mathsf H'\) and \(\mathsf H\) give
\[
 \lambda^2=\mathsf Q+4\mathsf e,\qquad
 c=2\lambda\zeta-2m(2\mathsf e+b_*),\qquad
 d_*=\zeta^2-2m\lambda\zeta+m^2(3\mathsf e+b_*).
\]
In \(\mathsf G(\mathsf x_1)=\mathsf x_1^2 \mathsf Q+a(c^2-4d_* \mathsf Q)\)
the coefficients of \(\zeta^2\) and \(\zeta\) after these replacements
are \(4a(\lambda^2-\mathsf Q)=16a^2m^2\) and
\(8am\lambda(\mathsf Q-2\mathsf e-b_*)=8am\lambda(\mathsf x_1-2\mathsf e)\).
The constant term is
\[
 \mathsf x_1^2 \mathsf Q+4\mathsf e\bigl((2\mathsf e+b_*)^2-(3\mathsf e+b_*)\mathsf Q\bigr)
       =(\mathsf Q+4\mathsf e)(\mathsf x_1-2\mathsf e)^2.
\]
These are exactly the terms in the square of \(\mathsf y_1\).

For the degree, the rational function \(\mathsf x_1\) has
denominator \(4\mathsf H\) and numerator
\[
 \mathsf H'^2-4\mathsf H(b_*+4am^2)
  =-4ab_*m^4-8acm^3-16ad_*m^2+c^2-4b_*d_*.
\]
Thus it is regular at both geometric points at infinity.
At every root of \(\mathsf H\) the numerator is the nonzero square
of \(\mathsf H'\), and \(\mathsf H=\zeta^2\) vanishes to order two.
The polar divisor therefore has degree eight. The resulting
nonconstant map extends over the missing points by properness
of the target and regularity of the source curve. The abscissa
on \eqref{d8:cubic} has degree two, so the map has degree four.
\end{proof}

\subsection{Rewriting the cubic and taking a two-isogeny}

The last birational change exhibits a rational point of order two.
Its quotient has precisely the coefficients of \eqref{d8:target}.

\begin{proof}[Proof of Proposition~\ref{deg8}]
By Lemmas~\ref{d8:bl} and~\ref{d8:four}, it remains to give a
degree-two map from the surface with function field
\(K(w,\mathsf x_1,\mathsf y_1)\) in \eqref{d8:cubic}.
Translate and scale by
\[
 \mathsf x_1=u^2(\mathsf x_2+8w^2),\qquad
 \mathsf y_1=u^3\mathsf y_2 .
\]
To check the resulting coefficients abbreviate
\(b'=k^2-24\), \(c'=2(k-2)-4w\), \(d'=ku-4(u-1)w\).
For an indeterminate \(\mathsf X\) one has
\[
 u^{-6}\mathsf G(u^2\mathsf X)
 =\mathsf X^3+b'w^2\mathsf X^2-16d'w^3\mathsf X
                      +(4u^2c'^2-16b'd')w^5 .
\]
At \(\mathsf X=\mathsf x_2+8w^2\) the quadratic coefficient is
\((24+b')w^2\), the linear coefficient is
\(16w^3((12+b')w-d')=16kuw^3(w-1)\), and the constant term
divided by \(w^5\) is
\[
 \begin{aligned}
 16(8+b')(4w-d')+4u^2c'^2
    &=16u^2\bigl((k-4)(4w-k)+(k-2-2w)^2\bigr)\\
    &=64u^2(w-1)^2 .
 \end{aligned}
\]
Thus
\[
 \mathsf y_2^2=\mathsf x_2^3+k^2w^2\mathsf x_2^2+
        16kuw^3(w-1)\mathsf x_2+64u^2w^5(w-1)^2 .
\]
Take
\[
 T=\mathsf x_2/w^2,\qquad \mathsf R=64u^2 w,\qquad
 \mathsf S=\mathsf R\,\mathsf y_2/w^3.
\]
We recover \(w=\mathsf R/(64u^2)\), \(\mathsf x_2=Tw^2\),
\(\mathsf y_2=w^3\mathsf S/\mathsf R\), then
\(\mathsf x_1,\mathsf y_1\) by the translation and scaling.
Since \(\mathsf x_1\) is nonconstant over \(K(w)\), \(T,\mathsf R\)
are independent over \(K\). Division by \(w^6\) gives
\begin{align*}
 (\mathsf S/\mathsf R)^2
  &=T^3+k^2T^2+16kuT(1-w^{-1})+64u^2(w-2+w^{-1})\\
  &=\mathsf R+D(T)+B_0(T)/\mathsf R.
\end{align*}
The cubic \(\mathsf S^2=\mathsf R(\mathsf R^2+D(T)\mathsf R+B_0(T))\)
is smooth over \(K(T)\) because \(B_0g\ne0\).

Suppressing the argument \(T\) in \eqref{d8:coeffs}, set
\[
 x_{\mathrm a}=\mathsf S^2/\mathsf R^2,\qquad
 y_{\mathrm a}=\mathsf S(B_0-\mathsf R^2)/\mathsf R^2 .
\]
Then \(x_{\mathrm a}-D=\mathsf R+B_0/\mathsf R\), whence
\[
 y_{\mathrm a}^2=x_{\mathrm a}(\mathsf R-B_0/\mathsf R)^2
    =x_{\mathrm a}\bigl((x_{\mathrm a}-D)^2-4B_0\bigr).
\]
This is \eqref{d8:target}. The rational function
\(\mathsf R+D+B_0/\mathsf R\) on the \(\mathsf R\)-line has two
simple poles, at zero and infinity. Each of these points is a
branch point of the double cover by the source cubic. Thus
\(x_{\mathrm a}\) has two double poles there, and the map to
\eqref{d8:target} has degree \(4/2=2\). It extends over both
poles and sends both to infinity. It preserves addition with
infinity as origin. Indeed, over an algebraic closure, identify
each cubic with its degree-zero Picard group by subtracting its
origin. Pushforward sends each resulting difference to the
corresponding difference on the target and respects principal
divisors by the norm formula. This proves the group law assertion
and hence gives an isogeny with kernel the origin and \((0,0)\).

The two generic-fibre computations give the corresponding
extensions of surface function fields, first over \(K(w)\) and
then over \(K(T)\). The intervening changes preserve the field
over \(K\), so the full degree is \(4\cdot2=8\). Finally the
involution \(u\mapsto64/u\) of \(K\) transports every formula
and preserves the extension degree.
\end{proof}

\section{The Kummer identification and its field of definition}\label{kumar}
We identify the target of Proposition~\ref{deg8} with a Jacobian
Kummer surface. Two aspects of the identification matter for the
correspondence. Three of the singular fibres in the generic elliptic
fibration coalesce in our family. Also, the field of definition of an
isomorphism enters the denominator of the trace on cycles. We treat
specialization first and then bound the degree of a field carrying
the isomorphism.

\subsection{The two sextics}
We will use two polynomials of degree six. The branch polynomial of
the genus-two curve has simple roots. The polynomial \(g(T)\) in the
Weierstrass equation records the collision.

Choose \(h\) in an algebraic closure of \(K=\Q(u)\) such that
\[
 h^2=\frac{u-16}{k},\qquad a_h=3h-h^3,\qquad
 f_h(x_h)=x_h^6+a_hx_h^3+1,\qquad k=u-4.
\]
Let \(H_h\) be the smooth projective model of \(y_h^2=f_h(x_h)\).
Indeed, writing \(h^2=1-12/k\), we find
\begin{equation}\label{km:disc}
 a_h^2-4=(h^2-1)^2(h^2-4)=-\frac{432u}{k^3},\qquad
 \disc(f_h)=729(a_h^2-4)^3\ne0 .
\end{equation}
For the discriminant, factor \(f_h\) into \(x_h^3-\theta_1\) and
\(x_h^3-\theta_2\) with \(\theta_1+\theta_2=-a_h\) and \(\theta_1\theta_2=1\).
Their discriminants are \(-27\theta_i^2\), and the square of the
resultant is \((\theta_1-\theta_2)^6\). Riemann--Hurwitz for the double
cover branched at the six roots gives genus two. We write
\[
 J_h=\Jac(H_h),\qquad N_h=\Km(J_h)
\]
for the Jacobian and the smooth Kummer surface obtained by
resolving its quotient by inversion. We denote by \(\widetilde{\mathcal A}_u\) the
relatively minimal smooth projective model with section of the
elliptic fibration \(\mathcal A_u\) over \(\PP^1_T\).

\begin{lemma}\label{km:invariants}
In the normalization of Kumar \cite[\S3.5]{K2}, the Igusa--Clebsch
invariants of \(f_h\) are
\begin{equation}\label{km:Igusa}
\begin{aligned}
 \mathsf{I}_2&=6a_h^2-240, & \mathsf{I}_4&=324a_h^2+1620,\\
 \mathsf{I}_6&=162a_h^4-10044a_h^2-119880, &
 \mathsf{I}_{10}&=729(a_h^2-4)^3.
\end{aligned}
\end{equation}
Put \(\beta=-k^2/27\) and choose a square root of \(\beta\).
The Weierstrass equation attached to these invariants by the first
formula of \cite[Theorem~11]{K} becomes the equation of
\(\mathcal A_u\) over \(K(h,\sqrt{\beta})\).
\end{lemma}

\begin{proof}
Take a primitive cube root of unity \(\zeta_3\) and a cube root \(\mathfrak z\)
of \(\theta_1\). Index the six roots by \((\epsilon,j)\) with
\(\epsilon=\pm1\) and \(0\le j<3\), and write
\(r_{\epsilon,j}=\mathfrak z^\epsilon\zeta_3^j\).
Let \(\Xi_+\) and \(\Xi_-\) be the two triples of
indices of fixed sign, and let \(\Xi\) be their union.
For distinct indices \(i,j\) and a subset \(\mathsf T_1\subset\Xi\) put
\[
 d_{ij}=(r_i-r_j)^2,\qquad
 d(\mathsf T_1)=\prod_{\{i,j\}\subset \mathsf T_1}d_{ij}.
\]
For \(\mathsf{I}_2\) sum the products of \(d_{ij}\) over all partitions of
\(\Xi\) into pairs. For \(\mathsf{I}_4\) take all unordered partitions
into triples \(\mathsf T_1,\mathsf T_2\) and sum \(d(\mathsf T_1)d(\mathsf T_2)\).
For \(\mathsf{I}_6\) multiply each summand for \(\mathsf{I}_4\) by
\(\sum_\tau\prod_{i\in \mathsf T_1}d_{i,\tau(i)}\), with \(\tau\) running
over the six bijections from \(\mathsf T_1\) to \(\mathsf T_2\).
The last invariant \(\mathsf{I}_{10}\) is \(d(\Xi)\), already
computed in \eqref{km:disc}.

In the partitions into triples choose \(\mathsf T_1\) to contain at least
two positive indices and write \(j_+=|\mathsf T_1\cap\Xi_+|\).
In a matching let \(j_{\pm}\) count the pairs of opposite signs.
For \(\mathsf{I}_6\) this counts only the pairs coming from \(\tau\).
The table gives the sums of the indicated terms, with
\(\varpi_e=\mathfrak z^e+\mathfrak z^{-e}\).
\[
\begin{array}{ccccr}
 \toprule
 \text{Invariant} & j_+ & j_{\pm} & \text{Terms} & \text{Sum}\\
 \midrule
 \mathsf{I}_2 & - & 1 & 9 & -162\\
 \mathsf{I}_2 & - & 3 & 6 & 6\varpi_6-66\\
 \mathsf{I}_4 & 2 & - & 9 & 324\varpi_6+1539\\
 \mathsf{I}_4 & 3 & - & 1 & 729\\
 \mathsf{I}_6 & 2 & 1 & 36 & -15309\varpi_6-87480\\
 \mathsf{I}_6 & 2 & 3 & 18 & 162\varpi_{12}+1539\varpi_6-3402\\
 \mathsf{I}_6 & 3 & 3 & 6 & 4374\varpi_6-48114\\
 \bottomrule
\end{array}
\]
Here are explicit expansion rules for the table. For each of the
nine choices with \(j_+=2\), select the omitted positive index
and the included negative index in \(\mathsf T_1\). Two bijections pair all
three indices across signs, and the other four pair just one across
signs. In the row \(j_+=3\) both triples are fixed. Their two
Vandermonde squares multiply to \(729\), so the last row is
\(729\) times the second. To compute the entries, write a product of
differences as a list of pairs \(\mathcal L\) in either orientation.
Initialize \(c(0,0)=1\), with all other entries zero. On adjoining
a pair \(((\epsilon,i),(\epsilon',j))\) replace the array by
\[
 c_{\rm new}(n,l)=\sum_{e=0}^{2}(-1)^e\binom{2}{e}
 c\bigl(n-(2-e)\epsilon-e\epsilon',l-(2-e)i-ej\bigr),
\]
where the second index is read modulo three. This is the binomial
expansion of the corresponding squared difference.
At the end sum the arrays over the row.
The coefficient at \(\mathfrak z^n\) is
\(c(n,0)-c(n,2)+(c(n,1)-c(n,2))\zeta_3\).
For example, in the first row leave one root of each sign for the
mixed pair. The squared difference of the remaining positive pair,
when index \(i\) is omitted, is \(-3\mathfrak z^2\zeta_3^{2i}\).
The analogous negative pair gives \(-3\mathfrak z^{-2}\zeta_3^{2j}\).
Summing their product times
\((\mathfrak z\zeta_3^i-\mathfrak z^{-1}\zeta_3^j)^2\) over \(i,j\) leaves
\(-2\cdot9\cdot9\). Finally
\[
 \varpi_6=a_h^2-2,\qquad \varpi_{12}=\varpi_6^2-2 .
\]
The row sums now give \eqref{km:Igusa}.

In local coordinates \((t_{\rm K},x_{\rm K},y_{\rm K})\) Kumar's equation is
\[
\begin{aligned}
 P_{\rm K}(t_{\rm K})&=t_{\rm K}^3-\frac{\mathsf{I}_4}{12}t_{\rm K}+\frac{\mathsf{I}_2\mathsf{I}_4-3\mathsf{I}_6}{108},\\
 y_{\rm K}^2&=x_{\rm K}^3-2P_{\rm K}(t_{\rm K})x_{\rm K}^2
      +\bigl(P_{\rm K}(t_{\rm K})^2+\mathsf{I}_{10}(t_{\rm K}-\mathsf{I}_2/24)\bigr)x_{\rm K}.
\end{aligned}
\]
Set \(\mathsf{J}_{2i}=\beta^i \mathsf{I}_{2i}\) for \(i=1,2,3,5\). In this computation
these subscripted scalars denote the scaled invariants.
The change of coordinates
\[
 (T_0,x_{\rm W},y_{\rm W})
    =(\beta t_{\rm K},\beta^3x_{\rm K},\beta^{9/2}y_{\rm K})
\]
replaces each \(\mathsf{I}_{2i}\) by \(\mathsf{J}_{2i}\). Indeed the cubic in \(t_{\rm K}\)
is multiplied by \(\beta^3\), the coefficient of \(x_{\rm K}\)
by \(\beta^6\), and both sides of the equation by \(\beta^9\).
From \eqref{km:disc} and \eqref{km:Igusa} one obtains
\[
\begin{aligned}
 \mathsf{J}_2&=8k^2+96u/k,& \mathsf{J}_4&=4k^4-192ku,\\
 \mathsf{J}_6&=8k^6-192k^3u-1536u^2,& \mathsf{J}_{10}&=4096ku^3 .
\end{aligned}
\]
Thus \((\mathsf{J}_2\mathsf{J}_4-3\mathsf{J}_6)/108=2k^6/27-16k^3u/3-128u^2\).
Taking \(T_0=T+k^2/3\) gives
\[
 \begin{aligned}
 T_0^3-\frac{\mathsf{J}_4}{12}T_0+\frac{\mathsf{J}_2\mathsf{J}_4-3\mathsf{J}_6}{108}
   &=T^3+k^2T^2+16ukT-128u^2=D(T),\\
 \mathsf{J}_{10}(T_0-\mathsf{J}_2/24)&=4096ku^3(T-4u/k)=-4B_0(T).
 \end{aligned}
\]
These are exactly the coefficients required in \(\mathcal A_u\),
with \((x_{\rm W},y_{\rm W})\) the coordinates
\((x_{\mathrm a},y_{\mathrm a})\) of \eqref{d8:target}.
\end{proof}

\subsection{The minimal model at the collision}
The Kodaira types will serve two purposes. They give the canonical
bundle of the smooth model and distinguish three places on its base.
The latter property constrains the Galois conjugates of an isomorphism.

\begin{lemma}\label{km:bad}
The surface \(\widetilde{\mathcal A}_u\) is a K3 surface. In Kodaira's notation its geometric
singular fibres
have types \(I_6\) at \(T=0\), \(I_2\) at three distinct finite
places, \(I_1\) at \(T=4u/k\) and \(I_5^*\) at infinity.
\end{lemma}
\begin{proof}
Using \(k=u-4\), expand the coefficient of \(x_{\rm W}\) as
\begin{equation}\label{km:factor}
 g(T)=T^3(T+u^2-8u)
      \bigl(T^2+(u^2-8u+32)T+32u^2-128u+256\bigr).
\end{equation}
The polynomial \(B_0(T)g(T)/T^2\) is squarefree over \(K\).
Indeed its specialization at \(u=3\) has full degree five and equals
\[
 27648T(T-15)(T+12)(T^2+17T+160).
\]
This is squarefree, so the discriminant over \(K\) is nonzero.
In particular the root at zero in \eqref{km:factor} has order
exactly three. The point \(4u/k\) is the root of \(B_0(T)\).

For the equation
\(y_{\rm W}^2=x_{\rm W}^3-2D x_{\rm W}^2+g x_{\rm W}\)
the Weierstrass invariants are
\[
 \Delta=256B_0g^2,\qquad c_4=16(D^2+12B_0),\qquad
 c_6=-64D(D^2-36B_0).
\]
These follow from \(b_2=-8D,\ b_4=2g,\ b_6=0,\ b_8=-g^2\)
in the usual notation for a Weierstrass equation.
At any zero of \(g\) we have \(D^2=4B_0\ne0\), while at the
zero of \(B_0\) we have \(D^2=g\ne0\). Thus \(c_4\) is a unit at
each finite bad place. The finite discriminant orders are
\(6,2,2,2,1\).

At infinity put \(r_\infty=1/T\) and use
\((r_\infty^4 x_{\rm W},r_\infty^6 y_{\rm W})\).
The equation is integral since \(D,g\) have degrees three and six.
The degrees of \(c_4,c_6,\Delta\) are \(6,9,13\) respectively and
the weights of these invariants are \(4,6,12\) for the line bundle
\(\mathcal O_{\PP^1}(2)\). Hence their orders at infinity are
\(8-6=2,\ 12-9=3,\ 24-13=11\).
All discriminant orders are below twelve. A decrease by a change of
integral model must be a positive multiple of twelve, so the equation
is minimal everywhere. Passing to short Weierstrass form gives
coefficients \(-c_4/48,-c_6/864\) of the linear and constant terms.
The characteristic-zero table in
\cite[\S4.5, Table~1]{SS} now gives the stated types.

The minimal discriminant has degree \(6+3\cdot2+1+11=24\).
By the discriminant and canonical bundle formulas for an elliptic
surface with section \cite[\S\S4.8, 4.10, Theorem~6.8 and \S8.2]{SS},
\[
 \chi(\mathcal O_{\widetilde{\mathcal A}_u})=24/12=2,\qquad
 \omega_{\widetilde{\mathcal A}_u}=\operatorname{pr}_T^*
    \bigl(\omega_{\PP^1}\otimes\mathcal O_{\PP^1}(2)\bigr)
    \simeq\mathcal O_{\widetilde{\mathcal A}_u},
\]
where \(\operatorname{pr}_T\) is the elliptic fibration.
Serre duality gives \(h^1(\mathcal O_{\widetilde{\mathcal A}_u})=0\).
In particular the geometric genus is one. This excludes ruled
surfaces from the birational class of \(\widetilde{\mathcal A}_u\), since the geometric
genus is a birational invariant of smooth projective surfaces.
\end{proof}

\subsection{Specializing the birational identification}
Kumar's generic calculation uses six distinct positions of fibres of
type \(I_2\) \cite[\S5.4]{K}. The specialization in
\eqref{km:factor} requires a justification for retaining the
birational identification. We give the argument in a form that uses
the theorem only at a geometric generic point.

\begin{lemma}\label{km:specialize}
Let \(D_{\rm base}\) be a smooth integral curve over an algebraically
closed field of characteristic zero, with a closed point \(o\).
Let \(\mathcal X_1\) and \(\mathcal X_2\) be integral projective families
of surfaces over \(D_{\rm base}\). Suppose that \(\mathcal X_1\) is
smooth over the base with geometrically integral fibres, and that
\(\mathcal X_2\) is flat with geometrically integral generic and special
fibres. Assume that a smooth projective model of \((\mathcal X_2)_o\)
is nonruled. If the geometric generic fibres are birational, the
fibres at \(o\) are birational.
\end{lemma}
\begin{proof}
The birational maps between the geometric generic fibres in both
directions use only finitely many coefficients algebraic over the
function field of the base. Normalize the base in a finite extension
containing them and choose a point above \(o\). The normalized curve
is smooth and the residue field at that point is unchanged.
We use the same notation after this base change and restriction to
a neighborhood of the point. The smooth family remains smooth.
The other family remains flat with integral fibres at the generic
and selected special points. Its total space is integral because
flatness over the curve gives injections into the generic coordinate
rings on affine opens, and the generic fibre is integral and dense.

Write \(\mathfrak g\) for the generic point of \((\mathcal X_2)_o\).
The local ring of the total space at \(\mathfrak g\) is a discrete
valuation ring. A uniformizer of the new curve is a non-zero-divisor
by flatness. Modulo that uniformizer the local ring is the function
field of the integral special fibre. Its maximal ideal is therefore
principal and its dimension one. This verifies regularity also
when the finite base change was ramified at \(o\).

The map of generic fibres gives a rational map
\(\mathcal X_1\dashrightarrow\mathcal X_2\) over the curve. After a
relative projective embedding of the target, principalize the base
ideal on the smooth total space of \(\mathcal X_1\) by
\cite[Theorem~1.0.1]{W}. More explicitly, the homogeneous coordinates
of the map are rational functions. A common effective pole divisor
on the smooth source makes them sections of a line bundle. Once
their common ideal is invertible, removing the common Cartier
factor leaves sections defining a morphism, which factors through
the closed target by density. We obtain a diagram
\[
 \mathcal X_1 \ \xleftarrow{\ \pi_1\ }\ \mathcal V_{\rm res}\
               \xrightarrow{\ \pi_2\ }\ \mathcal X_2
\]
where \(\pi_1\) is a succession of blowups in smooth centres
and \(\pi_2\) is a proper birational morphism. Properness
follows from properness of the source over the curve and
separatedness of the target over it.

By the valuative criterion for \(\pi_2\) its rational inverse
extends to the spectrum of the discrete valuation ring at
\(\mathfrak g\). This local morphism is defined on a neighborhood
of \(\mathfrak g\), since the target is of finite presentation.
The two compositions with \(\pi_2\) agree with the respective
identity maps on dense opens, so by separatedness they agree on this
neighborhood and its full inverse image. Thus \(\pi_2\) is an
isomorphism there.

Let \(D_{\rm sp}\) be the closure in \(\mathcal V_{\rm res}\) of the point
over \(\mathfrak g\). This prime divisor is birational to
\((\mathcal X_2)_o\). Every exceptional prime divisor of \(\pi_1\)
is the strict transform of a divisor introduced by a blowup of a
smooth centre of codimension at least two. At its creation it is a
projective bundle of positive relative dimension over a point or a
curve. Each such surface is ruled, and blowing up a Cartier divisor
is an isomorphism. The nonruled hypothesis therefore implies that
\(D_{\rm sp}\) is the strict transform of a divisor of \(\mathcal X_1\).
Its image lies above \(o\), so this divisor is the integral surface
\((\mathcal X_1)_o\). Both projections of \(D_{\rm sp}\) to the special
fibres are birational, as required.
\end{proof}

\begin{proposition}\label{collision}
Over an algebraic closure of \(K\) there is an isomorphism
\(\widetilde{\mathcal A}_u\simeq N_h\). The same statement holds for
\(\widetilde{\mathcal A}_v\simeq N_{h'}\), where \(v=64/u\) and \(h'=-2/h\).
\end{proposition}
\begin{proof}
Let \(\lambda\) be a deformation parameter, and take six elements
\(\mathsf c_0,\ldots,\mathsf c_5\) algebraically independent over \(K(h)\).
Work temporarily over an algebraic closure \(K_{\rm aux}\) of
\(K(h,\mathsf c_0,\ldots,\mathsf c_5)\). On a neighborhood of zero in
\(\mathbb A^1_{K_{\rm aux}}\) consider
\[
 f_\lambda(x_h)=f_h(x_h)+\lambda\sum_{j=0}^5\mathsf c_jx_h^j.
\]
The six coefficients below the leading term at the generic point
are algebraically independent over \(K(h,\lambda)\) by the invertible
affine change of the \(\mathsf c_j\). By \eqref{km:disc} we may shrink
the neighborhood of zero so that the discriminant is invertible.
This generic equation lies in the generic locus for monic sextics.
Over an algebraically closed field every smooth genus-two curve
has such a model after moving the six branch points away from
infinity and rescaling the square coordinate. Thus the parameter
space of monic sextics with distinct roots dominates the moduli
space of genus-two curves. More precisely, mapping the six indeterminates of the universal
monic sextic to these coefficients embeds its rational function
field over \(\Q\) into \(K_{\rm aux}(\lambda)\). Extend this
embedding to algebraic closures. Any birational identification
at the universal geometric generic point therefore pulls back
to one over \(\overline{K_{\rm aux}(\lambda)}\). This is the
only use of genericity.

The double covers form a smooth proper family of genus-two curves,
as is also seen at infinity using \(x_h^{-1},y_h/x_h^3\).

The relative Jacobian is an abelian scheme. Blow up its finite
\'etale two-torsion subscheme and divide by the lifted inversion.
This gives a smooth projective family \(\mathcal K\) of Kummer
surfaces. Indeed, \'etale locally at a two-torsion section, replace
two relative regular parameters by their antisymmetric parts under
inversion. They remain parameters since the relative tangent action
is multiplication by \(-1\). Denote them by \(z_1,z_2\). On the
blowup chart \((z_1,z_2/z_1)\) the quotient has parameters
\((z_1^2,z_2/z_1)\), and the other chart has the indices interchanged.
Away from the exceptional divisors the quotient map is \'etale.
The construction commutes with taking fibres, as can be checked
on these charts using invariants in characteristic zero.

Use the invariants of \(f_\lambda\) in Kumar's cubic, with the
constant scale and translation of Lemma~\ref{km:invariants}.
The resulting projective Weierstrass family \(\mathcal A^{\rm fam}\) lies
in a plane bundle over the product of \(\PP^1_T\) and the parameter
curve. It is flat over the curve because its equation cuts out a
Cartier divisor on each fibre of the ambient bundle over the curve.
Its special member is \(\mathcal A_u\). In the special and generic
members the generic plane cubic over the \(T\)-line is smooth, since
the discriminant is already a nonzero polynomial at \(\lambda=0\).
Moreover every plane above a point of the \(T\)-line carries a
nonzero cubic equation, so an irreducible surface component cannot
lie over a single point. Hence each member under consideration is
geometrically irreducible and generically reduced. Being a hypersurface
in a smooth ambient space, it has no embedded associated points
and is reduced. This verifies the integrality requirements in
Lemma~\ref{km:specialize}.

Kumar's theorem \cite[Theorem~11]{K} identifies the geometric
generic fibres birationally. By Lemma~\ref{km:bad} the special
Weierstrass member has nonruled smooth model \(\widetilde{\mathcal A}_u\).
Lemma~\ref{km:specialize} now gives a birational identification
between \(\widetilde{\mathcal A}_u\) and \(N_h\) over \(K_{\rm aux}\), applied with
\(\mathcal X_1=\mathcal K\) and \(\mathcal X_2=\mathcal A^{\rm fam}\).

We remove the auxiliary transcendental constants. Take affine
charts over \(K(h,\sqrt{\beta})\) and fix finite degree bounds
from rational functions describing the two maps over \(K_{\rm aux}\).
With their coefficients as unknowns, impose the equations of the
images and the two inverse identities after clearing denominators.
Each such identity belongs to a finite-dimensional subspace of an
affine coordinate ring spanned by the monomials that occur.
In a basis over the ground field, vanishing is a finite system of
polynomial equations. For every denominator, including those in the
compositions, choose a coordinate nonzero at the given solution and
require it to be invertible. These conditions define a nonempty
scheme of finite type over the ground field. A closed point has a
finite residue extension and yields inverse rational maps over that
extension.

Both smooth projective surfaces are K3 surfaces, by
Lemma~\ref{km:bad} and the Kummer construction
\cite[Chapter~1]{Huy}. A birational map between
them is an isomorphism. To see this, resolve the graph. The pullbacks
of the two nowhere vanishing two-forms to the common smooth resolution
are proportional by birational invariance of the geometric genus.
Their zero divisors are supported precisely on the respective
exceptional loci, as follows from the blowup formula for the canonical
divisor of a smooth surface. The projections therefore contract the
same curves. Their fibres are connected and each projection is
constant on the fibres of the other. Equivalently, the image of the
common resolution in the product has proper quasi-finite birational
projections to normal surfaces, hence both projections are
isomorphisms. Finally \((v-16)/(v-4)=4/h^2\), proving the claim
for the second parameter.
\end{proof}

\subsection{Controlling the extension degree}
We now replace the unrestricted finite extension from the preceding
argument. Only two divisor classes on each elliptic surface will
enter the stabilizer computation.

\begin{lemma}\label{field}
There is a finite extension \(L/K\) of degree \(2^{m_2}3^{m_3}\),
with \(m_2,m_3\) nonnegative integers, containing \(h\),
\(\sqrt{\beta}\) and the corresponding scaling root for \(v\),
over which both isomorphisms of Proposition~\ref{collision} are
defined. In particular there are degree-eight rational maps
\[
 F_u:S_u\dashrightarrow N_h,\qquad
 F_v:S_v\dashrightarrow N_{h'}
\]
over this same field.
\end{lemma}
\begin{proof}
Adjoin \(h,\sqrt{\beta}\) and \(\sqrt{-(v-4)^2/27}\), and then
split the two branch polynomials. For each parameter this requires
only the roots of a quadratic, the cube roots of unity, and a cube
root of one quadratic root, since the other root is its reciprocal.
The field obtained, denoted by \(L_0\), has degree supported on
two and three.

For either Jacobian all its two-torsion is rational over \(L_0\).
Indeed, let \(W_i\) denote the six ramification points of the double
cover and \(D_{\rm hyp}\) a fibre divisor. Since
\(2W_i\sim D_{\rm hyp}\), the fifteen classes
\([W_i+W_j-D_{\rm hyp}]\), \(i<j\), have order dividing two.
No \(W_i+W_j\) with \(i\ne j\) is a fibre. A degree-two divisor
moving in a pencil on a genus-two curve is canonical by
Riemann--Roch and thus belongs to the hyperelliptic pencil.
It follows that the fifteen classes are nonzero and pairwise
distinct. Together with zero they give all \(2^4\) points.

For either Kummer surface \(N\), its sixteen exceptional curves
are consequently defined over \(L_0\). They are disjoint smooth
rational curves of self-intersection \(-2\) by adjunction.
Their classes together with an ample class defined over \(L_0\)
span a nondegenerate subspace \(V_{\rm div}\) of dimension seventeen
in \(\NS(N_{\overline K})_{\Q}\). Indeed the orthogonal projection
of the ample class off the negative definite span of the curves
has positive square. The orthogonal complement of \(V_{\rm div}\)
in the rational N\'eron--Severi group has dimension at most three.
For this bound one can embed \(\overline K\) into \(\C\) and use
the Hodge number \(h^{1,1}=20\) of a complex K3 surface
\cite[Chapter~1]{Huy}. The group of divisor classes is torsion-free
and has \(\Pic^0=0\), by the same comparison and the exponential
sequence.

The Galois action on the full lattice has finite image, since
finitely many generating divisors are defined over a common finite
extension. It fixes \(V_{\rm div}\) pointwise, so its image acts
faithfully on the rational complement. If a prime \(\ell\)
divides the order of the image, Cauchy's theorem gives an operator
of order \(\ell\). Its characteristic polynomial over \(\Q\) has
the cyclotomic polynomial of degree \(\ell-1\) as a factor.
Thus \(\ell-1\le3\), leaving only \(2,3\). Passing successively
to the kernels for the two Kummer surfaces gives a field \(L_1\)
over which all their geometric divisor classes are fixed, still
with \([L_1:K]\) supported on \(2,3\).

Fix a geometric isomorphism \(\mathsf f\colon \widetilde{\mathcal A}_u\to N_h\) from
Proposition~\ref{collision}. Denote by \(F_{\rm fib}\) the fibre class
of \(\widetilde{\mathcal A}_u\to\PP^1_T\) and by \(O_{\rm sec}\) its zero section. Both classes
are defined over \(K\). For \(\theta\in\Gal(\overline K/L_1)\),
the images of these two classes under \(\mathsf f\) are Galois fixed.
Consequently \(\mathsf f^{-1}\circ \mathsf f^\theta\) preserves \(F_{\rm fib}\) and \(O_{\rm sec}\)
as line bundle classes on \(\widetilde{\mathcal A}_u\). The complete system \(|F_{\rm fib}|\)
is exactly the elliptic pencil by connectedness of the fibres and
the projection formula applied to \(\mathcal O_{\PP^1}(1)\).
The section \(O_{\rm sec}\) is the unique effective divisor in its class.
Indeed \(O_{\rm sec}^2=-2\) forces every such representative to contain
\(O_{\rm sec}\), and the remaining effective divisor is linearly trivial.
Thus the automorphism preserves the fibration and its zero section.

The induced base automorphism must fix the three distinct places
of minimal discriminant orders \(11,6,1\), each unique by
Lemma~\ref{km:bad}. Hence it is the identity. On the generic elliptic
fibre the automorphism fixes the origin. Its \(j\)-invariant
\(c_4^3/\Delta\) has a pole at zero, so it is different from both
\(0\) and \(1728\). On a short Weierstrass equation with both
coefficients nonzero, a change preserving the origin and the
equation scales the coordinates by \(d^2,d^3\) with \(d^4=d^6=1\).
The only possibilities are therefore the identity and inversion.
Restriction to the generic fibre is injective by separatedness.
We conclude that the orbit of \(\mathsf f\) has size at most two.

The stabilizer is open because \(\mathsf f\) is defined over some finite
extension. Its fixed field has degree at most two over \(L_1\).
The graph descends to this field by Galois descent of closed
subschemes, and both graph projections descend as isomorphisms
by faithful flatness. Applying the same argument for \(v\) over
this enlarged field gives \(L\). Composing the degree-eight maps
of Proposition~\ref{deg8} with these identifications, using the
birational models \(\widetilde{\mathcal A}_u,\widetilde{\mathcal A}_v\), gives the asserted maps.
\end{proof}

\section{The degree-64 map between the Kummer surfaces}\label{middle}
The maps \(F_v\) and \(F_u\) of the preceding construction end on
different Kummer surfaces. We connect those surfaces over \(K(h)\),
where \(h'=-2/h\). The degrees and the direction of all three arrows
will enter the normalization of the correspondence.

\subsection{Two elliptic quotients and their norm maps}
Each Jacobian is isogenous to the product of two elliptic curves,
obtained as quotients of the genus-two curve by two involutions. We
compute the degrees of the two isogenies between the Jacobian and
the product.
Write \(r\) for either \(h\) or \(h'\), so that \(a_r=3r-r^3\).
For each sign \(\epsilon\in\{1,-1\}\), let \(E_{r,\epsilon}\)
denote the smooth projective model of
\[
 \mathsf y^2=(\mathsf x-2\epsilon)(\mathsf x^3-3\mathsf x+a_r),
 \qquad O_{r,\epsilon}=(2\epsilon,0).
\]
The cubic has discriminant \(27(4-a_r^2)\ne0\), and its value at
\(2\epsilon\) is \(a_r+2\epsilon\ne0\). The quartic thus has four
simple roots. Its degree-two map to the \(\mathsf x\)-line is unramified
over infinity, so Riemann--Hurwitz gives genus one. We take
\(O_{r,\epsilon}\) as origin and use it to identify this elliptic
curve with its Jacobian.

\begin{lemma}\label{mid:norm}
There are degree-two morphisms
\begin{equation}\label{mid:quot}
 \pi_{r,\epsilon}\colon H_r\longrightarrow E_{r,\epsilon},
 \qquad
 \mathsf x=x_r+x_r^{-1},\qquad \mathsf y=y_r(x_r-\epsilon)/x_r^2 .
\end{equation}
Put \(A_r^{\rm ell}=E_{r,1}\times E_{r,-1}\). The homomorphisms
\[
\begin{aligned}
 \mathcal N_r\colon J_r&\longrightarrow A_r^{\rm ell},
 &D&\longmapsto(\pi_{r,1*}D,\pi_{r,-1*}D),\\
 \mathcal I_r\colon A_r^{\rm ell}&\longrightarrow J_r,
 &(D_+,D_-)&\longmapsto\pi_{r,1}^*D_++\pi_{r,-1}^*D_-
\end{aligned}
\]
on degree-zero divisor classes are isogenies of degree four.
\end{lemma}
\begin{proof}
The identities
\[
 \mathsf x-2\epsilon=(x_r-\epsilon)^2/x_r,\qquad
 \mathsf x^3-3\mathsf x+a_r=y_r^2/x_r^3
\]
give the equation of the target. The map extends uniquely through
the points over \(x_r=0,\infty\) by properness and regularity of the
source curve. Its function field extension has degree at most two,
since \(x_r^2-\mathsf x x_r+1=0\) and \(y_r\) is recovered from \(x_r,\mathsf y\).
The nonidentity involution
\[
 \iota_{r,\epsilon}\colon
 (x_r,y_r)\longmapsto (x_r^{-1},-\epsilon y_r/x_r^3)
\]
preserves the sextic equation and fixes \(\mathsf x,\mathsf y\). This proves
the degree assertion and identifies the deck group.

On geometric divisors, pullback after pushforward sends a point to
the sum of that point and its deck transform, counting a fixed point
twice. The involutions for the two signs differ by the hyperelliptic
involution of \(H_r\). The latter acts by negation on \(J_r\),
since every point plus its hyperelliptic conjugate is a fibre
of the same pencil. We obtain
\begin{equation}\label{mid:twice}
 \mathcal I_r\mathcal N_r
 =\sum_{\epsilon=\pm1}\bigl(\id+(\iota_{r,\epsilon})_*\bigr)
 =[2]_{J_r}.
\end{equation}
Thus \(\mathcal N_r\) has finite kernel and is surjective by
dimension. The same equality makes \(\mathcal I_r\) surjective
with finite kernel.

We compute the kernel of \(\mathcal N_r\) directly over an algebraic
closure. By \eqref{mid:twice} it lies in \(J_r[2]\).
As proved in Lemma~\ref{field}, its fifteen possible nonzero
classes are indexed by unordered pairs of distinct Weierstrass
points. More explicitly, for any fibre \(D_{\rm hyp}\) of the
hyperelliptic pencil, we have
\[
 [W_i+W_j-D_{\rm hyp}]=[W_i-W_j]=[W_j-W_i],
\]
since \(2W_i\sim 2W_j\sim D_{\rm hyp}\). This description makes
the two norm maps easy to evaluate on every candidate in the kernel.

The six roots of the sextic are grouped into three reciprocal
pairs, since the sextic is reciprocal and \(\pm1\) are not roots.
For either sign, two Weierstrass points have the same image in
\eqref{mid:quot} exactly when their abscissas form one such pair.
Indeed their ordinates \(\mathsf y\) are zero and equality of \(\mathsf x\)
is the quadratic relation above. A difference of images is zero
in the Jacobian of the elliptic curve exactly when the points
coincide. Thus \(\ker\mathcal N_r\) has four geometric points.
The characteristic is zero, so its degree is four. Since
\(\deg[2]_{J_r}=16\), equation \eqref{mid:twice} gives
\(\deg\mathcal I_r=4\).
\end{proof}

\subsection{Changing the parameter on each elliptic factor}
The two signs can be treated separately. The branch point with
\(\mathsf x=r\) is rational because \(r^3-3r+a_r=0\). Moving it to
abscissa zero exhibits the kernel of the required isogeny.

\begin{lemma}\label{mid:two}
For either \(r\) and each sign \(\epsilon\) there is a degree-two
isogeny \(E_{r,\epsilon}\to E_{-2/r,\epsilon}\) over \(K(h)\).
\end{lemma}
\begin{proof}
Fix the sign and set
\[
 b_{r,\epsilon}=a_r+2\epsilon=-(r-2\epsilon)(r+\epsilon)^2,
 \qquad t_\epsilon=\mathsf x-2\epsilon .
\]
Use local coordinates \(z_0=b_{r,\epsilon}/t_\epsilon\) and
\(y_0=b_{r,\epsilon}\mathsf y/t_\epsilon^2\). Expanding the cubic at
\(2\epsilon\) gives
\[
 \begin{aligned}
 \mathsf y^2&=t_\epsilon(t_\epsilon^3+6\epsilon t_\epsilon^2+
                       9t_\epsilon+b_{r,\epsilon}),\\
 y_0^2&=z_0^3+9z_0^2+6\epsilon b_{r,\epsilon} z_0+b_{r,\epsilon}^2.
 \end{aligned}
\]
At \(\mathsf x=r\) we have \(z_0=-(r+\epsilon)^2\). Translate by
\(x_0=z_0+(r+\epsilon)^2\). The constant term vanishes and the two
remaining coefficients are
\begin{equation}\label{mid:wp}
 \begin{aligned}
 y_0^2&=x_0(x_0^2+p_{r,\epsilon}x_0+q_{r,\epsilon}),\\
 p_{r,\epsilon}&=9-3(r+\epsilon)^2=-3(r^2+2\epsilon r-2),\\
 q_{r,\epsilon}&=3(r+\epsilon)^4-18(r+\epsilon)^2+6\epsilon b_{r,\epsilon}
                  =3(r-\epsilon)(r+\epsilon)^3 .
 \end{aligned}
\end{equation}
These substitutions are invertible in the function field. The point
\(O_{r,\epsilon}\) maps to infinity, since \(t_\epsilon\) has a
double zero there and \(\mathsf y\) a simple zero. Thus the isomorphism
of smooth projective models preserves the origins.

Abbreviate \(p_{r,\epsilon},q_{r,\epsilon}\) by \(\mathfrak p,\mathfrak q\) in
this computation. For the quotient put
\[
 x_1=x_0+\mathfrak p+\mathfrak q/x_0,\qquad y_1=y_0(1-\mathfrak q/x_0^2).
\]
Equation \eqref{mid:wp} gives \(x_1=y_0^2/x_0^2\), whence
\[
 y_1^2=x_1(x_0-\mathfrak q/x_0)^2
       =x_1\bigl(x_1^2-2\mathfrak px_1+\mathfrak p^2-4\mathfrak q\bigr).
\]
With \(r^\flat=-2/r\), the needed identities are
\[
 \begin{aligned}
 -2\mathfrak p&=6(r^2+2\epsilon r-2)=r^2p_{r^\flat,\epsilon},\\
 \mathfrak p^2-4\mathfrak q&=-3(r+2\epsilon)(r-2\epsilon)^3
                  =r^4q_{r^\flat,\epsilon}.
 \end{aligned}
\]
Consequently \((x_1/r^2,y_1/r^3)\) satisfies \eqref{mid:wp} for
\(r^\flat\). All the factors divided out are nonzero as functions
of the transcendental parameter \(r\). The curves are smooth
also in these coordinates since \(\mathfrak q(\mathfrak p^2-4\mathfrak q)\ne0\).

The rational map extends over the two poles of \(x_1\) on the
source, the origin and \((0,0)\), sending both to the origin.
It is a group homomorphism because a pointed morphism of elliptic
curves agrees under the degree-zero divisor identifications with
its pushforward on Jacobians. The function \(x_1\) has degree
two in \(x_0\), as \(\mathfrak q\ne0\). Both elliptic abscissas have degree
two, so comparing degrees in the resulting square of maps gives
degree two for the elliptic morphism. This proves the claim.
\end{proof}

\begin{proposition}\label{deg64}
There is a dominant rational map
\(\Upsilon\colon N_{h'}\dashrightarrow N_h\) of degree \(64\) over \(K(h)\).
\end{proposition}
\begin{proof}
Apply Lemma~\ref{mid:two} with \(r=h'\), so \(r^\flat=h\).
The product \(\Lambda^{\rm ell}\colon A_{h'}^{\rm ell}\to A_h^{\rm ell}\)
of the two isogenies has degree four. By Lemma~\ref{mid:norm}
the composite
\[
 J_{h'}\xrightarrow{\ \mathcal N_{h'}\ } A_{h'}^{\rm ell}
 \xrightarrow{\ \Lambda^{\rm ell}\ } A_h^{\rm ell}
 \xrightarrow{\ \mathcal I_h\ } J_h
\]
has degree \(4\cdot4\cdot4=64\). As a homomorphism it commutes
with negation, hence gives a map on the quotient function fields
and a dominant rational map of the resolved Kummer surfaces.
Each rational quotient \(J_r\dashrightarrow N_r\) has degree
two, since negation acts freely away from the finite two-torsion
locus and resolution preserves the function field. Comparing the
two composites from \(J_{h'}\) to \(N_h\) gives
\(2\deg \Upsilon=64\cdot2\). All formulas used for the composite are
over \(K(h)\). The count in Lemma~\ref{mid:norm}
uses geometric points only to measure the degree.
\end{proof}

\section{Descent and normalization of the K3 correspondence}\label{desc}
A sum of conjugate graphs could have zero action on the line of
two-forms if the conjugate multipliers cancelled. We determine each
multiplier over \(K\) before taking the trace. The graph degrees
determine their product. The variation of the two-form determines
their ratio.

\subsection{Graph actions on regular two-forms}
We first record how to compute with a dominant rational map even
when it has points of indeterminacy. For a smooth projective surface
\(\mathcal S\) write \(\mathcal H(\mathcal S)=H^0(\mathcal S,\Omega^2_{\mathcal S})\), viewed as the top
Hodge subspace of \(H^2_{\rm dR}(W)\) over the field of definition.

\begin{lemma}\label{mid:graph}
Let \(f\colon \mathcal S_1\dashrightarrow \mathcal S_2\) be a generically finite
dominant rational map of degree \(m\) between smooth projective
surfaces in characteristic zero, with both \(\mathcal H(\mathcal S_i)\)
one-dimensional. Relative to any fixed nonzero generators of
these lines, the two scalars for \([f]_*\) and
\((\transpose[f])_*\) have product \(m\).
\end{lemma}
\begin{proof}
Resolve the graph closure, with projections
\(j_1\colon\widetilde{\mathcal S}\to \mathcal S_1\) and \(j_2\colon\widetilde{\mathcal S}\to \mathcal S_2\).
The fundamental class of the resolution pushes to that of the graph
with multiplicity one. The projection formula therefore gives
the two actions as \(j_{2*}j_1^*\) and \(j_{1*}j_2^*\).
All four maps preserve the top Hodge subspace. For pushforwards
this follows from the cohomological trace in equal dimension,
or from its description as the adjoint of pullback under the
Poincar\'e pairings. On the finite separable open it is the
ordinary trace of differentials, as is seen by summing over
the local sheets after complex base change. For this argument
one can first descend the finitely many varieties and morphisms
to a finitely generated subfield of characteristic zero and
embed it into \(\C\).

The pullback \(j_1^*\) on regular two-forms is an isomorphism.
Indeed a form on the resolution gives a regular form on the open
where the proper birational map to the smooth surface \(\mathcal S_1\) is
an isomorphism. This includes all codimension-one points by the
valuative criterion at their discrete valuation rings. The form
extends across the finite complement since the canonical sheaf
is locally free on a normal surface. The projection formula gives
\(j_{1*}j_1^*=\id\) and \(j_{2*}j_2^*=m\,\id\), using the degrees
one and \(m\) on fundamental classes. Thus \(j_1^*j_{1*}=\id\)
on \(\mathcal H(\widetilde{\mathcal S})\), and
\[
 [f]_*(\transpose[f])_*=j_{2*}j_1^*j_{1*}j_2^*
                       =m\,\id\quad\text{on }\mathcal H(\mathcal S_2).
\]
This is the stated scalar identity.
\end{proof}

\subsection{The horizontal pairing and the finite trace}
We now apply the lemma to the two degree-eight maps and the
degree-64 map. We keep the prescribed residue generators at both
ends. This fixes the scaling needed for the subsequent transport
to the threefold.

\begin{proposition}\label{k3trace}
There is a correspondence \(\mathcal C_{\rm K3}\in\CH^2(S_v\times_K S_u;R)\),
where \(R=\Z[1/6]\), satisfying
\begin{equation}\label{K}
 (\mathcal C_{\rm K3})_*\eta_v=\frac{u}{8}\eta_u,\qquad
 (\transpose \mathcal C_{\rm K3})_*\eta_u=\frac{8}{u}\eta_v .
\end{equation}
\end{proposition}
\begin{proof}
Take \(L/K\) as in Lemma~\ref{field}, containing \(h\) and
carrying the two identifications of Proposition~\ref{collision}.
Proposition~\ref{deg64} requires no further extension. Over \(L\)
the diagram is
\[
 S_v \ \overset{F_v}{\dashrightarrow}\ N_{h'}
 \ \overset{\Upsilon}{\dashrightarrow}\ N_h
 \ \overset{F_u}{\dashleftarrow}\ S_u .
\]
Use graph closures to form the integral cycle class
\[
 \mathcal D_L=\transpose[F_u]\circ[\Upsilon]\circ[F_v]
 \ \in\CH^2\bigl((S_v\times_K S_u)_L\bigr).
\]
Composition here pulls back the two classes to the smooth triple
product, takes their intersection product and pushes to the outer
factors. This construction has integral coefficients, and the
cycle class map carries it to composition by the projection formula.
In particular the last arrow acts by the transposed graph.
Define \(c_+,c_-\in L\) by
\[
 (\mathcal D_L)_*\eta_v=c_+\eta_u,\qquad
 (\transpose\mathcal D_L)_*\eta_u=c_-\eta_v .
\]
The two intermediate Kummer surfaces are K3 surfaces by the
identifications of Proposition~\ref{collision}. Choose arbitrary
generators of their two-form lines.
Each graph and its transpose occur once in the product of the
two scalars, and the intermediate choices cancel. By
Lemma~\ref{mid:graph} we have
\begin{equation}\label{mid:product}
 c_+c_-=8\cdot64\cdot8=4096 .
\end{equation}

\paragraph{Variation over the field of the maps.}
The derivation \(\partial_u=\dd/\dd u\) extends uniquely from
\(K\) to \(L\) by separability. Geometrically, normalize an open
of the \(u\)-line in \(L\) and remove the ramification points.
After further shrinking this smooth curve, both surfaces spread
to smooth projective families and a representative of
\(\mathcal D_L\) spreads to a cycle in their relative product.
One may take closures and use generic flatness on each component.
Its action on degree-two de Rham cohomology commutes with the two
Gauss--Manin connections. To see this, pass to the complex families.
The absolute cycle class restricts to the fibre classes, and in a
local differentiable trivialization of the smooth proper product
these restrictions agree by homotopy invariance. The K\"unneth
decomposition, cup products and integrations along the fibres
commute with transport. Thus the induced maps on cohomology
are horizontal. De Rham comparison with connection and faithful
scalar extension give the same identity at the generic point over
\(L\). The transpose is the cup-product adjoint by the defining
push-pull formula for a correspondence.

Write \((\, ,\,)_u,(\, ,\,)_v\) for the two trace pairings.
Let \(\nabla\) mean covariant differentiation along \(\partial_u\)
on either pulled-back system, and use \(\nabla_v\) for differentiation
in the original parameter \(v\) of the second K3 pencil. With primes
denoting \(\partial_u\) on scalars, the chain rule gives
\[
 \nabla^2\eta_v=(v')^2\nabla_v^2\eta_v+v''\nabla_v\eta_v,\qquad
 \nabla^2(c_+\eta_u)=c_+\nabla^2\eta_u+
                       2c_+'\nabla\eta_u+c_+''\eta_u .
\]
A regular two-form on a surface pairs to zero with itself. The
first derivative of this equality gives zero pairing with its
first covariant derivative, since the pairing is symmetric and
horizontal. Applying these two vanishings on each side yields
\begin{equation}\label{mid:variation}
 \begin{aligned}
 c_+\mathfrak Y(u)
  &=(\eta_u,\nabla^2(c_+\eta_u))_u\\
  &=(\eta_u,(\mathcal D_L)_*\nabla^2\eta_v)_u\\
  &=((\transpose\mathcal D_L)_*\eta_u,\nabla^2\eta_v)_v\\
  &=c_-(v')^2\mathfrak Y(v).
 \end{aligned}
\end{equation}
The same constant \(C_{\mathfrak Y}\ne0\) in Lemma~\ref{yuk} occurs in both
values of \(\mathfrak Y\), because \(S_v,\eta_v\) are obtained by
substitution in the same pencil with the same residue convention.
Since \(v'=-64/u^2\) and
\(P_0(v)=64^3(u-4)(u-16)/u^4\), we obtain
\[
 \frac{c_+}{c_-}=(v')^2\frac{P_0(u)}{P_0(v)}=\frac{u^2}{64}.
\]
Together with \eqref{mid:product} this gives \(c_+^2=64u^2\).
In the field \(L\) the only possibilities are therefore
\begin{equation}\label{mid:sign}
 c_+=\varepsilon\,8u,\qquad c_-=\varepsilon\,512/u,\qquad
 \varepsilon\in\{1,-1\}.
\end{equation}
In particular both scalars belong to \(K\). The sign for a chosen
diagram is fixed by its action. Equivalently it equals
\(
 ((\mathcal D_L)_*\eta_v,\nabla^2\eta_u)_u/
 (8u\mathfrak Y(u)).
\)

\paragraph{Trace of the cycle.}
Let \(\pi_L\colon(S_v\times_K S_u)_L\to S_v\times_K S_u\)
be the finite projection. Define
\begin{equation}\label{mid:trace}
 \mathcal C_{\rm K3}=\frac{\varepsilon}{64[L:K]}\,(\pi_L)_*\mathcal D_L .
\end{equation}
The denominator is a unit of \(R\) by Lemma~\ref{field}.
Over a normal closure of \(L/K\), the algebra obtained by base
change from \(L\) is a product of copies of the normal closure,
one for each \(K\)-embedding of \(L\). Flat base change for
proper pushforward thus identifies the trace cycle with the sum
of all the conjugates, counted with these embeddings even if some
cycles coincide. No division by the degree of the normal closure
occurs. Each embedding fixes both residue generators and both
scalars in \eqref{mid:sign}. Hence each of the \([L:K]\) conjugates
acts by \(c_+\) and \(c_-\), and \((\pi_L)_*\mathcal D_L\) and its transpose
act by \([L:K]c_+\) and \([L:K]c_-\). Consequently the two actions of
\eqref{mid:trace} have multipliers
\[
 \frac{\varepsilon}{64}\,c_+=\frac{u}{8},
 \qquad \frac{\varepsilon}{64}\,c_-=\frac{8}{u}.
\]
These equalities descend by faithful scalar extension. This proves
\eqref{K} over \(K\).
\end{proof}

\section{Transport along the two-parameter family}\label{transport}
An equality on the two-forms of a generic surface must be related
to an action on the three-forms of the cover. This passage changes
the multiplier by the differential of a map of base curves.
We will construct a cycle over the graph of a base involution, then
differentiate the resulting equality of sections before specializing.

\subsection{The involution and the two curve fields}
The involution of the base exchanges the parameters \(u\) and
\(v=64/u\) of the quartic pencil, and each cover is fibred by quartic
K3 surfaces over a curve. We identify the two curves and their
function fields.
In the notation of Section~\ref{familybase}, put
\begin{equation}\label{psi}
 \Psi(\xi)=(s',M')=\left(\frac{64s}{A^2},\frac{64M}{A^2}\right),
 \qquad A'=s'+M'=\frac{64}{A}.
\end{equation}
For \(j=2,4\) direct expansion gives
\[
 A^2D_j(\Psi(\xi))=(j^2 A+64)^2-256j^2M
                           =j^4D_{8/j}(\xi).
\]
Hence \(\Psi\) preserves the open \(B\), and the expression for
\(A'\) gives \(\Psi^2=\id_B\). At \(b\) one has \(A^2=64\), so
\(\Psi(b)=b\). This is the involution of \cite[\S6.2, (6.5)]{XW}.
Their sum parameter is denoted here by \(A\), leaving \(u\) for
the parameter of the K3 surface.

For the next calculation work at the generic point
\(\xi\) of \(B\), over the field \(K_B=\Q(s,M)\). On the chart
\(X_4=1\) use the functions
\[
   \varsigma_+=\sum_{i=1}^4 X_i,\qquad
   \varsigma_-=\sum_{i=1}^4 X_i^{-1},\qquad u=\varsigma_+\varsigma_-,\qquad z=X_5 .
\]
Putting \(X_0=-\varsigma_+-z\) in \eqref{Y} gives
\[
 f_-=\frac{s}{\varsigma_++z}+\varsigma_-+\frac Mz
       =\frac{\mathcal Q_\xi(z)}{z(\varsigma_++z)},\qquad
 \mathcal Q_\xi(z)=\varsigma_- z^2+(u+A)z+M\varsigma_+ .
\]
The projection to \(X_1,X_2,X_3\) is dominant. At a generic point
of this torus both \(\varsigma_-,\varsigma_+\) are nonzero, the quadratic has
two roots over an algebraic closure and neither \(0\) nor \(-\varsigma_+\)
is a root, by its values \(M\varsigma_+\) and \(-s\varsigma_+\).
The function \(u\) is nonconstant there, for instance by setting
\(X_2=X_3=1\). Thus \(u\) is transcendental over \(K_B\).
This is the embedding of \(K=\Q(u)\) used from now on.

Put \(y=\mathcal Q_\xi'(z)=2\varsigma_- z+u+A\), the derivative with respect
to \(z\) keeping \(X_1,X_2,X_3\) fixed. On \(\mathcal Q_\xi(z)=0\),
\begin{equation}\label{curve}
 y^2=(u+A)^2-4Mu=u^2+2(s-M)u+A^2 .
\end{equation}
The polynomial on the right has discriminant \(-16sM\ne0\), so
it is not a square in \(\overline{K_B}(u)\) by its simple zeros.
Let \(\mathscr B_\xi\) be the smooth projective curve with function
field \(K_B(u,y)\), and put \(K_{\rm cur}=K_B(\mathscr B_\xi)\).
The functions \(u,y\) define a dominant rational map from
\(Y_\xi\) to this curve. Its generic surface has function field
that of \(S_u\) over \(K_{\rm cur}\).
Indeed identify \((U_0,U_1,U_2,U_3)\) with
\((X_4,X_1,X_2,X_3)\). The one equation in \(X_1,X_2,X_3\) is
\(\phi=u\), and the inverse recovers
\[
             z=(y-u-A)/(2\varsigma_-),\qquad X_0=-\varsigma_+-z .
\]
All denominators are nonzero generically. Conversely this formula
gives \(4\varsigma_-\mathcal Q_\xi(z)=y^2-(u+A)^2+4Mu=0\).
These inverse formulas justify the claimed equality of function
fields without requiring a global morphism to the curve.

For the second cover \(Y_{\Psi(\xi)}\) write \(v,y'\) for the
analogous curve coordinates. The change
\begin{equation}\label{curvemap}
 v=\frac{64}{u},\qquad y'=\frac{64y}{Au}
\end{equation}
identifies its curve field with \(K_{\rm cur}\). In fact
\[
 v^2+2(s'-M')v+(A')^2
   =\frac{64^2}{A^2u^2}\big(A^2+2(s-M)u+u^2\big).
\]
The same transformation with \(A'\) in place of \(A\) is inverse.
The second generic surface is \(S_v\) after field extension to
\(K_{\rm cur}\).

\subsection{The residue factor in both directions}
The holomorphic volume of each cover splits as a differential on the
curve times the residue of the quartic pencil. This splitting converts
multipliers on two-forms into multipliers on three-forms.
Take all differentials in this subsection relative to \(K_B\).
At fixed \(X_1,X_2,X_3\) the derivative of the restriction of
\(f_-\) to \(f_+=0\) with respect to \(z\) is
\(\partial_z f_- -\partial_{X_0}f_-\). Thus, along the intersection,
\[
 \det\frac{\partial(f_+,f_-)}{\partial(X_0,z)}
    =\frac{\mathcal Q_\xi'(z)}{z(\varsigma_++z)}
    =-\frac y{X_0 z}.
\]
The coefficient of \(\dd X_0\wedge\dd z\wedge\nu_Y\) in \(\mu_Y\)
is \(-1/(X_0z)\). Dividing these two expressions gives
\begin{equation}\label{volume}
               \Omega_\xi=\frac{\nu_Y}{y}
                        =\frac{\dd u}{y}\wedge\eta_u .
\end{equation}
For the second equality, \(\nu_Y=\nu\) in the specified coordinates.
At the generic point of the level sets of \(\phi\), take a rational
two-form \(\widetilde\eta\) with
\(\dd\phi\wedge\widetilde\eta=\nu\). For instance, in any
local coordinates beginning with \(\phi\), take the coefficient
of \(\dd\phi\) in this top form. Its relative class on \(\phi=u\)
is precisely the residue \(\eta_u\). Any other lift differs by a
term divisible by \(\dd u\), which disappears in \eqref{volume}.
For the second cover the corresponding identity is
\[
          \Omega_{\Psi(\xi)}=\frac{\dd v}{y'}\wedge\eta_v,
 \qquad
          \frac{\dd v}{y'}=
          \frac{-64\,\dd u/u^2}{64y/(Au)}
          =-\frac Au\,\frac{\dd u}{y}.
\]
The derivative here is along the curve with the two parameters fixed.
The derivative in the two-parameter space will be taken only after
spreading the cycle.

\subsection{Closure and refined restriction}
We spread the K3 correspondence over the graph of the involution
and restrict the resulting relative cycle to points of the base.
Let \(\Psi^*\mathcal Y\) denote the pullback family over \(B\),
with fibre \(Y_{\Psi(\xi)}\) at \(\xi\), and write
\(\mathscr W=\mathcal Y\times_B\Psi^*\mathcal Y\).
For a point \(\xi\) use \(\mathcal T_\xi\) for the restriction of a relative
cycle \(\mathcal T\) on \(\mathscr W\), in the refined sense below.

\begin{proposition}\label{family}
There is a cycle \(\mathcal T\in\CH^3(\mathscr W;R)\) for which,
on every geometric fibre in characteristic zero,
\begin{equation}\label{action}
 (\mathcal T_\xi)_*\Omega_\xi=-\frac8A\Omega_{\Psi(\xi)},\qquad
 (\transpose \mathcal T_\xi)_*\Omega_{\Psi(\xi)}=-\frac A8\Omega_\xi .
\end{equation}
The actions on third cohomology form horizontal maps in both directions.
In particular \(\mathcal T_b\) is an endocorrespondence over \(\Q\) on \(Y_b\).
\end{proposition}
\begin{proof}
\textit{Choosing actual components.}\enspace
Extend the transpose of the cycle of Proposition~\ref{k3trace}
to \(K_{\rm cur}\) using the two field identifications just established.
Take a cycle representative with coefficients in \(R\). Each integral
component is a surface in the product of the two generic K3 surfaces.
Retain only the components dominating both factors. Here is why this
step preserves the two actions on regular two-forms. On a resolution
of a component, a projection of smaller-dimensional image annihilates
the pullback of a top form by the rank of its differential.
Pushforward along such a projection vanishes on the dense open outside
its image, hence vanishes as a regular top form. Both assertions apply
also with the projections reversed. We only need existence of a
representative with the asserted two actions.

For a retained component, restrict to the two birational opens of
the generic surfaces and take its closure in
\(Y_\xi\times_{K_B}Y_{\Psi(\xi)}\) along the graph of
\eqref{curvemap}. Explicitly choose dense opens where both rational
maps to the curves are morphisms. The fibre product over the graph
has the specified generic product as its generic fibre over the
curve. Close there first, and then in the product of the proper
threefolds. Dominance ensures that these restrictions do not remove
the generic point of either projection. A component has function
field of transcendence degree two over \(K_{\rm cur}\), hence three
over \(K_B\). It therefore has codimension three in the product.
Closing once more over \(B\) gives a cycle of dimension \(3+2=5\)
on the smooth \(3+3+2=8\) dimensional \(\mathscr W\). Extend the
coefficients linearly to obtain \(\mathcal T\). Neither closure
requires a division by a degree.

\par\smallskip\noindent\textit{Trace on top differentials.}\enspace
For a retained component denote its field by \(K_Z\). Both
projections are generically finite separable. At the level of
fields the exact sequence of K\"ahler differentials is
\[
 0\longrightarrow K_Z\otimes_{K_{\rm cur}}\Omega^1_{K_{\rm cur}/K_B}
 \longrightarrow\Omega^1_{K_Z/K_B}
 \longrightarrow\Omega^1_{K_Z/K_{\rm cur}}\longrightarrow0 .
\]
The ranks are \(1,3,2\) by separability. On taking determinants,
the first factor is generated by \(\dd u/y\). For a finite separable
extension the trace on top forms is the field trace on coefficients
in a basis of differentials pulled back from the target.
Consequently a differential of the common curve can be pulled out
of the trace. This computes the action of the proper cycle, since
on a resolution one computes pullback and trace on a dense finite
\'etale open, and regular top forms are determined there.
The same argument works for the transpose. Summing over the
components, equations \eqref{K} and \eqref{volume} give
\[
 \begin{aligned}
 (\mathcal T_\xi)_*\Omega_\xi
    &=\frac{\dd u}{y}\wedge\frac8u\eta_v
      =-\frac uA\,\frac8u\,\Omega_{\Psi(\xi)},\\
 (\transpose \mathcal T_\xi)_*\Omega_{\Psi(\xi)}
    &=\frac{\dd v}{y'}\wedge\frac u8\eta_u
      =-\frac Au\,\frac u8\,\Omega_\xi .
 \end{aligned}
\]
This proves \eqref{action} at the generic point.

\par\smallskip\noindent\textit{Restriction at an arbitrary point.}\enspace
For a closed point \(\xi\) the immersion into the smooth base is
regular of codimension two. Let \(j_\xi:\mathscr W_\xi\hookrightarrow
\mathscr W\) be its base change to the smooth product.
The refined pullback \(\mathcal T_\xi=j_\xi^!\mathcal T\) has dimension
\(5-2=3\). In particular this is a cycle of codimension three
even when a component of the set-theoretic fibre is larger than
expected. Use the same construction after field extension for
geometric points. Formation of the Betti class commutes with the
refined pullback by compatibility of the cycle class with regular
immersions \cite[\S\S6.2,19.2]{Fulton}. Hence its class is the
ordinary cohomological restriction of the global class.

Over a contractible analytic neighborhood in \(B(\C)\) both smooth
proper families are differentiably locally trivial. In their product
the embeddings of the fibres are homotopic in these trivializations.
The restrictions of the global class therefore give a locally
constant section of the degree-six cohomology local system.
The K\"unneth projection to bidegree \((3,3)\), cup product and
integration along the source are compatible with parallel transport.
This gives the asserted horizontal action. Because the classes are
algebraic the action respects Hodge filtrations fibre by fibre.
On the open where the representatives are flat, it agrees with the
generic calculation by de Rham comparison. The identities of
holomorphic sections extend from this dense open across every point
of \(B(\C)\), since \(A\) is invertible throughout \(B\).
Equivalently the relative de Rham maps obtained by cup product and
relative trace are regular and agree at the generic point.
The assertion over other characteristic-zero fields follows by scalar
extension of these identities, or by descending the point and its
defining data to a finitely generated subfield of \(\C\).
At the rational fixed point \(b\) the refined pullback itself is
defined over \(\Q\).
\end{proof}

\subsection{The derivative on the sign-isotypic plane}
The logarithmic variations of the last five coefficients relative
to the zeroth one are the differentials of the ratios
\(-1/s,-1/s,-1/s,-1/s,-M/s\) divided by those ratios.
At \(b\) this identifies the parameter tangent space with the plane
\(\mathscr P\) in \(\C^5\) where the first four entries agree, via
\begin{equation}\label{tan:phi}
 \Phi(\dot s,\dot M)=
 \big(-\dot s/7,-\dot s/7,-\dot s/7,-\dot s/7,\dot M-\dot s/7\big)^{\mathrm t}.
\end{equation}
On \(\mathscr P\) write \((\delta_\star,\delta_5)\) for the column
\((\delta_\star,\delta_\star,\delta_\star,\delta_\star,\delta_5)^{\mathrm t}\). In these coordinates the matrix
of \(\Phi\) and its inverse are
\[
 L_{\rm tan}=\begin{pmatrix}-1/7&0\\-1/7&1\end{pmatrix},\qquad
 L_{\rm tan}^{-1}=\begin{pmatrix}-7&0\\-1&1\end{pmatrix}.
\]
Differentiate \eqref{psi} using
\(\dd(64/A^2)=-128(\dd s+\dd M)/A^3\). At \(b\) this gives
\begin{equation}\label{tan:psi}
 \dd\Psi_b
 = \mathrm{Id}_2-\frac14\begin{pmatrix}7&7\\1&1\end{pmatrix}
 =\frac14\begin{pmatrix}-3&-7\\-1&3\end{pmatrix},
 \qquad (\dd\Psi_b)^2=\mathrm{Id}_2 ,
\end{equation}
where \(\mathrm{Id}_2\) denotes the identity matrix of size two.

For a parameter tangent \(\dot\xi\) at \(b\), horizontality of
Proposition~\ref{family} gives
\[
 (\mathcal T_b)_*(\nabla_{\dot\xi}\Omega)_b
  =\dd(-8/A)_b(\dot\xi)\,\Omega_b
     -(\nabla_{\dd\Psi_b\,\dot\xi}\Omega)_b .
\]
The derivative of the scalar lies along the volume, so its class
in \(F^2/F^3\) is zero. For the transpose the target is the unprimed
family and the source the primed one. Differentiating the second
identity in \eqref{action} yields
\((\transpose \mathcal T_b)_*\kappa(\Phi\,\dd\Psi_b\,\dot\xi)=-\kappa(\Phi\dot\xi)\).
More explicitly, if \(\dot\xi=(\dot s,\dot M)^{\mathrm t}\),
the two discarded coefficients of \(\Omega_b\) are
\[
 \dd(-8/A)_b(\dot\xi)=\frac{\dot s+\dot M}{8},
 \qquad
 \dd(-A/8)_b(\dot\xi)=-\frac{\dot s+\dot M}{8}.
\]
In the transposed identity replace \(\dot\xi\) by \(\dd\Psi_b\,\dot\xi\).
As \((\dd\Psi_b)^2=\mathrm{Id}_2\), this gives the same formula for
both actions. In the \(\kappa\)-coordinates on \(\mathscr P\) their
common matrix is therefore
\begin{equation}\label{transport:matrix}
 U_{\rm tan}=-L_{\rm tan}\,(\dd\Psi_b)\,L_{\rm tan}^{-1}
     =\begin{pmatrix}1&-1/4\\0&-1\end{pmatrix}.
\end{equation}
In particular both preserve this plane, and the first coordinate
of the image is \(\delta_\star-\delta_5/4\). No action on its complementary
three-dimensional space has been assumed or computed.

\section{The elliptic cylinder on the cover}\label{cylinder}

We construct the correspondence on the threefold \(Y_b\) that will
supply the elliptic direction. We compute its intersection form including
the sign. The argument uses a product chart over an open subset of the
elliptic curve, so it also specifies which boundary fibres enter the computation.

\subsection{The plane cubic and its origin}

The cylinder is ruled over a plane cubic cut out by the hyperplane
\(X_4+X_5=0\). We first identify this cubic with a pointed elliptic
curve over \(\Q\).

On the projective torus of \(Y_b\), impose \(X_4+X_5=0\). The two
corresponding inverse coordinates cancel since their coefficients at
\(b=(7,1)\) agree. The remaining equations are
\[
 X_0=-(X_1+X_2+X_3),\qquad
 -7/X_0+1/X_1+1/X_2+1/X_3=0.
\]
In homogeneous coordinates \([w_1:w_2:w_3]=[X_1:X_2:X_3]\) define
\begin{align}
 \mathcal F_C(w_1,w_2,w_3)
   &=(w_1+w_2+w_3)(w_1w_2+w_1w_3+w_2w_3)+7w_1w_2w_3,
      \label{ell:cubic}\\
 C&=V(\mathcal F_C)\subset\PP^2_{\Q},\qquad
 O_C=[0:0:1],\nonumber\\
 C^\circ&=\{[w_1:w_2:w_3]\in C:\ w_1w_2w_3(w_1+w_2+w_3)\ne0\}.\nonumber
\end{align}
The complement consists of the three coordinate vertices and the
three permutations of \([1:-1:0]\) up to projective equivalence.
Indeed, setting \(w_3=0\) gives \(w_1w_2(w_1+w_2)=0\), and a
zero of the sum on \(C\) forces a zero coordinate.

\begin{lemma}\label{ell:plane}
The pointed cubic \((C,O_C)\) is isomorphic over \(\Q\) to the
smooth projective Weierstrass model of
\begin{equation}\label{ell:weierC}
 y_C^2=f_C(x_C),\qquad f_C(x)=x(x^2+22x-7),
\end{equation}
with origin at infinity.
\end{lemma}
\begin{proof}
To compare the two curves, use the affine coordinates \(x_C,y_C\) of
\eqref{ell:weierC}. Define
\begin{equation}\label{ell:toPlane}
 [w_1:w_2:w_3]=[-8x_C+2y_C:-8x_C-2y_C:2x_C(1-x_C)] .
\end{equation}
For the inverse put \(s_C=w_1+w_2\), \(t_C=s_C+8w_3\) and set
\[
 x_C=t_C/s_C,\qquad y_C=-4t_C(w_1-w_2)/s_C^2 .
\]
Substitution into the equations gives the polynomial identities
\begin{align*}
 \mathcal F_C(-8x_C+2y_C,-8x_C-2y_C,2x_C(1-x_C))
    &=64x_C^2(y_C^2-f_C(x_C)),\\
 16t_C^2(w_1-w_2)^2-s_C^4 f_C(t_C/s_C)
    &=-64t_C\mathcal F_C(w_1,w_2,w_3).
\end{align*}
The formula for \(f_C(t_C/s_C)\) in the second line is understood
after multiplication by \(s_C^4\). In \eqref{ell:toPlane} the values
of \(s_C,t_C\) are \(-16x_C,-16x_C^2\). In the opposite composition
the coordinates are multiplied by \(-16t_C/s_C^2\).
Thus the formulas are inverse isomorphisms on \(x_C\ne0\) in the affine
model and \(s_Ct_C\ne0\) on the plane cubic.

The discriminant of the polynomial \(f_C\) is \(2^9 7^2\).
The Weierstrass curve is smooth, including at infinity, and has
genus one. The restrictions of \(\mathcal F_C\) to \(s_C=0\)
and \(t_C=0\) are \(-8w_1^2w_3\) and \(56w_3^3\), respectively.
Neither line is a component, even geometrically. Every geometric
component therefore meets the displayed isomorphic open, which
is integral. This also rules out repeated components. The
normalization of \(C\) has genus one, and the arithmetic genus
of this integral plane cubic is \((3-1)(3-2)/2=1\).
The sum of the lengths of the normalization defects is zero.
It follows that \(C\) is smooth and the isomorphism extends uniquely
to the projective curves. For clarity, \(x_C,y_C\) have pole orders
two and three at infinity. The third coordinate of \eqref{ell:toPlane}
has pole order four there, giving \(O_C\). At \((0,0)\) the
uniformizer \(y_C\) has order one and \(x_C\) has order two,
which gives \([1:-1:0]\). These are all the points omitted by the
two affine formulas.
\end{proof}

\subsection{The graph and the two ends of each ruling}

The action of the cylinder is computed on its part over the open
subset \(C^\circ\) of the cubic, which we now describe together with
the two boundary points of each ruling.

For the torus coordinates write \(\varsigma_C=w_1+w_2+w_3\)
and use \(t_{\rm fib}\) as coordinate on \(\mathbb G_m\).
The locus just constructed on the torus is isomorphic to
\(C^\circ\times\mathbb G_m\) via
\[
 ([w_1:w_2:w_3],t_{\rm fib})\longmapsto
 [1:-w_1/\varsigma_C:-w_2/\varsigma_C:-w_3/\varsigma_C:t_{\rm fib}:-t_{\rm fib}].
\]
The inverse records \([X_1:X_2:X_3]\) and \(t_{\rm fib}=X_4/X_0\).
Let \(\mathcal D_{45}\subset C\times Y_b\) be the reduced closure of
the graph of the projection to \(C^\circ\), with the curve factor
first. It is geometrically integral of dimension two, defined over
\(\Q\). In particular its fundamental cycle defines
\[
             \gamma=[\mathcal D_{45}]\in\CH^2(C\times Y_b).
\]
We describe the closure over \(C^\circ\) in order to compute its
action by a smooth closed embedding.

Forgetting \(X_4,X_5\) induces a toric morphism \(V_5\to V_3\),
where \(V_3\) is the permutohedral compactification for four
coordinates. Indeed the lattice map forgets the last two entries
modulo the diagonal, and restricting any weak ordering to four entries
puts its cone in a cone of the target fan. Write \(\mathbb T_3\)
for the open torus of \(V_3\). In the inverse image of this torus
the fan consists of the cones mapping to zero. Their first four
entries agree. Subtracting the common entry leaves the fan of the
weak orderings of \(0,v_4,v_5\) on \(\Z^2\). Write \(V_{\rm fib}\)
for its toric surface. Splitting the lattice by using \(X_0\) to
normalize the torus gives the product
\(\mathbb T_3\times V_{\rm fib}\) over \(\mathbb T_3\).
The map \(C^\circ\to\mathbb T_3\) given by
\([w_1:w_2:w_3]\mapsto[-\varsigma_C:w_1:w_2:w_3]\) is a closed embedding.
Its image is cut out there by the two remaining equations above.

In \(V_{\rm fib}\), the translate \((t_{\rm fib},-t_{\rm fib})\) has closure
\(\PP^1\). Indeed the one-parameter subgroup has primitive direction
\((1,1)\), and both this ray and its opposite occur in the fan.
On the chart of the positive ray take the first torus coordinate
and the ratio of the second to the first. Their restrictions are
\(t_{\rm fib},-1\). On the negative ray use the inverse of the first coordinate
and the same ratio, giving \(t_{\rm fib}^{-1},-1\). These charts give closed
embeddings near the two respective endpoints and distinguish them.
The extended curve is proper, hence already closed in the surface.

The map \(C^\circ\to V_3\) extends to \(C\) by the valuative
criterion since \(C\) is smooth and \(V_3\) proper.
On \(\mathcal D_{45}\) its composite with the first projection agrees
with the toric projection of the second factor, by separatedness
and equality on the dense graph. Every point over \(C^\circ\)
therefore lies inside the product chart just analyzed. The closure
there is \(C^\circ\times\PP^1\) by the two chart computations.
It lies in \(Y_b\) since the latter is closed in \(V_5\).
Writing \(Y^\circ=Y_b\cap(\mathbb T_3\times V_{\rm fib})\),
we have a smooth divisor and a proper projection
\[
 j_C:\mathcal D_{45}^\circ=C^\circ\times\PP^1\hookrightarrow Y^\circ,
 \qquad p_C:\mathcal D_{45}^\circ\longrightarrow C^\circ .
\]
Here the immersion is closed since the two factors embed as closed
subvarieties in the product chart. It is regular of codimension one
because both the source and target are smooth of dimensions two
and three.

\subsection{The pairing in middle cohomology}

Write \(\tau_{45}\) for the automorphism of \(Y_b\) that exchanges the
coordinates \(X_4\) and \(X_5\). It preserves both equations because
\(a_4(b)=a_5(b)=1\), and it is defined over \(\Q\).
The following argument calculates the multiplier of the elliptic
cylinder on this particular model. It gives the intersection block
of Hulek and Verrill \cite[Lemma~5.8]{HV}. We use cup products followed
by integration, with the complex orientation for every Gysin map.

\begin{lemma}\label{cyl}
For any \(\alpha_1,\alpha_2\in H^1(C)\) the map
\(\gamma_*:H^1(C)(-1)\to H^3(Y_b)\) satisfies
\[
 \langle\gamma_*\alpha_1,\gamma_*\alpha_2\rangle_{Y_b}
       =-2\langle\alpha_1,\alpha_2\rangle_C .
\]
Its image is fixed by \([\tau_{45}]_*\), and
\((\transpose\gamma)_*\gamma_*=-2\id\) on \(H^1(C)\), with twists
understood.
\end{lemma}
\begin{proof}
Let \(N_{j_C}\) be the normal line bundle.
Adjunction and the triviality of the canonical bundle of \(Y_b\)
identify it with the canonical bundle of \(\mathcal D_{45}^\circ\).
Restricting to a fibre of \(p_C\) gives \(\mathcal O_{\PP^1}(-2)\).
Consequently \((p_C)_*c_1(N_{j_C})=-2\) in degree zero.

Let \(a_C:C^\circ\hookrightarrow C\) and \(a_Y:Y^\circ\hookrightarrow Y_b\)
denote the open immersions. Write \(H_c^j\) for singular
cohomology with compact supports and rational coefficients, and
\((a_C)_!,(a_Y)_!\) for extension by zero. The exact sequence
\[
 H_c^1(C^\circ)\xrightarrow{(a_C)_!} H^1(C)
       \longrightarrow H^1(C\setminus C^\circ)=0
\]
allows compactly supported lifts \(\widetilde\alpha_1,\widetilde\alpha_2\)
of \(\alpha_1,\alpha_2\). The projection \(p_C\) is proper, so its pullback
preserves compact supports. With these conventions,
\begin{equation}\label{ell:support}
 \gamma_*\alpha_1=(a_Y)_!(j_C)_*p_C^*\widetilde\alpha_1 .
\end{equation}
Indeed the pullback of a representative supported on a compact subset
of \(C^\circ\) meets \(\mathcal D_{45}\) in the smooth graph of
\((p_C,j_C)\) over that subset. Capping with the fundamental class
there and pushing forward to \(Y_b\) gives exactly the right-hand side.
Equivalently, this follows by excision for the cycle class with
supports. In particular the graph over the omitted six points
makes no contribution to \eqref{ell:support}.

Integration of compactly supported classes commutes with extension
by zero. The projection formula and the self-intersection identity
\(j_C^*(j_C)_*\beta=c_1(N_{j_C})\smile\beta\) give
\begin{align*}
 \int_{Y_b}\gamma_*\alpha_1\smile\gamma_*\alpha_2
   &=\int_{\mathcal D_{45}^\circ} p_C^*\widetilde\alpha_1
         \smile c_1(N_{j_C})\smile p_C^*\widetilde\alpha_2\\
   &=-2\int_{C^\circ}\widetilde\alpha_1\smile\widetilde\alpha_2
    =-2\int_C\alpha_1\smile\alpha_2 .
\end{align*}
The self-intersection identity follows by pulling the Thom class
of the normal line back along its zero section. Its degree is even,
so its placement between the two degree-one classes gives the sign
shown. Adjunction of the two graph actions under the pairings and
nondegeneracy on \(H^1(C)\) give the stated composite. Finally \(\tau_{45}\)
acts by \(t_{\rm fib}\mapsto-t_{\rm fib}\) over \(C^\circ\), hence
\(\id_C\times\tau_{45}\) preserves the integral graph closure with its
multiplicity. This proves the invariance already at cycle level.
\end{proof}

\section{A degree-six isogeny from the modular curve}\label{isogeny}

We construct the map from the precise curve \(E=\mathrm X_0(14)\) with
\(O_E\) the cusp at infinity. Its degree enters the normalization
of the pairing. The construction uses modular units to identify the
pointed curve, followed by two maps of Weierstrass equations over \(\Q\).

\subsection{The modular units and their field of definition}

We describe the modular curve by two eta quotients whose divisors are
supported at the cusps, and we check that both are defined over
\(\Q\).

Let \(\Gamma_0(14)\) denote the subgroup of \({\rm SL}_2(\Z)\)
with lower-left entry divisible by fourteen. It acts on the upper
half-plane by fractional linear transformations. The compactified
quotient is the complex curve \(E\). A modular unit is a nonzero
meromorphic modular function with divisor supported at the cusps.
For \(\Im\tau>0\) put \(q_e=\exp(2\pi\mathrm i\tau)\).
For each positive divisor \(\delta\) of fourteen set
\[
  \eta_\delta^{\rm D}=\exp(2\pi\mathrm i\delta\tau/24)
                 \prod_{n\ge1}(1-q_e^{\delta n}),
\]
the Dedekind eta function at \(\delta\tau\). We use
\[
 a_E=\frac{\eta_2^{\rm D}(\eta_7^{\rm D})^7}
             {\eta_1^{\rm D}(\eta_{14}^{\rm D})^7},
 \qquad
 b_E=\frac{(\eta_1^{\rm D})^3\eta_2^{\rm D}(\eta_7^{\rm D})^3}
             {(\eta_{14}^{\rm D})^7}.
\]
In divisor order \(1,2,7,14\) their exponent vectors are
\((-1,1,7,-7)\) and \((3,1,3,-7)\).
For either vector \((r_\delta)\) the weight
\(\frac12\sum_\delta r_\delta\) is zero. The pairs of sums
\((\sum\delta r_\delta,\sum (14/\delta)r_\delta)\)
are respectively \((-48,0)\) and \((-72,48)\).
The products \(\prod\delta^{r_\delta}\) are \(2^{-6}\)
and \(2^{-6}7^{-4}\), both squares in \(\Q\).
The eta-quotient criterion \cite[Proposition~2.1]{Xiong} gives
modular functions with trivial character. The defining product
has neither zeros nor poles in the upper half-plane.

For clarity, the cusp denominators are indexed by \(c\mid14\).
Indeed \(\Gamma_0(14)\backslash{\rm SL}_2(\Z)\) is identified by
the bottom row with
\(\PP^1(\F_2)\times\PP^1(\F_7)\). This follows from reduction of
elementary matrices and the Chinese remainder theorem. Right translation
by an integer adds that integer times the first entry of the bottom
row to its second entry. At each prime the orbits are the point
where the first entry vanishes and its complement. The integer
can be chosen independently at both primes. This gives one cusp
for each \(\gcd(c',14)\) with \(c'\) the first entry of the bottom
row, represented by \(1/c\), and \(1/14\) represents \(O_E\).
For a cusp of denominator \(c\), its width is \(14/c\), since
conjugating translation by \(h\) using a matrix with bottom left
entry \(c\) gives bottom left entry \(-c^2h\). The cusp formula
\cite[Proposition~2.2]{Xiong} gives order
\(\frac{1}{24}\sum_{\delta\mid14}14\gcd(c,\delta)^2r_\delta/(c\delta)\),
as \(\gcd(c,14/c)=1\). In the indicated order the entire calculation is
\[
 \frac{1}{24}
 \begin{pmatrix}
 14&7&2&1\\ 7&14&1&2\\ 2&1&14&7\\ 1&2&7&14
 \end{pmatrix}
 \begin{pmatrix}
 -1&3\\ 1&1\\ 7&3\\ -7&-7
 \end{pmatrix}
 =
 \begin{pmatrix}
 0&2\\ 0&1\\ 2&0\\ -2&-3
 \end{pmatrix}.
\]
In particular the only poles are at \(O_E\).

We justify descent of these functions to \(\Q\).
The standard model has function field
\(\Q(j(\tau),j(14\tau))\), where \(j\) is the elliptic modular
invariant. See \cite[Theorem~2.2.1(1)--(2)]{LoefflerMC}.
Here the two functions are the invariants of an elliptic curve
and its quotient by the specified cyclic subgroup. The cusp \(O_E\)
is rational since it is the unique point of pole order one for
\(j(\tau)\), by the four widths and the simple pole on \(X(1)\).
Both generators have rational Laurent series in \(q_e\).
Every automorphism of \(\C\) over \(\Q\) therefore acts on the
expansion of a rational function in the two generators by acting
coefficientwise. Expansion is injective, and the Euler products
give rational coefficients for both \(a_E,b_E\). Hence each is fixed.
More explicitly, expand each function uniquely in powers of
\(j(14\tau)\) below its minimal degree over \(\C(j(\tau))\).
The fixed coefficients lie in \(\Q(j(\tau))\), by writing each
as a reduced fraction with monic denominator. This proves the
claimed descent.

\subsection{An equation with its marked point}

The pole orders determine how far to compute the expansions.
For an exponent vector \(r\), after removal of the initial power
\(q_e^{\sum\delta r_\delta/24}\), the coefficient of \(q_e^m\)
for \(0\le m\le6\) is
\[
 \sum_{\sum_{\delta,n}\delta n j_{\delta,n}=m}
   \prod_{\delta\mid14,\ 1\le n\le 6/\delta}
         (-1)^{j_{\delta,n}}\binom{r_\delta}{j_{\delta,n}},
\]
where the indices \(j_{\delta,n}\) are nonnegative integers in the
displayed product range. This is the finite truncation of the Euler
product. In increasing degree the resulting coefficient lists are
\[
 \begin{array}{c|rrrrrrr}
 &0&1&2&3&4&5&6\\\hline
 q_e^2 a_E&1&1&1&2&2&3&4\\
 q_e^3 b_E&1&-3&-1&8&-1&-2&-7
 \end{array}
\]
and convolution gives the following coefficients of the terms of a
single modular function.
\[
\begin{array}{c|rrrrrrr}
 &-6&-5&-4&-3&-2&-1&0\\\hline
 b_E^2&1&-6&7&22&-49&-14&64\\
 9a_E b_E&0&9&-18&-27&54&18&0\\
 -16b_E&0&0&0&-16&48&16&-128\\
 -a_E^3&-1&-3&-6&-13&-24&-42&-73\\
 17a_E^2&0&0&17&34&51&102&153\\
 -80a_E&0&0&0&0&-80&-80&-80\\
 64&0&0&0&0&0&0&64
\end{array}
\]
Each column sums to zero. The sum of the seven functions has no
other possible pole, and its value at \(O_E\) is zero. Properness
and geometric connectedness give the identity
\[
 b_E^2+9a_Eb_E-16b_E-a_E^3+17a_E^2-80a_E+64=0 .
\]
Set \(x_E=4(a_E+1)\) and \(y_E=8b_E+36a_E-64\).
Then \(y_E^2-f_E(x_E)\) is \(64\) times the preceding left side,
where
\begin{equation}\label{ell:E}
 f_E(w)=w^3+w^2+72w-368=(w-4)(w^2+5w+92).
\end{equation}
The polynomial has discriminant \(-2^{14}7^3\).
The pole divisor \(2O_E\) gives \([\Q(E):\Q(a_E)]=2\).
Every element of \(\Q(a_E)^\times\) has even order at \(O_E\),
whereas \(b_E\) has order \(-3\). Hence \(a_E,b_E\) generate
\(\Q(E)\). The coordinate change is invertible over \(\Q\), so
\(E\) is isomorphic to the smooth projective model \(y_E^2=f_E(x_E)\).
The pole orders of \(x_E,y_E\) are two and three. Thus \(O_E\)
maps to its point at infinity. In particular this also verifies
the genus and the chosen origin directly.

\subsection{The two maps and their degrees}

We now calculate the map to \(C\) by factoring it through the
elliptic curve \(E_3\) with origin at infinity and equation
\[
 y_3^2=f_3(x_3),\qquad
 f_3(w)=(w+4)(w^2-3w+4)=w^3+w^2-8w+16.
\]
Its polynomial discriminant is \(-2^{10}7\).

\begin{proposition}[The modular isogeny]\label{mod6}
There is an isogeny \(\psi\colon E\to C\) of degree six over \(\Q\).
It has pairing multiplier six on \(H^1\) for the forward graph.
\end{proposition}
\begin{proof}
In the first map use the polynomials
\[
 \mathsf n_3(w)=(w-8)(w^2+8w+208),\quad
 \mathsf d_3(w)=3w+4,\quad
 \mathsf j_3(w)=(w+20)(w^2-16w+176).
\]
The formulas from \(E\) to \(E_3\) are
\[
 x_3=\frac{\mathsf n_3(x_E)}{\mathsf d_3(x_E)^2},\qquad
 y_3=\frac{y_E \mathsf j_3(x_E)}{\mathsf d_3(x_E)^3}.
\]
For an explicit check, suppress the argument \(w\).
Multiplication gives
\begin{align*}
 \mathsf n_3+4\mathsf d_3^2&=(w-4)(w+20)^2,\\
 \mathsf n_3^2-3\mathsf n_3\mathsf d_3^2+4\mathsf d_3^4
     &=(w^2+5w+92)(w^2-16w+176)^2 .
\end{align*}
The product of these two identities is
\(\mathsf d_3^6 f_3(\mathsf n_3/\mathsf d_3^2)=f_E(w)\mathsf j_3^2\), as required.
At \(w=-4/3\) the value of \(\mathsf n_3\) is \(-50176/27\)
and \(f_E(w)=-12544/27\), both nonzero. The two geometric points
above this value have \(x_3\) of pole order two. At \(O_E\)
the rational function \(\mathsf n_3(w)/\mathsf d_3(w)^2\) has leading term \(w/9\)
at \(w=\infty\), so \(x_3\) again has pole order two.
The rational map extends over all three points, since the source
is smooth and the target proper, and sends each to infinity.
This accounts for every pole. Pulling back the pole divisor of
the abscissa of \(E_3\), which has degree two, gives degree six.
The first map has degree three.

For the second map set \(w=x_3+4\) and
\(\mathsf n_2(w)=w^2-11w+32\). We have \(y_3^2=w\mathsf n_2(w)\). Put
\[
 x_C=\mathsf n_2(w)/w,\qquad y_C=y_3(w^2-32)/w^2 .
\]
The factorization
\[
 \mathsf n_2(w)^2+22w\mathsf n_2(w)-7w^2
   =(\mathsf n_2(w)+11w)^2-128w^2=(w^2-32)^2
\]
gives \(y_C^2=f_C(x_C)\). At \((x_3,y_3)=(-4,0)\)
the function \(w\) has order two because \(\mathsf n_2(0)=32\).
At infinity it has pole order two. These two points are exactly
the poles of \(x_C\), each of order two. As before the map
extends, carries both points to infinity and has degree two.

Each extended map is defined over \(\Q\) by uniqueness of extension.
Both preserve the chosen origins. A morphism of elliptic curves
preserving the origin is a group homomorphism by rigidity, applied
to the difference between the value on a sum and the sum of the
two values. Here both maps are nonconstant and
therefore are isogenies. Compose them with the pointed isomorphism
of Lemma~\ref{ell:plane} to obtain \(\psi\) of degree \(3\cdot2=6\).
Finally \(\psi_*\psi^*=6\id\) by the projection formula.
On rational \(H^1\) both spaces have dimension two, so also
\(\psi^*\psi_*=6\id\). For classes \(\alpha_1,\alpha_2\) on \(E\),
adjunction gives
\(\langle \psi_*\alpha_1,\psi_*\alpha_2\rangle_C
=\langle\alpha_1,\psi^*\psi_*\alpha_2\rangle_E=6\langle\alpha_1,\alpha_2\rangle_E\).
\end{proof}

\section{The elliptic image on the quotient}\label{finish}
The map \(\psi\colon E\to C\) of Proposition~\ref{mod6} and the cylinder
\(\gamma\) of Lemma~\ref{cyl} give a map into the cohomology of
the cover. We first show that its direct projection vanishes.
We then calculate the effect of inserting the correspondence
of Proposition~\ref{family}, both forwards and backwards.

\subsection{Which direction survives the quotient}
The cylinder classes lie on the line of \(H^{2,1}(Y_b)\) fixed by
\([\tau_{45}]_*\). We follow this line through the projectors and the
transport.
With the transposition \(\tau_{45}\) of Section~\ref{cylinder}, set
\[
 \mathbf d=(0,0,0,1,-1)^{\mathrm t}\in\C^5,\qquad
 \mathbf 1=(1,1,1,1,1)^{\mathrm t},\qquad
 \Pi_{45}=\frac{[\Delta_{Y_b}]+[\tau_{45}]}2 .
\]
Here \(\Delta_{Y_b}\) is the diagonal, and \(\Pi_{45}\) is the
self-transpose projector onto the fixed space of the transposition.
From now on, when an operator on \(H^{2,1}(Y_b)\) is applied
to a column its action is conjugated by the isomorphism \(\kappa\)
of \eqref{tan:kappa}. Thus \([\tau_{45}]_*\) acts by
\(-P_{\tau_{45}}\) and
\begin{equation}\label{end:N}
      (\Pi_{45})_*\delta
       =\tfrac12(\delta_4-\delta_5)\mathbf d
        \quad\text{for }\delta=(\delta_1,\ldots,\delta_5)^{\mathrm t}.
\end{equation}
In particular the fixed space on \(H^{2,1}\) has dimension one.
The map \(\gamma_*\) is injective by its nonzero multiplier and
the nondegeneracy of the curve pairing. It shifts Hodge indices
by \((1,1)\), and its image is fixed by \(\tau_{45}\).
The line from \(H^{1,0}(C)\) must therefore be \(\C\kappa(\mathbf d)\).
There is no choice of a scale of a differential on \(C\) in this
description of the line.

Since the entries of \(\mathbf d\) sum to zero, \((e_5)_*\mathbf d=0\).
Equations \eqref{qq} and \(q_*q^*=10\id\) give \(q_*\gamma_*=0\)
on this type, and by conjugation on the other type as well.
The auxiliary projector \(e_4\) puts the line in the plane
\(\mathscr P\) on which we computed \(U_{\rm tan}\).
By Lemma~\ref{tan:transfer} and \eqref{transport:matrix},
\begin{equation}\label{mean}
 \begin{aligned}
 (e_4)_*\mathbf d&=(1/4,1/4,1/4,1/4,-1)^{\mathrm t},\\
 (\mathcal T_b)_*(e_4)_*\mathbf d&=(1/2,1/2,1/2,1/2,1)^{\mathrm t},\\
 (e_5)_*(\mathcal T_b)_*(e_4)_*\mathbf d&=\frac{4(1/2)+1}{5}\mathbf 1
                                  =\frac35\mathbf 1 .
 \end{aligned}
\end{equation}
For an independent check in parameter coordinates, consider
\(\dot\xi_0=(7/5,1)^{\mathrm t}\).
Then \(\Phi\dot\xi_0=(-1/5,-1/5,-1/5,-1/5,4/5)^{\mathrm t}\).
Thus \((e_4)_*\mathbf d=-5\Phi\dot\xi_0/4\), whereas
\(\dd\Psi_b\,\dot\xi_0=(-14/5,2/5)^{\mathrm t}\).
The mean of \(\Phi\,\dd\Psi_b\,\dot\xi_0\) is \(2/5+(2/5)/5=12/25\).
The generator factor \(-5/4\) and the volume multiplier \(-1\)
give \((-5/4)(-1)(12/25)=3/5\), as in \eqref{mean}.

\subsection{Construction of the cycle}
We assemble the correspondences constructed so far into one cycle and
check its source, target and coefficients.
In the category of correspondences over \(\Q\), define
\begin{equation}\label{answer}
      \mathcal C_q=[q]\circ \mathcal T_b\circ e_4\circ\gamma,\qquad
      \boxed{\displaystyle Z=\frac13\,\mathcal C_q\circ[\psi].}
\end{equation}
The five factors, in the order in which they act, have the following
sources, targets and codimensions. The last column gives the shift
in ordinary cohomological degree under \eqref{conv:act}.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Factor & Source & Target & Codimension & Shift\\
\midrule
\([\psi]\) & \(E\)&\(C\)&1&0\\
\(\gamma\)&\(C\)&\(Y_b\)&2&2\\
\(e_4\)&\(Y_b\)&\(Y_b\)&3&0\\
\(\mathcal T_b\)&\(Y_b\)&\(Y_b\)&3&0\\
\([q]\)&\(Y_b\)&\(X\)&3&0\\
\bottomrule
\end{tabular}
\end{center}
The composition has codimension
\(1+2+3+3+3-(1+3+3+3)=2\) on \(E\times X\).
The graphs of \(q,\psi\) and the closure defining \(\gamma\) have
integral coefficients. Proposition~\ref{family} gives \(\mathcal T_b\)
over \(R\), and \(24\) and \(3\) are units in \(R\).
Hence \(Z\in\CH^2(E\times X;R)\).

On the line of \(\mathbf d\), the pullback of the projected class has
column
\[
       q^*q_*(\mathcal T_b)_*(e_4)_*\mathbf d
             =10\cdot\frac35\mathbf 1=6\mathbf 1\ne0 .
\]
The isogeny \(\psi\) induces an isomorphism on rational first
cohomology. Thus \(Z_*\) is nonzero on the first Hodge line,
and complex conjugation gives the same assertion on the second.
These map to distinct types. By Lemma~\ref{tan:transfer} the
two target spaces each have dimension one. This proves the image
and injection assertions of Theorem~\ref{main}, including the
nonvanishing in \cite[Conjecture~10.1]{Fu}.

\subsection{Pairing and retraction}
We now justify the normalization \(1/3\) in \eqref{answer}.
For brevity within the next computation write
\(\mathscr U=(\mathcal T_b)_*\) and \(\mathscr U^\dagger=(\transpose \mathcal T_b)_*\).
The symbol \({}^\dagger\) here means the adjoint for the cup
pairing, as in \eqref{conv:adj}. Equations \eqref{qq} and
\eqref{conv:adj} give
\[
 (\transpose\mathcal C_q)_*(\mathcal C_q)_*
   =10(\transpose\gamma)_*(e_4)_*\mathscr U^\dagger
                 (e_5)_*\mathscr U(e_4)_*\gamma_* .
\]
By Lemma~\ref{cyl}, \((\Pi_{45})_*\gamma_*=\gamma_*\).
Taking adjoints gives
\((\transpose\gamma)_*(\Pi_{45})_*=(\transpose\gamma)_*\).
We can therefore insert \(\Pi_{45}\) immediately before applying
\((\transpose\gamma)_*\).
Apply the middle operators to \(\mathbf d\). After the first three
operations the column is \(3\mathbf 1/5\) by \eqref{mean}.
This column is in \(\mathscr P\), so the computation of the
transpose in \eqref{transport:matrix} applies. Its two entries are
\[
 U_{\rm tan}\binom{3/5}{3/5}
        =\binom{3/5-3/20}{-3/5}=\binom{9/20}{-3/5}.
\]
The average over the first four coordinates changes nothing.
The last operation \eqref{end:N} gives
\begin{equation}\label{end:scalar}
  (\Pi_{45})_*(e_4)_*\mathscr U^\dagger(e_5)_*\mathscr U(e_4)_*\mathbf d
     =\frac12\left(\frac9{20}+\frac35\right)\mathbf d
     =\frac{21}{40}\mathbf d .
\end{equation}
The scalar is real and all maps are rational, hence it acts on the
conjugate Hodge line as well. No orthonormality of the five
coordinates was used. The transposed action was computed by
differentiating its own volume identity.
Using \((\transpose\gamma)_*\gamma_*=-2\id\) and
\(\psi^*\psi_*=6\id\) we find
\[
 \begin{aligned}
  (\transpose\mathcal C_q)_*(\mathcal C_q)_*
       &=10\frac{21}{40}(-2)\id=-\frac{21}{2}\id
                              &&\text{on }H^1(C),\\
  (\transpose Z)_*Z_*
       &=\frac19\left(-\frac{21}{2}\right)6\id=-7\id
                              &&\text{on }H^1(E).
 \end{aligned}
\]
The second identity is equivalent to \eqref{goal} by adjunction.

Since \(\pi_E^1\) acts identically on \(H^1(E)\), this gives
\begin{equation}\label{sandwich}
 \Gamma^\dagger\circ\Gamma=-7\pi_E^1
                       \quad\text{in }\CH^1(E\times E)_{\Q}.
\end{equation}
Here is a direct justification of the passage to Chow in
\eqref{sandwich}, in the spirit of \cite[Proposition~9.1]{Fu}.
Clear denominators and let \(D_{\rm err}\) be the resulting integral
multiple of \(\Gamma^\dagger\circ\Gamma+7\pi_E^1\).
It is unchanged by composing on either side with \(\pi_E^1\).
Its action on \(H^1(E)\) vanishes by the computation above and
its actions on \(H^0(E)\) and \(H^2(E)\) vanish by those projectors.
In the decomposition
\[
 H^2(E\times E)=
 \bigoplus_{j=0}^2 H^{2-j}(E)\otimes H^j(E)
\]
each component of its cycle class is determined by the action on
\(H^j(E)\), since the first factor pairs perfectly with \(H^j(E)\).
Thus the rational class is zero. The integral class is zero too,
by torsion freeness of the integral cohomology of a product of
two complex elliptic curves.

The line bundle of \(D_{\rm err}\) over \(\C\) therefore belongs
to \(\Pic^0\) by the exponential sequence. The same sequence
identifies that group with the quotient of \(H^1(\mathcal O)\)
by the image of integral \(H^1\). Both groups in this quotient
split as sums from the two factors by K\"unneth. The bundle is
accordingly a tensor product of pullbacks. For a divisor \(D_0\) on \(E\), composing \(D_0\times E\)
on the left with \([O_E\times E]\) returns \(D_0\times E\).
Indeed the middle factor is cut at \(O_E\) with degree one.
Composing on the left with \([E\times O_E]\) gives zero because
the middle curve is contracted. Thus left composition with
\(\pi_E^1\) kills the first pullback. Transposition proves that
right composition kills the other pullback. Hence
\(D_{\rm err}\) is zero as a divisor class over \(\C\).
To descend this conclusion, a line bundle over \(\Q\) trivial
over \(\C\) has a one-dimensional space of global sections over
\(\Q\) by flat base change. A nonzero section is nowhere zero
after extending scalars, hence already trivializes the bundle
over \(\Q\). This proves \eqref{sandwich}.

Over \(R'\), once \eqref{sandwich} has been verified over \(R\),
the two maps \(\Gamma\) and \(-\Gamma^\dagger/7\) compose on
\(h^1(E)(-1)\) to its identity \(\pi_E^1\). Their composite in
the opposite direction is \(\Pi_g\). This identifies its image
with that motive. The next coefficient argument completes the
proof of Theorem~\ref{main}.

\section{Denominators and the integral middle plane}\label{integral}
The calculation of the multiplier controls two different integral
questions. Inverting seven gives a retraction. At seven we will
instead use the residual representation of the modular curve.
Recall \(R=\Z[1/6]\) and \(R'=\Z[1/42]\). Write
\[
 H_{\Z}=H^3(X(\C),\Z)/\mathrm{torsion},\qquad
 V_g=Z_*H^1(E(\C),\Q)(-1),\qquad
 L_g=H_{\Z}\cap V_g
\]
inside \(H^3(X(\C),\Q)\). We use the cup product followed by the
trace and the same convention for the Tate twist as in
Theorem~\ref{main}.

\begin{theorem}\label{integthm}
For the cycle of \eqref{answer} one has
\[
 \Gamma^\dagger\circ\Gamma=-7\pi_E^1
       \quad\text{in }\CH^1(E\times E;R).
\]
The cycle \(\Pi_g\) is an idempotent in \(\CH^3(X\times X;R')\).
On the free Betti lattice,
\[
 Z_*\bigl(H^1(E(\C),\Z)(-1)\otimes R\bigr)=L_g\otimes R .
\]
If \(\lambda_g\) denotes the absolute value of the pairing on a
basis of \(L_g\), then \(\lambda_g=7\cdot 2^{n_2}3^{n_3}\) for
integers \(n_2,n_3\geq 0\).
\end{theorem}

\begin{proof}
We first track the coefficients before applying any realization.
Lemma~\ref{field} makes \(64[L:K]\) a unit in \(R\). The composite
of the three integral graph correspondences over \(L\) has an
integral cycle representative. The signed normalization and finite
pushforward constructing \(\mathcal C_{\rm K3}\) thus give a representative with
coefficients in \(R\). Take that representative in
Proposition~\ref{family}. Extension of scalars, selection of
components, closure and refined restriction at \(b\) all retain
coefficients in \(R\). In this argument selection is performed on
the chosen cycle. We need no operation of selection on Chow classes.
The factors \(1/24\) in \(e_4\) and \(1/3\) in \eqref{answer}
also belong to \(R\). The average \(e_5\) enters only in computing
the cohomological action. In particular \(Z\), \(\Gamma\) and
\(\Gamma^\dagger\) have coefficients in \(R\).

\par\smallskip\noindent\textit{The identity on the elliptic curve.}\enspace
Consider the endomorphism
\[
 \mathfrak P(D)=\pi_E^1\circ D\circ\pi_E^1
     \quad\text{of }\CH^1(E\times E)=\Pic(E\times E).
\]
It is idempotent integrally, by the degree-one property of \(O_E\).
It kills pullbacks from either factor by the explicit composition
following \eqref{sandwich}.

The quotient of \(\Pic(E\times E)\) by the two pullback subgroups
identifies with \(\Hom_{\Q}(E,\Pic^0_{E/\Q})\). To see this, tensor a
line bundle by the inverse pullbacks of its restrictions to the two
axes through \(O_E\). The resulting bundle restricts trivially to
both axes. On the fibres of the first projection its degree is
constant, hence zero. It gives a morphism from \(E\) to the dual
elliptic curve sending \(O_E\) to zero, hence a homomorphism by
rigidity. Conversely pull back the normalized Poincar\'e bundle
along this homomorphism in the parameter factor. The two
constructions are inverse by the universal property of the
rigidified Picard scheme. The rational origin provides the
rigidification over \(\Q\). This Hom group is torsion free, since
a homomorphism killed by a positive integer factors through a finite
group scheme in characteristic zero and has connected image.
The image of \(\mathfrak P\) injects into this quotient, as
\(\mathfrak P\) is the identity on its image and kills both
pullbacks. Both sides of \eqref{sandwich} belong to
\((\im\mathfrak P)\otimes R\). The equality over \(\Q\) therefore
holds over \(R\). Using \(\Gamma\circ\pi_E^1=\Gamma\) gives
\[
 \Pi_g^2=\frac{1}{49}\Gamma\circ
       (\Gamma^\dagger\circ\Gamma)\circ\Gamma^\dagger
       =-\frac17\Gamma\circ\Gamma^\dagger=\Pi_g
\]
over \(R'\).

\par\smallskip\noindent\textit{The prime seven.}\enspace
For a prime \(\ell\geq 5\), let \(z_\ell\) be the map from
\(H^1(E(\C),\Z_\ell)(-1)\) to \(H_{\Z}\otimes\Z_\ell\) induced
by \(Z\). The projector \(\pi_E^1\) acts as the identity in
degree one. For \(\ell\ne7\), the map
\(-\Gamma^\dagger_*/7\) is an integral left inverse of \(z_\ell\)
and kills torsion, proving saturation.

If \(z_7\) reduced to zero, the pairing of any two images would
belong to \(49\Z_7\). A symplectic basis on \(E\) gives a pairing
of \(-7\), so the reduction is nonzero. Fix an embedding
\(\overline{\Q}\hookrightarrow\C\). Integral Betti--\'etale
comparison identifies \(z_7\) with the map of \(7\)-adic
cohomology induced by the cycle over \(\Q\), followed by the
quotient by torsion. The latter quotient is Galois stable.
Consequently the kernel after reducing this map modulo seven
is stable in \(H^1_{\mathrm{\acute et}}(E_{\overline{\Q}},\F_7)(-1)\).
Here the source identification follows from torsion freeness of
\(H^2\) of the curve. We reduce the \emph{free quotient} on the
target throughout.

The curve \(E\) has good reduction at three, since the discriminant
\(16\disc(f_E)=-2^{18}7^3\) of the model \(y_E^2=f_E(x_E)\) in
\eqref{ell:E} is prime to three. As three differs from seven, inertia
at three acts trivially on \(H^1_{\mathrm{\acute et}}(E_{\overline{\Q}},\F_7)\),
and a Frobenius element at three acts through the reduction. For this
model the right side reduces at three to \(x_E^3+x_E^2+1\), whose derivative
\(2x_E\) has no common root with it. The numbers of affine points
above \(0,1,2\) are \(2,1,2\). Including infinity gives six
points, hence Frobenius trace \(3+1-6=-2\). Its polynomial on the
untwisted first cohomology is \(t^2+2t+3\), of discriminant
\(-8\equiv6\bmod 7\), a nonsquare. Neither a Tate twist nor a
change to inverse Frobenius changes the invariant lines. There is
therefore no invariant line over \(\F_7\). The nonzero reduction
of \(z_7\) is injective, so both elementary divisors of \(z_7\)
are units by Smith normal form.

The saturated lattice with rational span \(V_g\) is \(L_g\).
The two lattices over \(R\) now agree at every maximal ideal,
which proves equality. On the image of a symplectic basis the
multiplier is \(-7\). A basis change over \(\Z_\ell\) scales
the alternating form by its determinant, a unit. Thus
\(\ord_7(\lambda_g)=1\) and \(\ord_\ell(\lambda_g)=0\) for
every other \(\ell\geq5\). Integrality gives the assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The cycle in \eqref{answer} has the claimed source, target and
coefficients. Equation \eqref{mean} gives the nonzero action on
the quotient, and the two Hodge lines exhaust the middle types.
Equation \eqref{end:scalar} and the degree of the modular isogeny
give \eqref{goal}. By Theorem~\ref{integthm} the two composites
of \(\Gamma\) and \(-\Gamma^\dagger/7\) are \(\pi_E^1\) and
\(\Pi_g\) over \(R'\). They act as identities on their respective
summands, proving the motivic assertion.
\end{proof}

\begin{corollary}\label{ruled}
The threefold \(X_{\C}\) contains no smooth divisor which is a
\(\PP^1\)-bundle over an elliptic curve.
\end{corollary}
\begin{proof}
Suppose that a smooth divisor \(j_S\colon S\hookrightarrow X_{\C}\) has
such a projection \(p_S\colon S\to E'\). By Hodge type the integral map
\(j_{S*}p_S^*\) on \(H^1(E',\Z)\) lands modulo torsion in \(L_g\),
since \(V_g\otimes\C=H^{2,1}(X)\oplus H^{1,2}(X)\).
Every pairing on \(L_g\) is divisible by seven. Yet for
\(\alpha',\beta'\in H^1(E',\Z)\) the self-intersection formula gives
\[
 \langle j_{S*}p_S^*\alpha',j_{S*}p_S^*\beta'\rangle_X
   =\int_S p_S^*(\alpha'\smile\beta')\,c_1(N_{S/X})
   =-2\langle\alpha',\beta'\rangle_{E'}.
\]
Indeed adjunction identifies the normal bundle with the canonical
bundle of \(S\), of degree \(-2\) along each fibre. A symplectic
basis gives the contradiction.
\end{proof}
\comparison
The period calculation in \cite[\S9.1]{Fu} predicts divisibility
by seven under an integral lattice identification. Here it follows
from the algebraic cycle and irreducibility modulo seven.
The exponents at two and three remain undetermined.

\subsection{The filtered crystalline lattice at good primes}
We prove integrality on the product of the final varieties. This
permits the use of a cycle constructed over the generic field even
when the intermediate maps do not extend over the prime.

Fix a prime \(p>7\) and take the smooth projective
models \(\mathfrak E,\mathfrak X\) over \(\Z_p\) of the curve and Fu's
quotient at \(t_*\). The equation in \eqref{ell:E} gives a
Weierstrass discriminant \(16\disc(f_E)=-2^{18}7^3\).
For the cover use \cite[Lemma~6.6]{Fu}. The action of
\(G\) on the special fibre is free. Indeed, on the boundary a
five-cycle-stable chain of proper nonempty subsets of the six
indices can involve only \(\{0\}\) or its complement, forcing a
singleton extreme block. The corresponding initial equation
cannot vanish. Inversion sends each nonzero cone to its opposite
and a mixed element squares to a nontrivial power of the five-cycle.
In the torus a point fixed by the five-cycle would give
\(-7=25\), and a point fixed by inversion would give
\(-7\in\{1,9,25\}\), all impossible at \(p>7\).
Thus the finite free quotient is smooth and projective over \(\Z_p\).
Write \(\mathfrak E_0,\mathfrak X_0\) for the special fibres, and set
\[
 \mathbb H_E=H^1_{\mathrm{cris}}(\mathfrak E_0/\Z_p),\qquad
 \mathbb H_X=H^3_{\mathrm{cris}}(\mathfrak X_0/\Z_p).
\]
We use crystalline Frobenius on these modules and the Hodge
filtrations of the indicated lifts. The twist \(\mathbb H_E(-1)\)
multiplies Frobenius by \(p\) and raises the filtration indices by one.

\begin{proposition}\label{int:crystal}
The actions of \(\Gamma\) and \(-\Gamma^\dagger/7\) define a
split inclusion and retraction of filtered modules with Frobenius
\[
 \mathbb H_E(-1)\ \longrightarrow\ \mathbb H_X\ \longrightarrow\ \mathbb H_E(-1).
\]
Their composite on \(\mathbb H_X\) is the integral projector induced by
\(\Pi_g\). Its image has Hodge indices \(1,2\) and its kernel has
indices \(0,3\), each with multiplicity one.
\end{proposition}

\begin{proof}
Use the functorial crystalline comparison with de Rham cohomology
of a smooth proper lift over \(\Z_p\), with the canonical divided
powers on \(p\Z_p\) \cite[Tag 07MZ]{IntStacks}. Under this
multiplicative comparison \(\mathbb H_E,\mathbb H_X\) are free of ranks two and
four. Their Hodge filtrations are saturated, by the elliptic curve
case and \cite[Prop.~7.2]{Fu}. We will construct the integral maps
on the de Rham lattices and check Frobenius there.

\par\smallskip\noindent\textit{An integral lift of the class.}\enspace
Let \(\mathfrak V=\mathfrak E\times_{\Z_p}\mathfrak X\) and write
the base change \(\Gamma_{\Q_p}\) as a sum of integral codimension-two
subvarieties with coefficients in \(R\subset \Z_p\).
For each such subvariety \(D_\eta\), take its schematic closure
\(\mathfrak D\) in \(\mathfrak V\). The coherent sheaf
\(\mathcal O_{\mathfrak D}\) has a finite locally free resolution.
Indeed \(\mathfrak V\) is projective over an affine base, so twists
of an ample bundle give successive surjections. The local rings
are regular of bounded dimension, so a sufficiently high syzygy
is locally free. Form the class
\[
 -c_2^{\mathrm{dR}}(\mathcal O_{\mathfrak D})
                  \in H^4_{\mathrm{dR}}(\mathfrak V/\Z_p)
\]
by taking the degree-four term of the alternating product of
total Chern classes of the resolution and changing sign. These
Chern classes exist integrally by the projective bundle formula
\cite[Tags 0FMS and 0FW8]{IntStacks}.

On the generic fibre the class just constructed is the de Rham
cycle class of \(D_\eta\). Indeed, in rational Chow the rank and
first Chern class of its structure sheaf vanish and its second
Chern character is \([D_\eta]\). For the latter identity remove
the singular locus of \(D_\eta\), of ambient codimension at least
three, and apply Grothendieck--Riemann--Roch to the remaining
regular closed immersion \cite[\S15.2]{Fulton}. The constant term
of the inverse Todd class is one, and localization gives injectivity
in codimension two upon removing this locus. Hence
\(\ch_2=-c_2\) gives the desired class by compatibility with
the de Rham cycle map. Taking the prescribed sum gives an integral
lift \(c_\Gamma\) of the generic class.

\par\smallskip\noindent\textit{Frobenius on the lift.}\enspace
On any smooth projective \(\Z_p\)-scheme, Frobenius transported
from the special fibre multiplies first Chern classes of line
bundles by \(p\). For a globally generated line bundle this
follows by pullback from projective space. The coordinatewise
\(p\)-th power map lifts its special-fibre Frobenius and pulls
\(\mathcal O(1)\) back to \(\mathcal O(p)\). Every line bundle
is a quotient in the Picard group of two globally generated
ones by ample twisting. Successive projective bundles split any
vector bundle into line subquotients after pullback, and pullback
is injective in de Rham cohomology by the same bundle formula.
All these schemes are smooth projective over \(\Z_p\). Thus
Frobenius multiplies the \(j\)-th Chern class by \(p^j\).
This weight rule is preserved under products and formal inversion
of total Chern classes, so \(c_\Gamma\) has eigenvalue \(p^2\).

\par\smallskip\noindent\textit{Contraction and retraction.}\enspace
The integral K\"unneth formula \cite[Tag 0FM9]{IntStacks}
applies without Tor terms since all de Rham groups of
\(\mathfrak E\) are free. Write the component of \(c_\Gamma\)
in \(\mathbb H_E\otimes_{\Z_p} \mathbb H_X\) as \(\sum_j r_j\otimes s_j\).
This component is independent of choices, since it is determined
rationally and the module is free. Denote the cup pairings by
\(\langle\ ,\ \rangle_E,\langle\ ,\ \rangle_X\). Here is a normalization detail for the integral trace.
Relative de Rham duality \cite[Tag 0G8K]{IntStacks} gives a
perfect pairing up to a unit. To fix the actual trace, let
\(\mathfrak H\) denote either smooth model and \(n\) its relative
dimension. The edge map
\[
 H^n(\mathfrak H,\Omega^n_{\mathfrak H/\Z_p})
          \longrightarrow H^{2n}_{\rm dR}(\mathfrak H/\Z_p)
\]
is surjective, as this is the sole term of total degree \(2n\)
in the Hodge spectral sequence. Its source is free of rank one
by relative Serre duality and geometric connectedness of the
fibres. It is an isomorphism after inverting \(p\) by degeneration
in characteristic zero. Thus its kernel is torsion in a free
module and vanishes. Transport the integral Serre trace along
this isomorphism, with the sign fixed by the degree convention.
Indeed, after passage to a splitting field in characteristic zero,
a point with local parameters \(z_1,\ldots,z_n\) has local class
represented by the ordered product of the \(\dd z_j/z_j\).
Its local Serre residue is one in this order. This identifies
the resulting generic trace with the degree-normalized de Rham
trace, since top cohomology is one-dimensional. In particular
both pairings used for the correspondence are integral.
Contraction gives the two integral maps
\[
 z_{\rm dR}(e)=\sum_j\langle e,r_j\rangle_E s_j,\qquad
 z_{\rm dR}^\dagger(x)=\sum_j\langle s_j,x\rangle_X r_j .
\]
Indeed these are the forward and adjoint actions after inverting
\(p\). In the adjoint formula switching the degree-one and
degree-three classes contributes the sign that reverses the
pairing on \(\mathbb H_X\). Thus \(z_{\rm dR}^\dagger z_{\rm dR}=-7\id\) by
\eqref{sandwich} and freeness.

Write \(\mathrm{Fr}_E,\mathrm{Fr}_X\) for the untwisted Frobenius maps.
The pairings scale under these by \(p,p^3\), respectively, as
one sees on the nonzero top powers of ample classes in rational
top cohomology. The equality
\(\sum_j\mathrm{Fr}_E(r_j)\otimes\mathrm{Fr}_X(s_j)
=p^2\sum_j r_j\otimes s_j\) then gives
\[
 \mathrm{Fr}_X z_{\rm dR}=p\, z_{\rm dR}\mathrm{Fr}_E,\qquad
 z_{\rm dR}^\dagger\mathrm{Fr}_X=p\,\mathrm{Fr}_E z_{\rm dR}^\dagger .
\]
For instance contracting that equality against \(\mathrm{Fr}_E(e)\)
gives \(p\,\mathrm{Fr}_X z_{\rm dR}(e)=p^2 z_{\rm dR}(\mathrm{Fr}_E(e))\).
These identities are precisely compatibility with the stated
twist. Both maps respect the rational Hodge filtrations with
that twist, since they come from algebraic correspondences in
characteristic zero. Intersecting with the free lattices gives
integral compatibility by saturation. As seven is a unit in
\(\Z_p\), the retraction is \(-z_{\rm dR}^\dagger/7\), so the filtration
splits. The two Hodge indices of the twisted elliptic curve and
the four rank-one graded pieces of \(\mathbb H_X\) give the assertion.
\end{proof}

\section{Code and reproducibility}\label{checks}
The finite identities used in the proofs are recomputed by six Python
scripts based on the SymPy library. The scripts, a README that explains
how to run them and their recorded output are archived on Zenodo under
\doi{10.5281/zenodo.25112084} \cite{code}; the archive also holds the
LaTeX source and the PDF. The scripts use integer and rational
arithmetic, polynomials over exact coefficient rings and explicitly
indicated finite fields, so they test the identities independently of
the typesetting of the formulas. No floating-point or interval
arithmetic is involved, and the complete run takes less than a minute
on a CPU. The proofs do not depend on the scripts: each identity appears
in the text together with the data from which it follows. The
scripts are grouped below by the section in which their identities
are used.

\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item \texttt{check\_cup.py} (Section~\ref{cup}) assembles the
intersection matrix of Lemma~\ref{cup:lattice} from the equations of
the nineteen curves, for several values of the parameter, and checks
the determinant \(216\). It also tests the Laurent identity
\eqref{cup:tel} as an identity of Laurent polynomials and at all 309
exponents of its support bound, recomputes the table in the proof of
Lemma~\ref{cup:laurent}, and checks the Hessians of
Lemma~\ref{cup:quartic}.
\item \texttt{check\_degree.py} (Section~\ref{degree}) checks the
substitutions of Lemmas~\ref{d8:bl} and~\ref{d8:four}, the quartic map
and the final two-isogeny of Proposition~\ref{deg8}.
\item \texttt{check\_kumar.py} (Section~\ref{kumar}) enumerates the
matchings, partitions and bijections of the sextic roots in exact
arithmetic over \(\Z[\zeta_3]\), recomputes each row of the table in
the proof of Lemma~\ref{km:invariants}, rescales the invariants and
checks the discriminant factors and orders in Lemma~\ref{km:bad}.
\item \texttt{check\_middle.py} (Sections~\ref{middle}
and~\ref{desc}) checks the quotient maps, the deck involutions and the
kernel count of Lemma~\ref{mid:norm}, the identities of
Lemma~\ref{mid:two}, and the trace normalizations of
Proposition~\ref{k3trace} for both signs in \eqref{mid:sign}.
\item \texttt{check\_transport.py} (Sections~\ref{start},
\ref{transport} and~\ref{finish}) checks the values at \(b\), the
identities for \(\Psi\) and for the two curves, the Jacobian in the
residue factor, the matrices \(\dd\Psi_b\) and \(U_{\rm tan}\), and the
scalars in \eqref{mean} and \eqref{end:scalar}.
\item \texttt{check\_modular.py} (Sections~\ref{cylinder},
\ref{isogeny} and~\ref{integral}) checks the plane cubic, the eta
quotients and their orders at the cusps, the \(q\)-expansions and the
relation between \(a_E\) and \(b_E\), the isogeny identities and the
point count at three.
\end{itemize}
The script \texttt{run\_all.py} runs the six scripts in turn.

The use of a generic birational identification in
Proposition~\ref{collision} requires the nonruled special fibre
argument. Similarly, passing from the generic trace to
\(\mathcal T_b\) requires the refined restriction and horizontality in
Proposition~\ref{family}. These steps are proved geometrically.
The finite identities alone imply neither assertion.

\end{document}